\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{microtype,enumitem,booktabs,longtable}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{label=\textup{(\roman*)},itemsep=3pt,topsep=5pt}
\hypersetup{pdftitle={Froberg's conjecture through degree 2d in sufficiently many variables},pdfauthor={Vlado Vojdanovski},pdfsubject={Generic forms, Koszul homology, and Hilbert functions}}
\title[Fr\"oberg's conjecture through degree $2d$]{Fr\"oberg's conjecture through degree $2d$\\in sufficiently many variables}
\author{Vlado Vojdanovski}
\date{}
\begin{document}
\begin{abstract}
Let $k$ be any infinite field. We prove that, for every fixed
$d\geq1$ and all sufficiently large $n$, the quotient of
$k[x_1,\ldots,x_n]$ by any number of general forms of degree $d$
has the Hilbert function predicted by Fr\"oberg's conjecture through
degree $2d$. The threshold for $n$ is independent of the field and
the number of generators. For generating degrees at least three, a direct construction with
two groups of variables gives a nonincreasing
recurrence for the two defects at the critical generator counts.
Divisibility of these bounded defects and polynomial equidistribution
then force their eventual vanishing.
\end{abstract}
\maketitle

\section{Introduction}

Let $k$ be an infinite field, let
$S=k[x_1,\ldots,x_n]$ with its standard grading, and let
$I=(f_1,\ldots,f_r)$, where the $f_i$ are general forms of the same
degree $d$. Fr\"oberg's conjecture predicts
\begin{equation}\label{intro:series}
 \operatorname{HS}_{S/I}(t)=
 \left[\frac{(1-t^d)^r}{(1-t)^n}\right]_+.
\end{equation}
Here $[\sum_{j\geq0}a_jt^j]_+$ retains the coefficients preceding
the first nonpositive coefficient and replaces that coefficient and
all subsequent coefficients by zero. The conjecture originates
in~\cite{froberg1985}.
We write $[t^j]F(t)$ for the coefficient of $t^j$ in a power series
$F(t)$. A statement about general forms means that it holds on a
nonempty Zariski open subset of their coefficient space.

Hochster and Laksov proved the expected behavior in degree $d+1$
\cite{hochsterlaksov1987}. More recently, Boij, Dannetun and Lundqvist
proved that, for each fixed $d>1$ and sufficiently large $n$, the
prediction holds through degree $2d-1$, uniformly in the number of
generators~\cite[Theorem~2]{boijdannetunlundqvist2026}.
At the next degree, the products $f_if_j=f_jf_i$ give the first
Koszul relations. The expected coefficient is therefore
\[
 \binom{n+2d-1}{2d}-r\binom{n+d-1}{d}+\binom r2,
\]
provided that positive truncation has not already occurred.
The purpose of this paper is to treat this endpoint by a construction
that retains these relations throughout the proof.

\begin{theorem}\label{intro:main}
For every integer $d\geq1$ there is an integer $n_0(d)$ such that,
for every infinite field $k$, every $n\geq n_0(d)$ and every $r\geq0$,
the quotient by $r$ general degree-$d$ forms in
$k[x_1,\ldots,x_n]$ has Hilbert function
\[
 \dim_k(S/I)_j=[t^j]\left[\frac{(1-t^d)^r}{(1-t)^n}\right]_+
 \qquad(0\leq j\leq2d).
\]
\end{theorem}

\subsection*{Outline of the proof}
The proof has three parts: a reduction to two generator counts, a
comparison between different numbers of variables, and an arithmetic
argument that turns this comparison into vanishing. The quadratic
case is treated separately in Appendix~\ref{low:section}; the same
comparison construction then works for every $d\geq3$.

The main step compares the two critical defects in $m$ variables
with those in $m+h$ variables, for a fixed $h=h(d)$.
Write $H_n(r)$ for the dimension of the degree-$2d$ first Koszul
homology and $C_n(r)$ for the degree-$2d$ quotient dimension. If $r_n^-,r_n^+$
are the integers on either side of the smaller zero of the expected
coefficient, put
\[
 E_d(n)=\max\{H_n(r_n^-),C_n(r_n^+)\}.
\]
Monotonicity reduces the endpoint assertion for every number of
generators to $E_d(n)=0$.

For $d\geq3$ we prove the recurrence
\begin{equation}\label{intro:recurrence}
 E_d(m+h)\leq E_d(m)
\end{equation}
by splitting the variables into groups of sizes $h$ and $m$.
Monomial matchings supply spaces with independent symmetric products.
A hyperplane replacement reduces the homology from the smaller ring
exactly, and a final scalar perturbation gives the comparison of defects.
No vanishing of the smaller-ring defects is assumed in this step.
The recurrence bounds the defects. If $g$ is the largest divisor
of $\gcd(n,dr)$ prime to the characteristic, with $g=\gcd(n,dr)$
in characteristic zero, then
\[
 g\mid 2dH_n(r),\qquad g\mid 2dC_n(r).
\]
These divisibilities and polynomial equidistribution force eventual
vanishing, uniformly in the characteristic.

The main results that carry the proof are
Proposition~\ref{uf:two-counts} (the two-count reduction),
Theorem~\ref{normal:transfer} (the comparison inequalities), and
Theorem~\ref{uc:eventual-zero} (eventual vanishing).
Section~\ref{complete:section} combines them with the quadratic
endpoint, Corollary~\ref{low:quadratic-theorem}, to prove the theorem.
The comparison is presented first using four explicit properties
of the constructed family. Appendices~\ref{appendix:multiplication}
and~\ref{normal:section} establish these properties; the product
spaces they use are constructed in Appendix~\ref{unified:products}.
Appendix~\ref{unified:section} supplies the numerical estimates for
degrees three through eight.

\subsection*{Notation and conventions}
Throughout, $k$ is an infinite field and all vector spaces are over
$k$. Rank conditions may be checked over an algebraic closure: their
nonvanishing minors define nonempty opens over $k$, which have
$k$-rational points because $k$ is infinite.
The theorem of Boij, Dannetun and Lundqvist supplies the required
multiplication statements below twice the relevant generating degree.
The quadratic endpoint is proved in Appendix~\ref{low:section}.

We write $S(V)=\operatorname{Sym}(V)$ and $S_aV=\operatorname{Sym}^aV$,
with $S_aV=0$ for $a<0$. For subspaces of forms, $AL$ denotes
the span of the products $a\ell$, $a\in A$, $\ell\in L$; this
multiplication image is also called the shadow of $L$ under $A$.

\section{The endpoint and the two critical counts}\label{uf:section}

Fix an infinite field $k$ and an integer $d\geq2$.
Write $S=\operatorname{Sym}(k^n)$ and
\[
 N_t(n)=\dim_k S_t=\binom{n+t-1}{t}.
\]
For $0\leq r\leq N_d(n)$ let $W\subset S_d$ be a general
$r$-dimensional subspace.  The two dimensions relevant to the endpoint
are
\begin{equation}\label{uf:defects}
 H_n(r)=\dim_k H_1(W;S)_{2d},\qquad
 C_n(r)=\dim_k(S/(W))_{2d}.
\end{equation}
Here ``general'' means that the multiplication matrix has its largest
rank; this is a nonempty Zariski open condition on the Grassmannian.
The notation records these generic dimensions, rather than the
dimensions at an arbitrary special choice of $W$.

In degree $2d$, the Koszul complex on $W$ has the form
\begin{equation}\label{uf:complex}
 0\longrightarrow\bigwedge^2W
 \xrightarrow{\delta_2} W\otimes_k S_d
 \xrightarrow{\mu_W} S_{2d}\longrightarrow0,
 \qquad
 \delta_2(f\wedge g)=f\otimes g-g\otimes f.
\end{equation}
The first map is injective, and there is no preceding term because its
coefficient degree would be $-d$.  Consequently, with
\begin{equation}\label{uf:chi}
 \chi_n(r)=N_{2d}(n)-rN_d(n)+\binom r2,
\end{equation}
the Euler characteristic gives
\begin{equation}\label{uf:euler}
 C_n(r)-H_n(r)=\chi_n(r).
\end{equation}
Thus maximal rank after removing the constant Koszul relations is
equivalent to
\[
 C_n(r)=\max\{\chi_n(r),0\},\qquad
 H_n(r)=\max\{-\chi_n(r),0\}.
\]

The monotonicity needed below concerns formal symmetric products.
We distinguish them from their polynomial images: if $V=S_d$, set
\[
 W\mathbin{\odot}V
 =\operatorname{im}\bigl(W\otimes V\longrightarrow
                         \operatorname{Sym}^2V\bigr).
\]
The map $\operatorname{Sym}^2V\to S_{2d}$ in the following lemma is
ordinary polynomial multiplication.

\begin{lemma}\label{uf:monotonicity}
For an inclusion $W\subseteq W'\subseteq S_d$, there is a natural
injection
\[
 H_1(W;S)_{2d}\longrightarrow H_1(W';S)_{2d}.
\]
In particular, $H_n(r)$ is nondecreasing in $r$, and $C_n(r)$ is
nonincreasing in $r$.
\end{lemma}

\begin{proof}
Choose a vector-space complement $V=W\oplus U$.  Under this
decomposition, the kernel of
$W\otimes V\to\operatorname{Sym}^2V$ is exactly
$\bigwedge^2W$: its restriction to $W\otimes W$ has that kernel,
and its restriction to $W\otimes U$ is injective into the separate
summand $W\otimes U$ of $\operatorname{Sym}^2V$.  Hence
\begin{equation}\label{uf:formal-homology}
 H_1(W;S)_{2d}
 \simeq
 (W\mathbin{\odot}V)\cap
 \ker\bigl(\operatorname{Sym}^2V\longrightarrow S_{2d}\bigr).
\end{equation}
The asserted injection follows from
$W\mathbin{\odot}V\subseteq W'\mathbin{\odot}V$.
The quotient map $S/(W)\twoheadrightarrow S/(W')$ gives the
opposite monotonicity for the cokernel.

To pass from particular subspaces to generic dimensions, use the
irreducible flag variety of pairs of the prescribed dimensions.
Both of its projections to the corresponding Grassmannians are
dominant.  The inverse images of the two nonempty rank opens
therefore meet, so the same inequalities hold for their generic
values.
\end{proof}

The smaller real zero of $\chi_n$ is
\begin{equation}\label{uf:kappa}
 \kappa_d(n)=N_d(n)+\frac12-
 \sqrt{\left(N_d(n)+\frac12\right)^2-2N_{2d}(n)}.
\end{equation}
It lies in $(0,N_d(n)]$.  Indeed, polynomial multiplication
$\operatorname{Sym}^2S_d\to S_{2d}$ is surjective, since every
monomial of degree $2d$ is a product of two degree-$d$ monomials.
Thus $\chi_n(N_d(n))\leq0$, whereas $\chi_n(0)>0$; moreover,
$\chi_n$ is strictly decreasing on $[0,N_d(n)]$.
Define
\begin{equation}\label{uf:endpoint-counts}
 r_n^- =\lfloor\kappa_d(n)\rfloor,\qquad
 r_n^+ =\lceil\kappa_d(n)\rceil,\qquad
 E_d(n)=\max\{H_n(r_n^-),C_n(r_n^+)\}.
\end{equation}
These definitions also cover an integral root, in which case the two
counts coincide.

\begin{proposition}\label{uf:two-counts}
If $E_d(n)=0$, then
\[
 C_n(r)=\max\{\chi_n(r),0\}
 \qquad(0\leq r\leq N_d(n)).
\]
For fixed $d$ and sufficiently large $n$, this is exactly the degree
$2d$ coefficient prescribed by the positive truncation of
$(1-t^d)^r/(1-t)^n$.  For $r\geq N_d(n)$, the quotient by general
degree-$d$ forms is already zero in every degree at least $d$.
\end{proposition}

\begin{proof}
If $r\leq r_n^-$, Lemma~\ref{uf:monotonicity} gives $H_n(r)=0$,
so \eqref{uf:euler} gives $C_n(r)=\chi_n(r)\geq0$.
If $r\geq r_n^+$, it gives $C_n(r)=0$.  There are no integer counts
strictly between $r_n^-$ and $r_n^+$.  At an integral root,
\eqref{uf:euler} shows that the two endpoint defects are equal, so
the same argument applies.

For clarity, we also check the effect of positive truncation.  Put
\[
 H=\binom{2d-1}{d-1},\qquad
 \rho_d=1-\sqrt{1-\frac1H}.
\]
The leading terms in \eqref{uf:kappa} give
\begin{equation}\label{uf:critical-asymptotics}
 \kappa_d(n)=\frac{\rho_d}{d!}n^d+O(n^{d-1}),\qquad
 \frac{N_{2d-1}(n)}{N_{d-1}(n)}
 =\frac{1}{H d!}n^d+O(n^{d-1}).
\end{equation}
Since $0<\rho_d<1/H$, the first quantity is strictly smaller than
the second for all sufficiently large $n$.  For $n>1$, the ratio
\[
 \frac{N_t(n)}{N_{t-d}(n)}
 =\prod_{i=0}^{d-1}\frac{n+t-d+i}{t-d+1+i}
\]
decreases as $t$ runs from $d$ to $2d-1$.  Thus if
$r\leq r_n^-$, every coefficient
$N_t(n)-rN_{t-d}(n)$ with $d\leq t<2d$ is positive.
No earlier truncation occurs, and the coefficient in degree $2d$
is $\chi_n(r)$.  If $r\geq r_n^+$, either truncation has occurred
earlier, or the nonpositive coefficient $\chi_n(r)$ causes it in
degree $2d$.  In both cases the prescribed coefficient is zero.
Finally, $N_d(n)$ general forms span $S_d$, which proves the last
assertion, including all larger counts.
\end{proof}

It therefore remains to make the single nonnegative integer $E_d(n)$
vanish eventually.  The geometric construction will give a fixed
step $h$ for which $E_d(n+h)\leq E_d(n)$ for all sufficiently large
$n$.  The arithmetic argument in Section~\ref{uc:section} shows why
that recurrence suffices, without any separately prescribed initial
value of zero.

\section{An exact hyperplane replacement}\label{core:hyperplane}

The formal-product description of homology permits an exact replacement
of the homology contributed by a subspace of generators. The situation
to keep in mind is that $A$ consists of forms in a smaller polynomial
ring and $Q\subset A$ is the family already chosen there. We replace
one generator $f_*$ by $f_*+\epsilon M$, with $M$ outside $W+A$.
The lemma shows that this removes precisely the relations involving
$f_*$: the remaining homology is the homology contributed by $Q_-$.

\begin{lemma}[Hyperplane replacement]\label{normal:child-repair}
\label{normal:formal-intersection}
Let $T$ be a commutative graded algebra with $T_0=k$, put $V_T=T_d$
and $\mathcal K_T=\ker(S_2(V_T)\to T_{2d})$, and suppose
$W\cap A=Q=Q_-\oplus kf_*$ for subspaces $W,A\subset V_T$.
Products denoted by $\odot$ are formal products in $S_2(V_T)$.
Suppose $M\notin W+A$ and, under the natural formal-product identification,
\begin{equation}\label{normal:enlarged-homology}
 H_1(W+kM;T)_{2d}=\mathcal K_T\cap(Q\odot A).
\end{equation}
Choose $W=W_0\oplus kf_*$ with $Q_-\subset W_0$. For every
$\epsilon\ne0$, the space $W_\epsilon=W_0+k(f_*+\epsilon M)$ has
$\dim W_\epsilon=\dim W$ and
\begin{equation}\label{normal:hyperplane-homology}
 H_1(W_\epsilon;T)_{2d}=\mathcal K_T\cap(Q_-\odot A).
\end{equation}
\end{lemma}
\begin{proof}
The complement argument in Lemma~\ref{uf:monotonicity} applies unchanged
to $T$ and gives the natural identification
\begin{equation}\label{normal:formal-T}
 H_1(L;T)_{2d}=\mathcal K_T\cap(L\odot V_T).
\end{equation}
For any $L\subset V_T$, one also has
\begin{equation}\label{normal:intersection-T}
 (L\odot V_T)\cap S_2(A)=(L\cap A)\odot A.
\end{equation}
Indeed, $L\odot V_T$ is the kernel of $S_2(V_T)\to S_2(V_T/L)$,
and $A/(A\cap L)\hookrightarrow V_T/L$ stays injective on symmetric
squares, as is seen by extending a basis. The condition on $M$ gives
$W_\epsilon\cap A=Q_-$ and preserves the dimension of $W$: a nonzero
coefficient of $f_*+\epsilon M$ in an element of $A$ would put $M$ in
$W+A$. Inclusion in $W+kM$ places $H_1(W_\epsilon;T)_{2d}$ in
$\mathcal K_T\cap S_2(A)$ by \eqref{normal:enlarged-homology}.
Intersecting with $W_\epsilon\odot V_T$ and using
\eqref{normal:intersection-T} proves one containment in
\eqref{normal:hyperplane-homology}; $Q_-\subset W_\epsilon$ proves the other.
\end{proof}

\section{Spaces with independent symmetric products}\label{core:products}

We first construct a large space of forms whose symmetric products
are independent and have a single bidegree. The argument uses only
matchings between products and monomials.

\begin{lemma}\label{products:matching}
Let $s\geq1$, $w\geq s$, and $a=\lfloor s/2\rfloor$. In the paired
variables $x_1,\ldots,x_w,y_1,\ldots,y_w$, there is a space
\[
 C\subset S_a\langle x_1,\ldots,x_w\rangle
       \otimes S_{s-a}\langle y_1,\ldots,y_w\rangle,
 \qquad \dim C=\binom ws,
\]
whose symmetric multiplication $S_2C\to S_{2s}(k^{2w})$ is injective.
In particular, $\dim C=N_s(w)-O_s(w^{s-1})$.
\end{lemma}

\begin{proof}
For each $s$-subset $S\subset[w]$, choose a form
\begin{equation}\label{products:forms}
 f_S=\sum_{\substack{A\subset S\\|A|=a}}
                   c_{S,A}x_Ay_{S\setminus A},
 \qquad x_A=\prod_{i\in A}x_i,
\end{equation}
with independent coefficient parameters. Give both $x_i$ and $y_i$
index degree $e_i\in\mathbb Z^w$. Products with different index
degrees are independent. Fix one product degree, specified by a
set $I$ of doubled indices and a disjoint set $R$ of single indices.
Write $i=|I|$ and $t=s-i$, so $|R|=2t$. For $t>0$, its source
columns are the unordered partitions $R=P\sqcup Q$ with
$|P|=|Q|=t$, representing $f_{I\cup P}f_{I\cup Q}$.
Each form in this fiber has a unique partner. Thus distinct columns
use disjoint sets of coefficient parameters.

Suppose first that $s$ is even. Use target monomials with $x_jy_j$
on $I$, with $x_j$ on a $t$-subset $D\subset R$, and with $y_j$
on $R\setminus D$. Such a target factors into an allowed term of
each source form exactly when
\[
                   a-i\leq |D\cap P|\leq a.
\]
Indeed, the first factor must receive $a-|D\cap P|$ of the
$x$ variables on $I$, and the second receives the rest.
If $s$ is odd and $i\geq1$, choose one fixed index of $I$ to
carry $y_j^2$, let the others carry $x_jy_j$, and use the same
$t$-subsets $D$. The condition is now
\[
                   a-i+1\leq |D\cap P|\leq a.
\]
In either case the interval contains an integer nearest $t/2$.
When its endpoints coincide, $t$ is even. The graph joining source
partitions to the allowed target subsets is therefore nonempty.
Permutations of $R$ act transitively on each vertex class and
preserve adjacency. The graph is biregular, and its target class
has twice as many vertices as its source class. Counting edges
from any set of source vertices proves Hall's inequality.
There is consequently a matching covering every source column.

If $s$ is odd and $i=0$, use instead the $(s-1)$-subsets
$D\subset R$, with $x$ on $D$ and $y$ elsewhere. Adjacency means
$|D\cap P|=|D\cap Q|=a$. The same transitivity and edge-counting
argument applies, with target-to-source ratio
\[
 \frac{\binom{2s}{s-1}}{\tfrac12\binom{2s}{s}}
                    =\frac{2s}{s+1}\geq1.
\]
If $t=0$, the fiber has the single column $f_I^2$, and any one
allowed monomial gives a nonzero entry.

For a matching in a fiber with $t>0$, specialize the two forms in
each column to the factors of its matched monomial. Unique partners
make these choices consistent. The selected square submatrix is a
permutation matrix, so its determinant is a nonzero polynomial in
the parameters. For $t=0$, specialize the one form to one monomial.
There are finitely many fibers, and the product of their nonzero
determinants is nonzero. Choose parameters in this common open set.
The forms $f_S$ themselves have distinct index degrees, so they
are independent and span the required space.
\end{proof}

The degrees three through eight use two larger spaces in the fixed
group of variables.

\begin{proposition}\label{core:enhanced-products}
Let $k$ be any infinite field. For $s\in\{2,4\}$ and $w\geq s$,
there is a space $C_s\subset S_s(k^{2w})$ of dimension
$2\binom ws$ whose symmetric multiplication map is injective.
In particular, there are spaces
\[
 H_2\subset S_2(k^h),\qquad \dim H_2=\lfloor5h^2/32\rfloor
 \quad(h\geq65),
\]
and
\[
 H_4\subset S_4(k^h),\qquad \dim H_4=\lfloor h^4/256\rfloor
 \quad(h\geq144,\ 4\mid h),
\]
with injective symmetric multiplication.
\end{proposition}
\begin{proof}
Use two general multilinear forms on every $s$-element set of
variable pairs. Lemmas~\ref{products:quadratic} and~\ref{products:quartic}
prove product independence by three quadratic and five quartic
intersection patterns, and verify the stated dimension bounds.
The full spaces have dimensions $h^2/4+O(h)$ and
$h^4/192+O(h^3)$, respectively, for $w=\lfloor h/2\rfloor$.
\end{proof}

The space in Lemma~\ref{products:matching} has one product bidegree
and dimension $N_s(w)-O_s(w^{s-1})$. These are the two properties
used in the multiplication estimates. All the capacity inequalities
there are strict, so their lower-order terms are absorbed by first
choosing the fixed block large and then increasing $m$.

\section{The construction and its generator counts}
\label{construct:parameters}

We parametrize each family by an ordered list of independent forms;
all assertions depend only on its span. The choices below are made
on nonempty open subsets of the corresponding parameter spaces.

The construction takes place in $S(X\oplus Y)$, where
$\dim X=h$ is fixed before $\dim Y=m$ tends to infinity.
We use bidegrees with respect to $(X,Y)$. A row of $X$-degree $b$
is the component $S_bX\otimes S_{2d-b}Y$ of the degree-$2d$ target.
The following families
will be chosen so that successive bidegrees of the multiplication
map can be treated separately:
\[
\begin{array}{c|c|l}
 \text{family}&\text{bidegree}&\text{role}\\ \hline
 Q&(0,d)&\text{forms in the smaller polynomial ring}\\
 F&(1,d-1)&\text{comparison of the two defects}\\
 E_j&(j,d-j)&\text{intermediate multiplication maps}\\
 U&(d,0)&\text{the highest target bidegrees}.
\end{array}
\]
We call $F$ the outer family and the $E_j$ the intermediate families;
only even $j$ occur. First one chooses $Q,E_j,U$, with suitable
lower-bidegree terms, so that their first homology is exactly the
homology contributed by $Q$. Replacing one member of $Q$ then
reduces this to the homology at the smaller generator count.
The forms $F$ are adjoined and varied by adding forms in $S_dY$.
The induced map from homology to cokernel is the normal map studied
in Appendix~\ref{normal:section}; its rank gives the comparison
of defects.
All auxiliary forms are chosen within the exact count
$r=q+f+\sum_j e_j+u$; the count is proved below.

Fix $d\geq3$. The following single count construction is used
throughout the comparison. We first specify fixed constants depending
on $d$, then choose the size $h$ of the first block, and finally choose
the integer counts as the second block size $m$ grows. This order of
choices ensures that rounding does not affect any of the strict
dimension inequalities. Write
\[
 H=\binom{2d-1}{d-1},\qquad
 \rho=\rho_d=1-\sqrt{1-H^{-1}},\qquad
 \rho_2=1-\sqrt{2/3}.
\]
\[
 \mathcal J=\begin{cases}
 \{2,4\}\cap\{1,\ldots,d-1\},&3\leq d\leq8,\\
 \{2,4,\ldots,2\lceil d/4\rceil\},&d\geq9.
 \end{cases}
\]
Put
\[
 \tau_2=\frac9{32(d-2)!\binom{2d-2}{d-2}},\quad
 \tau_3=\frac1{6(d-2)!\binom{2d-3}{d-2}},\quad
 \tau_4=\frac{\rho_2}{2(d-2)!\binom{2d-4}{d-2}},
\]
and define
\begin{equation}\label{unified:A}
 \gamma_2=\begin{cases}
 \max\{\tau_2,\tau_3,\tau_4\},&3\leq d\leq8,\\
 \tau_4,&d\geq9.
 \end{cases}
\end{equation}
For the other active indices set
\begin{align*}
 \gamma_4&=\frac{(d-1)!}{120(2d-5)!},\\
 \gamma_j&=\frac{(j-4)!(d-j+4)!}{(2j-4)!(2d-2j+4)!}
 &&(j\in\mathcal J,\ j\geq6).
\end{align*}
Set
\begin{equation}\label{unified:densities}
 \alpha=(101/100)\gamma_2,\qquad \beta=(1011/1000)\gamma_2.
\end{equation}
Choose a sufficiently large integer $h$, divisible by $180180$
if $d\leq8$ and by $4H$ otherwise, put $X=k^h$, and let $m=\dim Y$
tend to infinity with $h$ fixed.  In particular, constants implicit in
$O_h(\cdot)$ may depend on this already fixed $h$.  Put
\[
 K=h/H,\qquad
 L=\left\lceil\frac{11}{10}2^d\rho h\right\rceil,
 \qquad c=\binom{L+1}{2}.
\]
The choice of $h$ can and will satisfy
\begin{equation}\label{construct:detector-size}
 L\leq h,\qquad c\geq2h-1,\qquad
 c<h^2/10000\quad\text{if }d\geq9.
\end{equation}
Let $D\subset S_2X$ be a general codimension-$c$ subspace.  Equivalently,
$D$ is the kernel of a general surjection $S_2X\longrightarrow k^c$.
This quotient separates the products of $F$ in
Proposition~\ref{normal:detector}.
The multiplication estimates are verified for $d\geq9$ in
Section~\ref{construct:rows}, and for $3\leq d\leq8$ in
Appendix~\ref{unified:section}.

\begin{proposition}[The generator counts]
\label{construct:inventory}
For either $r=r^-_{m+h}$ or $r=r^+_{m+h}$, take $q=r^+_m$ and prescribe
\[
 e_j=\left\lceil\frac{101}{100}\gamma_jh^jm^{d-j}\right\rceil
 \quad(j\in\mathcal J,\ j\geq4),\qquad
 u=\begin{cases}
 \lceil2h^d/(d+1)!\rceil,&d\text{ odd},\\
 N_d(h),&d\text{ even}.
 \end{cases}
\]
There are integers $a,f,e_2$ with
\begin{equation}\label{construct:exact-count}
 q+f+\sum_{j\in\mathcal J}e_j+u=r,\qquad
 f=K N_{d-1}(a),\qquad
 \alpha\leq\frac{e_2}{h^2m^{d-2}}<\beta,
\end{equation}
for every sufficiently large $m$, and
$a=\sigma m+O_h(1)$, where $\sigma^{d-1}=H\rho$.
Moreover, if
\[
 A=hN_{d-1}(m)-f,\qquad T=hN_{2d-1}(m)-fN_d(m),
\]
then $T-qA$ is bounded below by a positive constant times $m^{2d-2}$.
This remains positive after adjoining $O_h(m^{d-2})$ scalar forms and
any fixed number of additional outer columns.
\end{proposition}
\begin{proof}
The count $e_2$ will absorb the rounding in the other families. We first
choose the largest allowed outer family that leaves the prescribed
lower bound for $e_2$, and then check that the unused count stays below
its upper bound.

Put $g=u+\sum_{j\geq4}e_j$, $R=r-q-g$, and
$e_{\min}=\lceil\alpha h^2m^{d-2}\rceil$.  Define
\[
 a=\max\{v\geq0:KN_{d-1}(v)\leq R-e_{\min}\},\qquad
 f=KN_{d-1}(a),\qquad e_2=R-f.
\]
The critical-root expansion gives
$R=(h\rho/(d-1)!)m^{d-1}+O_h(m^{d-2})$, so $a$ exists and has the
asserted asymptotics.  Since $1/2<H\rho<1$, one has $0<\sigma<1$.
Maximality gives
\[
 0\leq e_2-e_{\min}<K N_{d-2}(a+1).
\]
After division by $h^2m^{d-2}$, the limiting width is at most
$1/(Hh(d-2)!)$.  Taking $h$ large makes this smaller than
$\beta-\alpha$, proving every assertion about the exact count.

It remains to verify the dimension reserve $T-qA$. The leading terms
cancel at the critical density, so the next coefficient determines
its sign. Write
\[
 \kappa_d(m)=\frac{\rho}{d!}m^d+b_0m^{d-1}+O(m^{d-2}),\qquad
 b_0=\frac{d!d(2d-1)/(2d)!-\rho d(d-1)/(2d!)}{1-\rho}.
\]
Substitution in $T-qA$, using $2\rho-\rho^2=H^{-1}$, cancels its
coefficient of $m^{2d-1}$.  If $e_2=e_0(m)m^{d-2}$, the next
coefficient is
\begin{equation}\label{construct:reserve}
 \frac{(1-\rho)e_0(m)}{d!}
 +\frac{d(d-1)}{2(d!)^2}\bigl((h^2+h)\rho-h^2/H\bigr)
 -\frac{hd(2d-1)}{(2d)!}.
\end{equation}
Its quadratic coefficient in $h$ is positive as soon as
$\alpha>d(d-1)\rho/(2d!)$.  This follows from
$\rho\binom{2d-4}{d-2}<\rho_2$; indeed
$H\rho<13/25$ and $\binom{2d-4}{d-2}/H<1/4$, whereas
$\rho_2>2/11$.
Consequently \eqref{construct:reserve} is uniformly positive for our
whole interval once $h$ is large.  Additional scalar columns cost
$O_h(m^{2d-3})$.  Adding a fixed number $v$ of outer columns changes
$T-qA$ by $-v(N_d(m)-q)=O_h(m^d)$, also lower order.
\end{proof}

\section{The local comparison of defects}\label{normal:repair-section}

Fix $d\geq3$, using the quadratic endpoint of
Corollary~\ref{low:quadratic-theorem}, and take the parameters of
Section~\ref{construct:parameters}. The purpose of this section is to
deduce the comparison inequalities from four properties of a family
of forms. The appendices establish those properties for the counts
already chosen, so the argument here can be read independently of
their dimension estimates. The construction uses forms
\[
 Q\subset S_dY,\qquad F\subset X\otimes S_{d-1}Y,\qquad
 E_j\subset S_jX\otimes S_{d-j}Y,
\]
with the prescribed dimensions $q,f,e_j$. The quadratic outputs
of $E_2$ lie in $D$. Write $a_j$ for scalar forms in $S_dY$ with
the same labels as $E_j$.
The background, before adjoining $F$, is
\begin{equation}\label{core:background}
 W=\begin{cases}
 \langle Q,E_j+a_j,U+P\rangle,&d\text{ odd},\\
 \langle Q,E_j+a_j,U+P_2+b\rangle,&d\text{ even}.
 \end{cases}
\end{equation}
Here $U\subset S_dX$ has dimension $u$; $P$ is a list in
$X\otimes S_{d-1}Y$, while $P_2$ and $b$ are lists in
$D\otimes S_{d-2}Y$ and $S_dY$. Each tail has the labels of $U$.
The terms ``even'' and ``odd'' refer to total $X$-degree modulo two.
Every background generator is homogeneous for this parity grading.
The families $Q$ and $E_j+a_j$ are even; $U+P$ is odd when $d$ is
odd, whereas $U+P_2+b$ is even when $d$ is even. The family $F$ is odd.

The final deformation adds forms in $S_dY$ to the generators of $F$.
For a varying multiplication map $\mu_t$, its first-order effect on
a relation in $\ker\mu_0$, taken modulo $\operatorname{im}\mu_0$,
defines a map from the kernel to the cokernel. We call this the
\emph{normal map}. In the present construction it descends through
the Koszul relations. Its role is to remove any excess homology and
cokernel left after the background has been chosen.

We use the following four properties of this family.
\begin{enumerate}
\item The background, also with one additional generator
$M=M_2+a_M$ of the quadratic mixed type, has exactly the naturally
included homology of $Q$. This remains true after quotienting the
degree-$2d$ target by a complement to $QS_dY$ in $S_{2d}Y$.
\item The symmetric products of $F$ are independent modulo the
background ideal. The construction allows one fixed scalar family
containing every scalar tail, including $a_M$.
\item After adjoining $F$ and projecting as in (i), the even target
is filled and the odd first homology is zero. The remaining
homology modulo that of $Q$ injects into the space of $F$ coefficients.
\item The scalar-contraction maps on the odd cokernel satisfy the
covector-stratum bound of Proposition~\ref{normal:strata}.
Consequently, if the homology in (iii), modulo the included homology
of $Q$, has dimension $v$ and the odd cokernel has dimension $j$,
general scalar motions of the $F$
generators induce a normal map of rank $\min(v,j)$.
\end{enumerate}

Here (i) is Proposition~\ref{construct:background}; (ii) is
Proposition~\ref{normal:detector}; (iii) follows from
Propositions~\ref{construct:targets} and~\ref{normal:rank};
and (iv) is the covector-incidence calculation in
Propositions~\ref{normal:strata} and~\ref{normal:rank}.
Appendices~\ref{appendix:multiplication} and~\ref{normal:section}
prove these assertions with the parameter bounds for $d\geq9$.
Appendix~\ref{unified:section} verifies the same hypotheses for
$3\leq d\leq8$. The comparison below uses just these four properties.

\subsection{Replacing one generator}
There are two operations in this step. We first remove a complement
to the smaller ring's multiplication image from the target. This
makes its cokernel zero without changing its relations. We then apply
the hyperplane replacement to pass from the homology of $Q$ to that
of its codimension-one subspace $Q_-$.

Put $q=\lceil\kappa_d(m)\rceil$, $c_0=C_m(q)$ and $k_0=H_m(q-1)$.
Choose a general flag $Q_-\subset Q=Q_-\oplus kf_*$ realizing these
generic dimensions, and a complement $Z_0$ to $QS_d(Y)$ in $S_{2d}(Y)$.
Set
\begin{equation}\label{normal:projected-ring}
 T=S(X\oplus Y)/(Z_0),\qquad A=S_d(Y)\subset T_d.
\end{equation}
This leaves degree $d$ unchanged and removes $c_0$ target dimensions.
Since $Z_0\cap QS_d(Y)=0$, it changes neither the homology of $Q$
nor that of $Q_-$ with coefficients in $S(Y)$.

Let $W$ be the prepared background and take the additional generator
allowed by Proposition~\ref{construct:background}, written
$M=M_2+a_M$ with $M_2\in D\otimes S_{d-2}(Y)$ and $a_M\in S_d(Y)$.
Its high component may be chosen independent of those of $E_2$.
The positive highest-$X$-degree components of the other families are
independent degree by degree. Projecting successively to those degrees gives
\begin{equation}\label{normal:independent-high-components}
 W\cap A=Q,\qquad M\notin W+A.
\end{equation}
In particular, the independent degree-$d$ components first eliminate
the pure generators, including any quadratic tails they carry.
The background theorem, with its extra-generator and projected versions,
gives \eqref{normal:enlarged-homology}, since
$H_1(Q;S(Y))_{2d}=\mathcal K_T\cap(Q\odot A)$.
Take $W_0$ to consist of $Q_-$ and the non-$Q$ background columns.
Lemma~\ref{normal:child-repair} then gives, for every $\epsilon\ne0$,
\begin{equation}\label{normal:repaired-background}
 H_1(W_\epsilon;T)_{2d}=H_1(Q_-;S(Y))_{2d},
 \qquad \dim W_\epsilon=\dim W.
\end{equation}

\begin{lemma}[Compatibility with the final normal map]
\label{normal:mark-compatibility}
For a nonempty open set of nonzero $\epsilon$, adjoining $F$ to
$W_\epsilon$ gives the product injection of Proposition~\ref{normal:detector},
zero odd first homology, the covector bound \eqref{normal:final-strata},
and surjectivity onto the even degree-$2d$ target of $T$.
The final scalar motion of $F$ then has the maximal normal rank of
Proposition~\ref{normal:rank}.
\end{lemma}
\begin{proof}
We preserve the four properties in two ways. Product separation is
proved in one quotient that works for every replacement parameter;
the remaining rank and covector conditions persist on an open
neighborhood of the original family.

Before choosing $\epsilon$, include $a_M$ in the fixed scalar family
$\mathcal S^+=\mathcal S\cup\{a_M\}$ used for the product-separation map.
This single extra column is allowed by the strict estimates. Its
product-injection open meets the earlier background, covector and target
opens in their common parameter space, so choose the data there.
The product injection now holds for every $\epsilon$: in $X$-degree two,
$\epsilon M_2$ is killed by the quotient by $D$, and
$f_*+\epsilon a_M$ belongs to the fixed span of $\mathcal S^+$.
In odd degree the same fixed $P$ family is included in the denominator.
The projection by $Z_0$ affects only $X$-degree zero. Thus this argument
requires no constancy of the even background rank.

The replacement is even in $X$, so the odd degree-$d$ coefficient
space $V$ in \eqref{normal:even-source} or \eqref{normal:odd-source}
is fixed. At $\epsilon=0$ odd homology after adjoining $F$ is zero.
While the generators remain independent, the mandatory odd Koszul image
has constant dimension. The odd multiplication map therefore has
constant maximal rank on an open neighborhood of zero, and its cokernels
form a vector bundle $\mathcal J$. Scalar contraction with source $V$
is regular on $\mathbb P(\mathcal J^*)$. For each
$1\leq k\leq\dim V$, the condition $\dim\ker C_\lambda\geq k$
is closed and its projection to the parameter line is proper.
Upper semicontinuity of fiber dimensions preserves
\eqref{normal:final-strata} on an open neighborhood of zero.
Intersecting these finitely many neighborhoods preserves every stratum.

At zero, Proposition~\ref{construct:targets} fills the positive even
rows by decreasing-$X$-degree elimination, and $Q$ fills the residual
pure-$Y$ target after projection by $Z_0$. Surjectivity onto the full even
target is open, so it persists as well. Choose a nonzero $\epsilon$ in
these neighborhoods, which is possible over the infinite field $k$.
Equation~\eqref{normal:repaired-background} supplies the exact remaining
background homology. Product detection then gives the faithful coefficient
map \eqref{normal:coefficient-inclusion}, and the preserved covector
bounds give maximal normal rank by Proposition~\ref{normal:rank}.
\end{proof}

\subsection{The two inequalities}

The remaining calculation compares the homology and cokernel after
replacement. Maximal rank of the normal map cancels their excess
dimensions against one another; the Euler identity determines which
one can remain.

\begin{theorem}[Transfer inequalities]\label{normal:transfer}
For either exact count $r=\lfloor\kappa_d(m+h)\rfloor$ or
$r=\lceil\kappa_d(m+h)\rceil$, put $q=\lceil\kappa_d(m)\rceil$,
$c_0=C_m(q)$ and $k_0=H_m(q-1)$. The constructed family gives
\begin{align}
 H_{m+h}(r)&\leq\max\{k_0,c_0-\chi_{m+h}(r)\},
                         \label{normal:transfer-H}\\
 C_{m+h}(r)&\leq\max\{c_0,k_0+\chi_{m+h}(r)\}.
                         \label{normal:transfer-C}
\end{align}
\end{theorem}
\begin{proof}
Choose the nonzero replacement parameter of
Lemma~\ref{normal:mark-compatibility} and adjoin $F$. In $T$ the even
target is filled and odd homology is zero. Write $k_0+a_0$ for the even
homology dimension, distinguishing the naturally included homology of
$Q_-$, and $j_0$ for the odd cokernel dimension. Removing the $c_0$
dimensions of $Z_0$ from the target gives
\begin{equation}\label{normal:transfer-euler}
 \chi_{m+h}(r)=c_0-k_0+j_0-a_0.
\end{equation}
The final scalar motion of $F$ has first normal rank $\min(a_0,j_0)$
and keeps $Q_-$ fixed. Lemma~\ref{normal:rank-lifting} bounds the
resulting homology in $T$ by
\[
 k_0+\max\{a_0-j_0,0\}=\max\{k_0,c_0-\chi_{m+h}(r)\}.
\]
Restoring the unprojected target cannot increase the kernel. These rank
minors therefore bound the homology of general independent $r$-tuples
by the same number, proving \eqref{normal:transfer-H}. The Euler identity
\eqref{uf:euler} gives \eqref{normal:transfer-C}. The replacement preserves
the number of generators, so the total remains exactly $r$.
The endpoint inputs are those of Proposition~\ref{construct:targets};
the transfer argument applies whenever the background and its one-generator
extension, target maps, product injection and covector estimate hold.
\end{proof}

The transfer inequalities \eqref{normal:transfer-H}--\eqref{normal:transfer-C}
have the same form for both critical counts.
Since $q-1\leq r_m^-$, even when $\kappa_d(m)$ is integral,
monotonicity gives $k_0\leq E_d(m)$ and $c_0\leq E_d(m)$.
At $r^-_{m+h}$ the Euler characteristic is nonnegative, and at
$r^+_{m+h}$ it is nonpositive. The two inequalities therefore give
\begin{equation}\label{uc:recurrence}
 E_d(m+h)\leq E_d(m)
 \qquad\text{for every sufficiently large }m.
\end{equation}
In characteristic different from two, the quadratic construction in
Appendix~\ref{low:section} gives the same recurrence with $h=3$.
The characteristic-two quadratic input is established there by a
separate induction. The arithmetic argument below applies to every
field for which the indicated recurrence has been proved.

\section{The recurrence and eventual vanishing}\label{uc:section}

The recurrence makes the two critical defects bounded. We combine
equivariant divisibility with polynomial equidistribution to show that
they vanish, using a common threshold over all fields to which the
recurrence applies uniformly.

The argument is as follows. A symmetry of the multiplication complex
forces each defect to be divisible by certain factors of
$\gcd(n,dr)$. Equidistribution supplies a dimension in every residue
class modulo $h$ where these factors are larger than the bound on the
defects. Both defects must vanish there, and the recurrence propagates
vanishing to all later dimensions in that residue class.

\begin{lemma}[Equivariant divisibility]\label{uc:divisibility}
For $d\geq1$, $n\geq1$, and $0\leq r\leq N_d(n)$, let $g$
be the largest divisor of $\gcd(n,dr)$ prime to $\operatorname{char}k$;
in characteristic zero take $g=\gcd(n,dr)$. The generic dimensions
in \eqref{uf:defects} satisfy
\begin{equation}\label{uc:divisibility-equations}
 g\mid 2d\,H_n(r),\qquad g\mid 2d\,C_n(r).
\end{equation}
\end{lemma}

\begin{proof}
Extension to an algebraic closure changes none of these dimensions,
so assume $k$ algebraically closed.  For $r=0$ the assertions are
$H_n(0)=0$ and
\[
 2d\,N_{2d}(n)=n\binom{n+2d-1}{2d-1},
\]
and are immediate.  We may therefore assume $r\geq1$.

Let $V=k^n$, $F=k^r$, and
$\mathcal A=\operatorname{Hom}(F,\operatorname{Sym}^dV)$.
The group $G=\operatorname{SL}(V)\times\operatorname{SL}(F)$ acts by
\[
 (g,a)\cdot B=(\operatorname{Sym}^d g)\,B\,a^{-1}.
\]
There is a nonempty invariant open set $\mathcal U\subset\mathcal A$
on which $B$ is injective and the multiplication map has constant
maximal rank.  On this open set the universal degree-$2d$ complex is
\[
 \bigwedge^2F\otimes\mathcal O_{\mathcal U}
 \longrightarrow
 (F\otimes\operatorname{Sym}^dV)\otimes\mathcal O_{\mathcal U}
 \longrightarrow
 \operatorname{Sym}^{2d}V\otimes\mathcal O_{\mathcal U}.
\]
Its first homology and its cokernel are $G$-equivariant vector bundles
of ranks $H_n(r)$ and $C_n(r)$, respectively.  Their determinant
lines are ordinary trivial line bundles on $\mathcal U$.

Here is a direct justification of the last assertion and of the
equivariance information it preserves.  Every line bundle on a
nonempty open subset of affine space has a rational section, hence
is represented by a Cartier divisor.  The closure in affine space
of each prime divisor in that open set is a hypersurface, because
the polynomial ring is factorial.  The product of their defining
polynomials, with the divisor's integer multiplicities, is a
rational function having the prescribed divisor on the open set.
The line bundle is therefore trivial.

If $L$ is one of our determinant lines and $s$ is a nowhere vanishing
section, write its linearization as
\[
 g\cdot s(x)=a(g,x)s(gx),\qquad (g,x)\in G\times\mathcal U.
\]
The function $a$ is regular and invertible.  For fixed $x$,
$a(-,x)$ is a regular unit on $G$, and every such unit is constant.
Indeed, its restriction to any translate of an elementary unipotent
subgroup is a unit of $k[t]$, and hence is constant.  Elementary
unipotent subgroups generate each special linear factor, proving
the assertion; a factor $\operatorname{SL}_1$ is trivial.
Since $a(1,x)=1$, we obtain $a(g,x)=1$.  Thus every stabilizer acts
trivially on each determinant line.

Let $\ell=g$. Since $\ell$ is prime to the characteristic,
there exists $\zeta\in k$ of order $\ell$. The central pair
\[
 z=(\zeta I_V,\zeta^d I_F)
\]
belongs to $G$ and fixes every point of $\mathcal A$.  It acts on
each term of the displayed complex by the same scalar
$\zeta^{2d}$: the three weights are respectively
$(\zeta^d)^2$, $\zeta^d\zeta^d$, and $\zeta^{2d}$.
It follows that it acts on the two determinant lines by
\[
 \zeta^{2dH_n(r)}\quad\text{and}\quad
 \zeta^{2dC_n(r)}.
\]
Both scalars are $1$ by the preceding paragraph.  Since $\zeta$
has order $\ell$, these are precisely the two divisibilities.
\end{proof}

\begin{lemma}\label{uc:polynomial-root}
For each fixed $d\geq2$ there is a real polynomial $P_d(x)$ of
degree $d$ such that
\begin{equation}\label{uc:root-expansion}
 \kappa_d(n)=P_d(n)+O(n^{-1}).
\end{equation}
Its leading coefficient is the irrational number $\rho_d/d!$,
where $\rho_d=1-\sqrt{1-1/H}$ and $H=\binom{2d-1}{d-1}$.
\end{lemma}

\begin{proof}
The expression under the square root in \eqref{uf:kappa} is a
polynomial $\Delta(n)$ of degree $2d$, with leading coefficient
\[
 \frac1{(d!)^2}-\frac2{(2d)!}
 =\frac{1-1/H}{(d!)^2}>0.
\]
Write $\Delta(n)=n^{2d}D(n^{-1})$, where $D$ is a real polynomial
and $D(0)>0$.  The positive square root of $D(z)$ is real analytic
near $z=0$.  Its Taylor polynomial through degree $d$, multiplied
by $n^d$, differs from $\sqrt{\Delta(n)}$ by $O(n^{-1})$.
Subtracting this polynomial from $N_d(n)+1/2$ gives $P_d$ and
the stated leading coefficient.

Finally, $H\geq3$ and $H,H-1$ are coprime.  If
$\sqrt{(H-1)/H}$ were rational, the numerator and denominator of
this reduced fraction would both be squares.  Two positive
consecutive integers cannot both be squares: if $b>a\geq1$,
then $b^2-a^2\geq2a+1>1$.  This contradiction proves
irrationality.
\end{proof}

We recall the precise elementary form of polynomial
equidistribution needed here; see~\cite{weyl1916}.

\begin{lemma}[Weyl's polynomial equidistribution theorem]
\label{uc:weyl}
If a real polynomial $P$ has positive degree and irrational leading
coefficient, the fractional parts of $P(1),P(2),\ldots$ are uniformly
distributed in $[0,1)$.  The same conclusion holds for
$P(b+Ls)/A$, as $s$ tends through the positive integers, whenever
$b$ is an integer and $L,A$ are positive integers.
\end{lemma}

\begin{proof}
The first assertion is Weyl's polynomial equidistribution theorem
\cite{weyl1916}. For the second, substitution $x=b+Ls$ and division
by $A$ multiply the leading coefficient by the nonzero rational
number $L^{\deg P}/A$. This preserves irrationality, so the first
assertion applies to the resulting polynomial.
\end{proof}

\begin{theorem}[Eventual vanishing from the recurrence]
\label{uc:eventual-zero}
Fix $d\geq2$ and a class $\mathcal F$ of infinite fields. Suppose
there are integers $h>0$ and $m_0$ such that
\eqref{uc:recurrence} holds for every $m\geq m_0$ over every field
in $\mathcal F$. Then there is an integer $N$, independent of the
field in $\mathcal F$, such that $E_d(n)=0$ for every $n\geq N$.
Consequently the degree-$2d$ prediction holds for every number
of general degree-$d$ generators in these dimensions.
\end{theorem}

\begin{proof}
The two initial defects are bounded by the target dimension.
Indeed, at $r=r_n^-$ one has $\chi_n(r)\geq0$, and the dimension
of the source after the constant Koszul boundaries are removed is
\[
 rN_d(n)-\binom r2=N_{2d}(n)-\chi_n(r)\leq N_{2d}(n).
\]
The upper-endpoint cokernel has the same bound. Thus, with
$M=N_{2d}(m_0+h-1)$, iteration of the recurrence gives, over every
field in $\mathcal F$,
\begin{equation}\label{uc:bounded}
 0\leq E_d(n)\leq M\qquad(n\geq m_0).
\end{equation}
Choose three distinct primes $p_1,p_2,p_3>\max\{2dM,2d\}$,
none dividing $h$.

For each pair $p=p_i$, $q=p_j$ with $i<j$, and each residue
class $b$ modulo $h$, the Chinese remainder theorem gives a
positive integer $n_b$ satisfying
\[
 n_b\equiv b\pmod h,\qquad n_b\equiv0\pmod{pq}.
\]
All numbers $n=n_b+hpq\,s$ satisfy these congruences. Choose
$A\in\{0,\ldots,pq-1\}$ characterized by
\[
 A\equiv0\pmod p,\qquad A\equiv-1\pmod q.
\]
By Lemmas~\ref{uc:polynomial-root} and~\ref{uc:weyl}, there are
arbitrarily large $s$ such that
\[
 \left\{\frac{P_d(n_b+hpq\,s)}{pq}\right\}
 \in\left(\frac{A+1/3}{pq},\frac{A+2/3}{pq}\right).
\]
Choose one with $n\geq m_0$ and
$|\kappa_d(n)-P_d(n)|<1/6$. Then $\kappa_d(n)$ modulo $pq$
belongs to $(A,A+1)$, so it is nonintegral and
\begin{equation}\label{uc:chosen-congruences}
 r_n^-\equiv0\pmod p,\qquad
 r_n^+=r_n^-+1\equiv0\pmod q.
\end{equation}
Denote this selected dimension by $n(b,i,j)$. These finitely many
choices depend only on $d,h,m_0$.

For any $k\in\mathcal F$, at least one pair $p_i,p_j$ avoids
$\operatorname{char}k$. For this pair and each $b$,
Lemma~\ref{uc:divisibility} applies at $n(b,i,j)$ and gives
\[
 p_i\mid 2dH_n(r_n^-),\qquad p_j\mid2dC_n(r_n^+).
\]
The primes are coprime to $2d$ and exceed $M$, while the two
dimensions are at most $M$. Both dimensions therefore vanish.
The recurrence propagates this vanishing through the residue
class $b$ modulo $h$.

Taking $N$ to be the maximum of all $n(b,i,j)$ works over every
field in $\mathcal F$ and in every residue class. Proposition
\ref{uf:two-counts} supplies all generator counts.
\end{proof}

\section{Completion of the proof}
\label{complete:section}

\begin{proof}[Proof of Theorem~\ref{intro:main}]
For $d=1$, the quotient by general linear forms is a polynomial
ring in $\max(n-r,0)$ variables, so the asserted formula is immediate.
For $d=2$, Corollary~\ref{low:quadratic-theorem} gives the quadratic
endpoint in all sufficiently large dimensions, with a threshold
independent of the field.

Now fix any $d\geq3$. Choose $h$ and the generator counts from
Proposition~\ref{construct:inventory}. Direct symmetric-power
convolution supplies the $X$-degree-two target map, and the quadratic
result supplies the quadratic output maps. All other
auxiliary multiplications use the theorem of Boij, Dannetun and
Lundqvist below twice the generating degree. The estimates in
Appendices~\ref{appendix:multiplication}--\ref{unified:section}
give the four properties used in Section~\ref{normal:repair-section},
with the small-degree parameters when $3\leq d\leq8$.
Theorem~\ref{normal:transfer} gives the recurrence
\eqref{uc:recurrence}, and Theorem~\ref{uc:eventual-zero} forces
$E_d(n)=0$ eventually. Proposition~\ref{uf:two-counts} then gives
the predicted coefficient in degree $2d$ for every generator count.

For each $d\geq2$, the coefficients through $2d-1$ are supplied by
\cite[Theorem~2]{boijdannetunlundqvist2026}. Take $n_0(d)$ to be the
larger of that threshold and the endpoint threshold just obtained.
The quadratic endpoint and the cited multiplication estimates have
thresholds independent of the field. The product witnesses and all
remaining rank arguments work over every infinite field with the same
numerical dimensions. For each fixed $d$, choose $h$ large enough
for their strict inequalities and then a common $m_0$ large enough
for the exact counts, rounding terms and convolution bounds.
Theorem~\ref{uc:eventual-zero} therefore supplies a threshold
independent of the characteristic. This proves the statement through
degree $2d$ for every $d\geq1$.
\end{proof}

\appendix
\section{The quadratic and quartic product spaces}\label{unified:products}

Both constructions in this appendix use pairs of variables and work over
any infinite field $k$.  Write
\[
 V_i=\langle x_i,y_i\rangle,\qquad V=\bigoplus_{i=1}^w V_i.
\]
For $s=2$ or $4$, and for every $s$-element subset $S$ of $[w]$,
choose two general multilinear forms
\begin{equation}\label{products:paired-forms}
 f_{S,\epsilon}=\sum_{A\subset S}c_{S,\epsilon,A}
                          x_Ay_{S\setminus A},
 \qquad \epsilon=0,1,
\end{equation}
where $x_A=\prod_{i\in A}x_i$ and the coefficients are independent
parameters. Give both $x_i$ and $y_i$ degree $e_i\in\mathbb Z^w$.
Products then separate according to
\[
 I=S\cap T,\qquad U=S\cup T.
\]
We call the products with a fixed pair $(I,U)$ a product component.
For the small supports below, strings such as $013$ denote subsets
$\{0,1,3\}$.

The following criterion will be used for both constructions. In each
product component, choose one monomial for every form occurring there.
If the resulting unordered products, including squares, are distinct
monomials, then the corresponding coefficient minor specializes to a
permutation matrix. Its determinant is therefore a nonzero polynomial
over every field. There are only finitely many product components,
so the product of these determinants is nonzero. Since $k$ is infinite,
the coefficients can be chosen so that all the determinants are nonzero
simultaneously. The different components have disjoint monomial supports,
and hence all unordered products are linearly independent. This also
implies independence of the forms themselves, by multiplying any proposed
linear relation by one of the forms.

\begin{lemma}[A quadratic product space]\label{products:quadratic}
For every $w\geq2$, there is a space $C_2\subset S_2(k^{2w})$ of
dimension $2\binom w2$ whose symmetric multiplication is injective.
Consequently, for every $h\geq65$, there is a space
$H_2\subset S_2(k^h)$ of dimension $\lfloor5h^2/32\rfloor$ with
injective symmetric multiplication.
\end{lemma}

\begin{proof}
Use the forms in \eqref{products:paired-forms} with $s=2$.
There are three types of product component, distinguished by $|I|$.
If $|I|=2$, the two forms have the same support. Specialize them to
$x_1x_2$ and $y_1y_2$; their two squares and mixed product are distinct.
If $|I|=1$, the supports can be taken to be $12$ and $13$.
Specialize the two forms on $12$ to $x_1x_2,x_1y_2$, and those on
$13$ to $x_1x_3,x_1y_3$. Their four products are distinct.

For $|I|=0$, all three pairings of four indices occur in the same
component. The following choices treat them simultaneously:
\[
\begin{array}{c|cc}
 S&f_{S,0}&f_{S,1}\\ \hline
 12&x_1x_2&x_1y_2\\
 13&x_1x_3&x_1y_3\\
 14&y_1x_4&y_1y_4\\
 23&x_2x_3&x_2y_3\\
 24&x_2x_4&y_2x_4\\
 34&x_3y_4&y_3y_4
\end{array}
\]
The four products for $12|34$ contain $x_1y_4$, those for $13|24$
contain $x_1x_4$, and those for $14|23$ contain $y_1x_2$.
The three groups are disjoint, and within each group the other two
variable choices distinguish its four products. The criterion above
therefore gives the required $2\binom w2$-dimensional space.

For the stated space in $h$ variables, put $w=\lfloor h/2\rfloor$.
Since $w\geq32$ and $h\leq2w+1$,
\[
 32w(w-1)-5h^2\geq12w^2-52w-5>0.
\]
Thus $2\binom w2\geq\lfloor5h^2/32\rfloor$.
Embed the $2w$ variables in the $h$ variables and restrict to a subspace
of the required dimension.
\end{proof}

\begin{lemma}[A quartic product space]\label{products:quartic}
For every $w\geq4$, there is a space $C_4\subset S_4(k^{2w})$ of
dimension $2\binom w4$ whose symmetric multiplication is injective.
Consequently, if $h\geq144$ and $4\mid h$, there is a space
$H_4\subset S_4(k^h)$ of dimension $\lfloor h^4/256\rfloor$ with
injective symmetric multiplication.
\end{lemma}

\begin{proof}
Use \eqref{products:paired-forms} with $s=4$. Set $r=|I|$.
After relabelling the indices, every nonempty product component has
\[
 I=\{0,\ldots,r-1\},\qquad U=\{0,\ldots,7-r\},
 \qquad 0\leq r\leq4.
\]
The numbers of unordered products in these five components are,
respectively, $140,40,12,4,3$. For $r<4$, each decomposition
$U=S\cup T$, $S\cap T=I$ gives the four products
$f_{S,\alpha}f_{T,\beta}$, with $\alpha,\beta\in\{0,1\}$.

Three cases follow directly from the quadratic construction.
If $r=2$, apply its twelve-product specialization to the four indices
of $U\setminus I$ and multiply every quadratic form by $x_I$.
If $r=3$, write $S=I\cup\{a\}$ and $T=I\cup\{b\}$; take
$x_Ix_a,x_Iy_a$ on $S$ and $x_Ix_b,x_Iy_b$ on $T$.
If $r=4$, the two forms $x_I,y_I$ have three distinct unordered products.

For the remaining two cases, explicit monomial choices are given in
Tables~\ref{products:quartic-disjoint} and~\ref{products:quartic-one-common}.
In each row set $T=I\cup(U\setminus S)$, and specialize
\[
 f_{S,\alpha}=x_{A_\alpha}y_{S\setminus A_\alpha},\qquad
 f_{T,\beta}=x_{B_\beta}y_{T\setminus B_\beta}.
\]
Each support occurs in exactly one row, so the tables assign one
monomial to each form. To check the products, it suffices to add the
characteristic vectors of the displayed subsets: all vectors
\begin{equation}\label{products:quartic-vector-check}
 \mathbf1_{A_\alpha}+\mathbf1_{B_\beta},
 \qquad \alpha,\beta\in\{0,1\},
\end{equation}
are distinct within each table. There are $35\cdot4=140$ such vectors
in the first table and $10\cdot4=40$ in the second. These are the
$x$-exponent vectors; the fixed product degree determines the
$y$-exponents. Thus the tables give distinct monomials for every
unordered product in the two remaining components. The common
specialization criterion now yields the space $C_4$.

\begin{table}[htbp]
\centering
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|cccc@{\qquad}c|cccc}
 $S$&$A_0$&$A_1$&$B_0$&$B_1$&
 $S$&$A_0$&$A_1$&$B_0$&$B_1$\\ \hline
$0123$ & $\varnothing$ & $013$ & $46$ & $457$ & $0237$ & $023$ & $7$ & $46$ & $1456$ \\
$0124$ & $02$ & $024$ & $67$ & $567$ & $0245$ & $2$ & $4$ & $1$ & $17$ \\
$0125$ & $0$ & $15$ & $7$ & $47$ & $0246$ & $6$ & $026$ & $3$ & $137$ \\
$0126$ & $02$ & $16$ & $347$ & $57$ & $0247$ & $4$ & $024$ & $13$ & $135$ \\
$0127$ & $0$ & $7$ & $35$ & $356$ & $0256$ & $25$ & $26$ & $34$ & $1347$ \\
$0134$ & $\varnothing$ & $1$ & $25$ & $67$ & $0257$ & $027$ & $0257$ & $36$ & $146$ \\
$0135$ & $015$ & $135$ & $2$ & $47$ & $0267$ & $7$ & $067$ & $1$ & $13$ \\
$0136$ & $6$ & $06$ & $2$ & $57$ & $0345$ & $05$ & $35$ & $2$ & $127$ \\
$0137$ & $3$ & $0137$ & $2$ & $456$ & $0346$ & $36$ & $0346$ & $12$ & $27$ \\
$0145$ & $\varnothing$ & $45$ & $6$ & $236$ & $0347$ & $0$ & $34$ & $6$ & $126$ \\
$0146$ & $01$ & $4$ & $5$ & $2357$ & $0356$ & $05$ & $036$ & $7$ & $47$ \\
$0147$ & $014$ & $147$ & $26$ & $356$ & $0357$ & $05$ & $0357$ & $124$ & $1246$ \\
$0156$ & $01$ & $06$ & $3$ & $24$ & $0367$ & $037$ & $067$ & $4$ & $14$ \\
$0157$ & $05$ & $07$ & $23$ & $24$ & $0456$ & $045$ & $6$ & $13$ & $127$ \\
$0167$ & $7$ & $0167$ & $34$ & $25$ & $0457$ & $7$ & $0457$ & $23$ & $36$ \\
$0234$ & $0$ & $024$ & $\varnothing$ & $17$ & $0467$ & $4$ & $47$ & $\varnothing$ & $23$ \\
$0235$ & $0$ & $05$ & $16$ & $146$ & $0567$ & $56$ & $0567$ & $1$ & $123$ \\
$0236$ & $2$ & $3$ & $\varnothing$ & $7$ &  &  &  &  &  \\
\end{tabular}
\caption{Quartic monomial choices when $I=\varnothing$ and $U=\{0,\ldots,7\}$.}
\label{products:quartic-disjoint}
\end{table}

\begin{table}[htbp]
\centering
\begin{tabular}{c|cccc}
 $S$&$A_0$&$A_1$&$B_0$&$B_1$\\ \hline
$0123$ & $012$ & $123$ & $45$ & $46$ \\
$0124$ & $24$ & $024$ & $05$ & $36$ \\
$0125$ & $01$ & $15$ & $3$ & $4$ \\
$0126$ & $06$ & $16$ & $034$ & $045$ \\
$0134$ & $3$ & $14$ & $02$ & $6$ \\
$0135$ & $03$ & $5$ & $24$ & $06$ \\
$0136$ & $0$ & $03$ & $0$ & $02$ \\
$0145$ & $04$ & $5$ & $0$ & $3$ \\
$0146$ & $1$ & $46$ & $035$ & $235$ \\
$0156$ & $056$ & $156$ & $023$ & $034$ \\
\end{tabular}
\caption{Quartic monomial choices when $I=\{0\}$ and $U=\{0,\ldots,6\}$.}
\label{products:quartic-one-common}
\end{table}

\begin{samepage}
For the required count, put $w=h/2$. Since $w\geq72$, the elementary
inequality
\[
 32\binom w4-w^4
 =\frac w3\bigl(w^2(w-24)+44w-24\bigr)\geq0
\]
gives
\[
 2\binom w4\geq\frac{w^4}{16}=\frac{h^4}{256}.
\]
Restricting $C_4$ to the required dimension proves the assertion.\qedhere
\end{samepage}
\end{proof}

\begin{lemma}[Separated coefficient subspaces]\label{low:separated-products}
Suppose $O\subset S_j(X)$ and $C\subset S_t(Y)$ have injective
symmetric-product maps.  There is a subspace $E\subset O\otimes C$
of every dimension at most
$(\dim O)\lfloor\dim C/2\rfloor$ whose symmetric products are independent.
\end{lemma}

\begin{proof}
Choose a basis $o_1,\ldots,o_b$ of $O$ and integers $r_i$ differing
by at most one, with prescribed sum and
$0\leq r_i\leq\lfloor\dim C/2\rfloor$.
General $r_i$-planes $C_i\subset C$ have pairwise zero intersection.
Put $E=\bigoplus_i o_iC_i$.  Independent products in $O$ separate
the unordered pairs of indices.  The diagonal products are
injective by the hypothesis on $C$.  For $i\ne j$, the map
$C_i\otimes C_j\to S_2(C)$ is injective, as is seen from a
decomposition $C=C_i\oplus C_j\oplus C'$.  Composing with
$S_2(C)\to S_{2t}(Y)$ proves the assertion for every pair.
\end{proof}

\begin{remark}\label{unified:product-restrictions}
Product injectivity is an open condition on the Grassmannian of
subspaces of a fixed dimension.  The flag variety of pairs
$H\subset D\subset S_a(X)$ projects onto both Grassmannians.
Thus, whenever a product-injective $r$-plane exists, a general
$D$ of dimension at least $r$ contains one: the inverse image of
the nonempty rank open has image containing a nonempty open in
the Grassmannian of $D$.

For a prescribed output space $O\subset S_a(X)$ and a subspace
$D$ of codimension $c$, one instead has
$\dim(O\cap D)\geq\dim O-c$.  Replacing $O$ by $O\cap D$
preserves every multiplication injection already proved on $O$ or
on its tensor products, as well as any prescribed bidegree.
\end{remark}

\section{Multiplication estimates for the prepared family}
\label{appendix:multiplication}

This appendix supplies the multiplication statements used in
Section~\ref{normal:repair-section}. We first prove a normalized
multiplication estimate and a stronger estimate for the quotient module
of the outer family. We then use the prescribed counts to construct
the intermediate families, identify the background homology, and fill
the positive target degrees.

The normalized estimate and the outer-module construction apply for
every $d\geq3$. The capacity inequalities and polynomial row maps in
Section~\ref{construct:rows} are proved here for $d\geq9$;
Appendix~\ref{unified:section} supplies the corresponding bounds for
$3\leq d\leq8$.

\subsection{A normalized multiplication estimate}
We begin with the multiplication estimate used to impose the required
rank conditions. It applies equally to one set of variables and to
a tensor product of polynomial rings.

\begin{lemma}[Normalized multiplication and incidence]
\label{construct:incidence}
Let $A=S_aV$, $B=S_bV$, and $T=S_{a+b}V$, or let these three spaces be
tensor products of such spaces for disjoint sets of variables, with
multiplication in each factor.  Every subspace $L\subset B$ satisfies
\[
 \dim(AL)\geq \frac{\dim T}{\dim B}\dim L.
\]
Suppose $A_iB_i\subset T$ are finitely many multiplication maps having
bounds $\dim(A_iL)\geq\sigma_i\dim L$.  For general lists of $r_i$
elements of $A_i$, the sum of their coefficient maps from
$\bigoplus_i k^{r_i}\otimes B_i$ is injective if
\begin{equation}\label{construct:incidence-criterion}
 \sum_i\frac{r_i+\dim B_i}{\sigma_i}<1.
\end{equation}
One may replace this sufficient inequality by the sharper rank-by-rank
condition obtained by replacing $r_i+\dim B_i$ with
$r_i+\dim B_i-k_i$ for coefficient rank $k_i$.
\end{lemma}
\begin{proof}
Degenerate $L$ to its initial monomial subspace.  For uniformly
weighted monomials of degrees $b$ and $a+b$ there is a coupling supported
on divisibility: conditionally on a target monomial $x^\beta$, choose
$x^\alpha$ with probability
\[
 \frac{\prod_\nu\binom{\beta_\nu}{\alpha_\nu}}
 {\binom{a+b}{b}}.
\]
Its source marginal is uniform.  This follows, for example, by summing
the displayed weights using the coefficient identity for
$\prod_\nu(1-z_\nu)^{-1}$, or by first choosing a uniformly random
point of the standard simplex and then independent multinomial
samples of sizes $a$ and $b$.  Thus the normalized mass of a set of
source monomials is at most the mass of its upper shadow.  Products of
these couplings prove the tensor-product assertion.  Initial
monomials cannot increase the dimension of a product space.

For the incidence assertion, stratify each coefficient space by rank.
A coefficient tuple of rank $k_i$ in $k^{r_i}\otimes B_i$ has dimension
at most $k_i(r_i+\dim B_i-k_i)$.  For fixed tuples, their equation on
the independently variable lists in $A_i$ has image
$\sum_i A_iL_i$, hence codimension at least $\max_i\sigma_i k_i$.
Under \eqref{construct:incidence-criterion} this is greater than the
sum of the coefficient-tuple dimensions for every nonzero tuple.
Projectivizing the coefficient tuples and taking the incidence
projection proves the assertion.  This also proves the sharper version.
\end{proof}

\subsection{An outer multiplication module with a strict shadow estimate}
\label{construct:outer}

The following estimate strengthens normalized multiplication for the
quotient module associated to the outer family. Its extra term is
positive for every nonzero proper source subspace. This strict gain
will give both maximal rank for scalar multiplication and the
covector bounds needed in the normal-map argument.

\begin{theorem}[Outer module]
\label{construct:outer-strata}
Let $d\geq3$ and $K\geq1$ be integers. Put $s=d-1$ and
$n=2d-1$ for the source and target degrees, respectively, and write
$H=\binom ns$ and $h=KH$. Take $\dim X=h$, $\dim Y=m$, and split
$Y=C\oplus Z$ with $\dim C=a=\sigma m+O(1)$, $0<\sigma<1$.
For each degree-$s$ monomial $u$ in $C$, choose $K$ general vectors
$v_{u,1},\ldots,v_{u,K}$ in $X$, and let
$F\subset X\otimes S_sY$ be the span of the forms $v_{u,\ell}u$.  Its dimension is
$f=KN_s(a)$, and multiplication
\[
 F\otimes S_dY\longrightarrow X\otimes S_nY
\]
is injective.  For the module $\mathcal N=(X\otimes S(Y))/(F\cdot S(Y))$,
put $A=\dim\mathcal N_s$ and $T=\dim\mathcal N_n$.
There is $\eta>0$ such that, for all sufficiently large $m$ and all
$M\subset\mathcal N_s$,
\begin{equation}\label{construct:strong-shadow}
 \dim(S_dY\cdot M)\geq \frac TA\dim M
 +\eta m^d\min\{\dim M,A-\dim M\}.
\end{equation}
General scalar forms of every count $q$ act with maximal rank
$k^q\otimes\mathcal N_s\to\mathcal N_n$.
If $qA\leq T$ and $j=T-qA=o(m^n)$, put
$J=\operatorname{coker}(k^q\otimes\mathcal N_s\to\mathcal N_n)$.
For $\lambda\in J^*$ define
$C_\lambda:\mathcal N_s\to(S_dY)^*$ by
$C_\lambda(v)(p)=\lambda(pv)$. Then, for a constant $\eta'>0$,
\begin{equation}\label{construct:outer-covectors}
 \dim\{[\lambda]\in\mathbb P(J^*):\dim\ker C_\lambda\geq k\}
 \leq j-\eta'm^dk-1\quad(k\geq1).
\end{equation}
For the choice $\sigma^s=H\rho$, the same assertions hold for
a general $(f+v)$-plane when $v$ is fixed as $m$ grows, and the limiting slope is
$(T/A)/m^d\longrightarrow\rho/d!$.
\end{theorem}
\begin{proof}
We first prove the strict estimate for $K=1$. The argument begins
with the monomial fibers of the quotient and a bound on exceptional
projections. A transport between the degree profiles then gives a
positive gain, which we transfer to the exact quotient dimensions.
Finally we deduce the rank and covector statements and treat general
$K$ and the extra columns.

\smallskip
\noindent\emph{Step 1: the monomial fibers.}
For now write $h=\binom ns$. The core degree of a monomial is its
degree in the variables of $C$.
Each target monomial of core degree $j$ has at most $\binom js$ distinct
core divisors of degree $s$.  Its attached vectors are therefore
independent.  This proves polynomial injectivity and
\[
 A=hN_s(m)-N_s(a),\qquad T=hN_n(m)-N_s(a)N_d(m).
\]
For each monomial, its fiber is the quotient of $X$ by the span of
the vectors attached to its degree-$s$ core divisors. The exact
source fiber dimensions are $d_i=h$ for $i<s$ and $d_s=h-1$.
A target fiber of core degree $j$ has dimension at least
$c_j=h-\binom js$; equality holds when its core monomial is squarefree.
Only $c_n$ is zero. We use these lower bounds as coarse target
capacities until Step~5.

\smallskip
\noindent\emph{Step 2: exceptional projections.}
We record why the estimate for arbitrary fiber subspaces is uniform.
After torus degeneration, write $M_\alpha$ for the part of $M$
in the fiber of a degree-$s$ source monomial $\alpha$.
For a fixed source monomial and a proper subspace of its fiber, a
general target projection has rank $\min(c_j,\dim M_\alpha)$.
Its exceptional locus is a proper determinantal condition on the
additional divisor vectors.  Disjoint sets of additional vectors
give independent conditions.  The relevant Grassmannian has dimension
at most $\lfloor h^2/4\rfloor$.  Thus, simultaneously for all its
points, at most this many pairwise disjoint additional-vector sets
can be exceptional.  A maximal disjoint family meets every exceptional
set and involves at most $h\lfloor h^2/4\rfloor$ vectors.  An
additional core divisor has least common multiple of degree at least
$s+1$ with the source monomial, and hence occurs in only $O(m^s)$
targets.  After torus degeneration of an arbitrary $M$, the total
loss from all exceptional projections is consequently
\begin{equation}\label{construct:exception-loss}
 O(m^s)\min\{\ell,A-\ell\},\qquad \ell=\dim M.
\end{equation}
There are at most $\min(\ell,A-\ell)$ proper nonzero source fibers.
The finitely many incidence conditions used here can all be imposed
on one nonempty open.

\smallskip
\noindent\emph{Step 3: transport between degree profiles.}
We next construct a coupling of the source and target profiles that
is positive on every allowed pair. A profile records only the core
degree of a monomial. The limiting profile weights are
\[
 d_i\frac{\sigma^i(1-\sigma)^{s-i}}{i!(s-i)!}
 \quad(0\leq i\leq s),\qquad
 c_j\frac{\sigma^j(1-\sigma)^{n-j}}{j!(n-j)!}
 \quad(0\leq j<n),
\]
normalized separately to have mass one. Allowed pairs satisfy
$i\leq j\leq i+d$.
Put $p=\sigma^s$, and let $I$ have distribution
$\operatorname{Bin}(s,\sigma)$ conditioned on $I<s$.
Independently, take Bernoulli random variables $B_1,\ldots,B_d$
of success probability $\sigma$, where $d=s+1$, and put
$R=B_1+\cdots+B_d$. The target $J=I+R$ has the required
normalized target distribution, since
\[
 \binom js\binom nj=\binom ns\binom d{j-s}.
\]
Let $E$ be the event $B_1=\cdots=B_s=1$, and put
$t=(h-1)/(h-p)$, so that $0<t<1$.
On $E$, replace the source value $I$ by $s$ with independent
probability $t$, leaving the target $J$ unchanged; otherwise retain
$I$. Denote the resulting source value by $I'$.
Since $E$ has probability $p$ and is independent of $I$, the new
source masses are
\[
 \Pr(I'=i)=\frac{h}{h-p}\binom si\sigma^i(1-\sigma)^{s-i}
 \quad(i<s),\qquad
 \Pr(I'=s)=\frac{(h-1)p}{h-p},
\]
which are precisely the normalized source weights.
The joint distribution of $(I',J)$ is supported on allowed pairs.
Every allowed pair with $i<s$ has positive mass, since its original
mass is positive and a fraction at least $1-t$ is retained.
Every pair $(s,j)$ with $s\leq j\leq n-1$ also has positive mass:
on $E$, one has $J=I+s+B_d$.

The normalized finite-$m$ weights, using the source dimensions
$d_i$ and coarse target capacities $c_j$, converge to these limits.
They admit an equally positive coupling for all sufficiently large
$m$, by the following explicit correction. For each target profile
$j$, correct its marginal discrepancy in row $\max(0,j-d)$.
Then correct each remaining source discrepancy in column $s$.
All these entries are allowed; the second step leaves the column
marginals unchanged because the remaining source discrepancies sum
to zero. Every correction tends to zero, so the resulting coupling
retains a common positive lower bound on all allowed pairs.

\smallskip
\noindent\emph{Step 4: strict growth for the coarse target.}
Lift this transport to monomials by the divisibility coupling in
Lemma~\ref{construct:incidence}, separately in $C$ and $Z$.
Every admissible divisor pair has joint probability at least a
constant times $m^{-n}$, conditional target probability at least a
constant times $m^{-d}$, and conditional divisor probability bounded
below by a positive constant.  Write
$u_\alpha=\dim M_\alpha/d_i$ and $\theta=\ell/A$.
The reversible source chain obtained by choosing a target and then
another source divisor has a uniform mixing estimate.  In fact all
degree-$s$ monomials $\gamma$ in $Z$ may serve as intermediate states:
for each $\alpha,\gamma$, targets $\alpha\gamma z$, with $z$ a free
variable outside their supports, give transition probability at least
$\kappa/N_s(\dim Z)$ for some $\kappa>0$.  Summing squared
differences over these transitions gives
\begin{equation}\label{construct:outer-variance}
 \mathbb E\operatorname{Var}(u_\alpha\mid\text{target})
 \geq (\kappa/2)\operatorname{Var}(u_\alpha).
\end{equation}
There is also a positive-probability decrease of capacity from every
source profile: use target core degree $s$ for $i<s$, and $s+1$ for
$i=s$.  On these pairs $0<c_j<d_i$, and
\[
 \min(c_j,d_iu)-c_ju\geq\min(c_j,d_i-c_j)u(1-u).
\]
For a target monomial $\beta$ of core degree $j$, put
$g_\beta=\max_{\alpha\mid\beta}\min(c_j,\dim M_\alpha)$.
This is the largest contribution guaranteed by a single source
fiber outside the exceptional projections. Write $T_0$ for the sum
of the coarse capacities over all target monomials.
Both the conditional average in the last inequality and
$c_j\max_{\alpha\mid\beta}u_\alpha$ bound $g_\beta$ from below.
Averaging the two bounds, using
$\max u-\mathbb Eu\geq\operatorname{Var}(u)$ on $[0,1]$, and then
\eqref{construct:outer-variance}, gives
\[
 \sum_\beta g_\beta\geq T_0\theta+cT_0\theta(1-\theta),
\]
Subtracting the loss in \eqref{construct:exception-loss} gives
\begin{equation}\label{construct:coarse-shadow}
 \dim(S_dYM)\geq(T_0/A)\ell+c'm^d\min(\ell,A-\ell)
                    -O(m^s)\min(\ell,A-\ell).
\end{equation}

\smallskip
\noindent\emph{Step 5: passage to the exact target dimension.}
We must replace the coarse total $T_0$ by the exact total $T$,
including when $M$ is close to the full source. Only repeated core
variables cause a discrepancy, so
$0\leq T-T_0=O(m^{n-1})$. Put $k=A-\ell$. After the same monomial
degeneration, let $B$ be the set of source monomials whose fibers are
not full. Each such fiber contributes at least one to the source
codimension, so $|B|\leq k$. If $\alpha\mid\beta$, the relation
space in the source fiber is contained in that of the target fiber;
hence multiplication gives a surjective quotient map between them.
A full source fiber therefore fills every divisible target fiber.
Thus every unfilled target monomial has all its degree-$s$ divisors
in $B$.

Every monomial of degree $n=2s+1$ can be written as $uvy_i$, with
$u,v$ of degree $s$ and $y_i$ a variable of $Y$. If its target fiber
is not full, then $u,v\in B$. There are therefore at most $mk^2$
unfilled target monomials. Since each target fiber has dimension
at most $h$, this gives
\begin{equation}\label{construct:small-defect-count}
 \operatorname{codim}_{\mathcal N_n}(S_dY\cdot M)\leq hmk^2.
\end{equation}
The estimate also holds before degeneration, since degeneration
cannot increase the dimension of the multiplication image.

The dimension formulas above give
$\lambda=\lim_{m\to\infty}(T/A)m^{-d}>0$.
Choose $\delta>0$ with $h\delta<\lambda/4$. If
$k\leq\delta m^s$, then
\[
 hmk^2\leq h\delta m^d k
 \leq (T/A-\eta m^d)k
\]
for all sufficiently large $m$, with any fixed
$0<\eta\leq\lambda/4$. If $k\geq\delta m^s$, replacing
$T_0$ by $T$ in \eqref{construct:coarse-shadow} costs only
$O_\delta(m^{d-1})\min(\ell,k)$, which is absorbed by its strict
gain. Decreasing $\eta$ if necessary proves
\eqref{construct:strong-shadow} in both ranges.

\smallskip
\noindent\emph{Step 6: scalar multiplication and covectors.}
We now apply the strict growth estimate to the two incidence
problems in the statement. For scalar injectivity, stratify
coefficient tuples by rank $r$.
Their projective dimension is at most $r(q+A-r)-1$, while their
condition on the scalar forms has codimension at least the shadow
in \eqref{construct:strong-shadow}.  The excess term dominates
$r(A-r)$ because $A=O(m^{d-1})$; rank $A$ uses $T\geq qA$.
For scalar surjectivity, stratify target covectors by the dimension
$k$ of the kernel of their contraction map. Choose this $k$-plane
and impose the equations requiring the covector to annihilate its
shadow.  The remaining $q$ scalar equations have codimension
$q(A-k)$.  The same estimate proves surjectivity when $qA\geq T$.
For $qA\leq T$, this calculation gives the sharper bound
\[
 j+k(A-k)-(j/A)k-\eta m^d\min(k,A-k)-1.
\]
For $k\leq A/2$ it implies \eqref{construct:outer-covectors} after
decreasing the constant; for $k>A/2$, write $t=A-k$ to obtain
$t[j/A+k-\eta m^d]-1<0$, so these strata are empty.
The full kernel $k=A$ is impossible because $\mathcal N_s$ generates
$\mathcal N_n$.

\smallskip
\noindent\emph{Step 7: general $K$ and the limiting slope.}
The proof for general $K$ is unchanged: all source and coarse target
capacities multiply by $K$, the profile transport is the same, and
only fixed constants in the exceptional-set argument change.
For reference, direct leading-term calculation gives
\[
 \frac{T/A}{m^d}\longrightarrow
 \frac{1-\sigma^s}{d!(H-\sigma^s)};
\]
this is $\rho/d!$ when $\sigma^s=H\rho$.

\smallskip
\noindent\emph{Step 8: finitely many additional columns.}
Finally append $v$ fixed columns $w_i z_i^s$, where the $z_i$ are
distinct free variables and the $w_i$ are their attached vectors
in $X$.
Every target involving a private power has at most $Kd+2\leq h$
attached vectors, proving polynomial injectivity.  Put
$A'=A-v$, $T'=T-vN_d(m)$, $\nu=T/A$, and $\nu'=T'/A'$.
We compare the extended quotient with the one already constructed,
separately for subspaces of dimension at most $A'/2$ and at least
$A'/2$. In the first range, discard targets divisible by any private
power from the regular-source estimate; this loses
only $O_v(m^{d-1})$ per source dimension.  On a private source fiber
retain targets of core degree at most $s-1$ and with no other private
power.  They give the identity on $X/kw_i$, on a proportion
\[
 p_{\rm good}=1-\sigma^d-d\sigma^{d-1}(1-\sigma)>\rho
\]
of all multipliers.  To check the strict inequality, set
$p=\sigma^s=H\rho$.  Since $H\geq10$,
$1/2<p<13/25$, $\rho<1/19$, and
$s(1-\sigma)\leq-\log p<7/10$; hence
$p_{\rm good}>29/250>\rho$.  These private targets are pairwise
disjoint and disjoint from the retained regular targets.
For a subspace of dimension $\ell\geq A'/2$, lift it to an
$(\ell+v)$-plane in the old source.  Its shadow contains all private
column products; subtracting their exact dimension $vN_d(m)$ from
\eqref{construct:strong-shadow} gives
\[
 \dim(S_dYM)\geq\nu'\ell+
 \left[\eta m^d-\frac{v(N_d(m)-\nu)}{A'}\right](A'-\ell).
\]
The term subtracted from $\eta m^d$ is $O_v(m)$.
Thus the strict estimate persists.  Failure of any required
subspace estimate is the projection of a closed rank condition on a
relative Grassmannian.  Properness therefore promotes the witness to
an open set of general $(f+v)$-planes.  Scalar rank and covector
statements follow exactly as before.
\end{proof}

\subsection{Products of the intermediate families}
\label{construct:rows}

We now apply the multiplication estimates to the intermediate
families. First we check that the prescribed counts fit within the
available dimensions; then we construct the row maps with precisely
their required Koszul kernels. We work here with $d\geq9$.
Appendix~\ref{unified:section} verifies the same rank conditions for
$3\leq d\leq8$, so the subsequent coefficient and deformation
arguments apply in either range.

For $j\in\mathcal J$ let $E_j$ be a labelled $e_j$-dimensional space
of forms in $S_jX\otimes S_{d-j}Y$; for $j=2$ require its outputs to
lie in $D$.  Write $a_j$ for a list of scalar degree-$d$ forms with the
same labels. All scalar lists used below, including $Q\subset S_dY$,
are contained in one common list $\mathcal S$. Its total length is
\begin{equation}\label{construct:scalar-density}
 \#\mathcal S=(\rho/d!)m^d+O_h(m^{d-1}).
\end{equation}
Its additional columns beyond $Q$ number $O_h(m^{d-2})$.

For an even integer $R$, define the formal product space
\[
 \Pi_R=\bigoplus_{\substack{j<l,\ j,l\in\mathcal J\\j+l=R}}
 E_j\otimes E_l\ \oplus\!
 \bigoplus_{\substack{j\in\mathcal J\\2j=R}}S_2E_j.
\]
The term ``formal'' specifies its source: no product relation has yet
been divided out.  We shall prove injectivity of its multiplication map where required.

\begin{lemma}[Capacity inequalities]
\label{construct:capacities}
Put $t_j=d-j$ and
\[
 P_j=\frac{d!}{j!(2d-j)!},\qquad
 C_j=\frac{1}{2^{d+1}j!t_j!},\qquad
 B_j=\binom{2d-j}{t_j},\qquad \eta=253/250.
\]
The counts in Proposition~\ref{construct:inventory}, with boundedly
many extra columns, satisfy all the following strict asymptotic
inequalities:
\begin{align}
 &\eta\frac{\gamma_2}{P_2}\frac{5000}{4999}
       +B_2\rho<1,
 &&2\eta\frac{\gamma_j}{P_j}+B_j\rho<1\quad(j\geq4),
 \label{construct:scalar-capacity}\\
 &\eta\frac{\gamma_2}{C_2}\frac{1250}{1249}<1,
 &&\eta\frac{\gamma_j}{C_j}<1\quad(j\geq4).
 \label{construct:product-capacity}
\end{align}
The size conditions \eqref{construct:detector-size} hold for large $h$.
For every $4\leq R\leq d$,
$\binom{2d-R}{d-R}\rho<1/8$.
\end{lemma}
\begin{proof}
We first treat $d\geq13$ by uniform estimates, and then check
$d=9,10,11,12$ directly. Factorial cancellation gives
\[
 \frac{\gamma_4}{P_4}=\frac{2d-4}{5d}<\frac25,
 \qquad
 \frac{\gamma_6}{P_6}=\frac{(2d-6)(2d-7)}{28d(d-1)}<\frac17.
\]
For $j\geq6$, the successive ratio of $\gamma_j/P_j$ is
\[
 \frac{(j+1)(j-3)}{(2j-2)(2j-3)}
 \frac{(2t_j+4)(2t_j+3)}{(t_j+4)(d+t_j)}<\frac23,
\]
so these ratios decrease.  Also
$\gamma_2/P_2=2\rho_2(2d-3)/d<92/125$ and
$B_2\rho<501/2000$.  For $j\geq4$,
$B_j/H<2^{-(j-1)}$, hence $B_j\rho<1/8$.
For $d\geq13$, inequalities \eqref{construct:scalar-capacity} follow
from the rational inequalities
\[
 \frac{253}{250}\frac{92}{125}\frac{5000}{4999}
       +\frac{501}{2000}<1,
 \qquad 2\frac{253}{250}\frac25+\frac18<1.
\]
Still assuming $d\geq13$, every active $j\geq6$ has $t_j\geq5$, and
\[
 \frac{\gamma_j}{C_j}
 =\frac{2^{d+1}}{\binom{2j-4}{j}\binom{2t_j+4}{t_j}}
 \leq \frac{10(d+1)^2}{2^d}\leq\frac{245}{1024}.
\]
Here one may use
$\binom{2j-4}{j}\geq(2/5)2^{2j-4}/(2j-3)$ and
$\binom{2t_j+4}{t_j}\geq(1/2)2^{2t_j+4}/(2t_j+5)$;
their product and $(2j-3)(2t_j+5)\leq(d+1)^2$ give the bound.
For $j=4$ the same calculation gives $8(d+1)^2/2^d\leq49/256$.
For $j=2$ it gives
$\gamma_2/C_2\leq\rho_2(2d-3)2^{5-d}<529/32000$.
These bounds imply \eqref{construct:product-capacity}, including the
stated small loss in quadratic outputs.

For clarity, the finite cases are included here as rational checks.
Replace $\rho$ by $1/(2H-1)$ and $\rho_2$ by $23/125$ in the
left sides.  Substitution of the displayed factorial formulas gives
strict upper bounds for the two scalar dimension ratios, the largest product
dimension ratio, and the limiting codimension ratio $c/h^2$, respectively. Every
decimal in the table denotes
an exact terminating rational number.
\[
\begin{array}{c|ccc|c}
 d&\text{quadratic scalar}&\text{other scalar}
   &\text{products}&\lim c/h^2\\ \hline
 9&.856117&.670867&.308420&.000067094\\
10&.870078&.691024&.149537&.000018586\\
11&.881489&.707513&.073947&.000005100\\
12&.890989&.721251&.036974&.000001389
\end{array}
\]
Thus the finite checks require only integer multiplication, with no
approximation to a square root.  The last column gives the asserted
upper bound on $c/h^2$ in the limit.  For $d\geq13$, the elementary
bound $H\geq2^{2d-1}/(2d)$ gives
$2^{d+1}\rho<d2^{3-d}\leq13/1024$, whose squared half is less than
$1/10000$.  Finally $L/h$ tends to a fixed number in $(0,1)$ and
$c/h$ tends to infinity, proving the other two size conditions.
\end{proof}

\begin{lemma}[The polynomial row maps]
\label{construct:row-maps}
For the prescribed counts and every positive even integer $R$, the
following maps have, for general parameters, precisely their constant
$\mathcal S$--$E_R$ Koszul kernel:
\begin{equation}\label{construct:row-map}
 \bigl(\mathcal S\otimes S_RX\otimes S_{d-R}Y\bigr)
 \oplus(E_R\otimes S_dY)\oplus\Pi_R
 \longrightarrow S_RX\otimes S_{2d-R}Y.
\end{equation}
Terms of negative degree and inactive $E_R$ are omitted. When $d$
is odd, one may add to the source
$P\otimes S_{R-1}X\otimes S_{d-R+1}Y$, where $P$ is any fixed number
of general labelled forms in $X\otimes S_{d-1}Y$.
The only additional kernel is $\bigwedge^2P$ when $R=2$.
All the row assertions hold simultaneously, and remain valid after
adjoining one further column to $E_2$ together with its corresponding
scalar form in $\mathcal S$.
\end{lemma}
\begin{proof}
We construct a witness for each row in three stages: separate the
formal products, place the scalar image away from them, and then
insert the new layer $E_R$. We treat the fixed odd family $P$ last
and intersect the resulting rank opens.

\smallskip
\noindent\emph{The formal products.}
Split $X=X_1\oplus X_2$ and
$Y=Y_1\oplus Y_2$ into equal halves, ignoring at most one $Y$ variable
until the end.  Each layer occurs in at most one pair in $\Pi_R$.
For a pair $j<l$, place its two spaces in
$S_jX_1\otimes S_{t_j}Y_1$ and
$S_lX_2\otimes S_{t_l}Y_2$.  Disjoint variables make the product
map tensor-injective.  Each space has asymptotic capacity $2C_jh^jm^{t_j}$
or $2C_lh^lm^{t_l}$, larger than its prescribed count by
\eqref{construct:product-capacity}.  If $j=2$, intersect its output
space with $D$; the fractional loss is at most $1/1250+o(1)$.

For a diagonal pair use the paired-variable subspace of Lemma~\ref{products:matching} in degree
$j$ on $X_1\oplus X_2$, whose symmetric square is injective by
Lemma~\ref{products:matching}.  It has
$(1/(2^jj!)+o(1))h^j$ independent output directions.
Use the same construction in degree $t_j$ on
$Y_1\oplus Y_2$, whose symmetric square is also injective.
For each output direction choose a scalar subspace of dimension at
most half this latter space, with the subspaces for distinct output
directions pairwise disjoint.  Such a finite collection exists:
general subspaces of dimension at most half the ambient dimension
have pairwise zero intersection.  Joint direct-sum independence is
not required.  For two disjoint subspaces $A,B$ the map
$A\otimes B\to S_2(A+B)$ is injective.  Thus every pair of output
directions gives independent scalar products, while independence of
the output products separates the pairs.  This proves diagonal
injectivity at capacity $C_jh^jm^{t_j}$.  The quadratic output
restriction has the same fractional loss as above.

Different pairs in $\Pi_R$ have different $X_1$-degrees: the smaller
index $j$ for a cross pair and $R/2$ for the diagonal pair.  Consequently
all formal products are jointly independent.  All these degrees are
even.  Their $Y_1$-degrees are $d-j$ for a cross pair and
$2\lfloor(d-j)/2\rfloor$ for the diagonal pair.  For odd $d$ they
lie in one parity class with at most one additional degree; for even
$d$ they lie in a single parity class.

\smallskip
\noindent\emph{The scalar image.}
Delete all these $Y_1$ profiles from the scalar target.  In normalized
monomial multiplication by $S_dY$, conditional on a source half-degree,
the limiting increment has distribution $\operatorname{Bin}(d,1/2)$.
Thus deleting one parity and at most one additional profile retains
at least
\[
 \frac12-2^{-d}\binom d{\lfloor d/2\rfloor}.
\]
This is at least $65/256>1/4$ for $d\geq9$.  There are finitely many source profiles,
so the same strict lower bounds hold for large finite $m$ after a
small decrease.  The monomial coupling proof of
Lemma~\ref{construct:incidence}, with its target restricted to retained
profiles, gives this fraction of the usual normalized shadow for
arbitrary subspaces as well.  When products occur, $R\geq4$, and
the scalar dimension ratio is $\binom{2d-R}{d-R}\rho<1/8$.
Coefficient-rank incidence therefore makes the entire common scalar
list injective in this quotient.  Its image is disjoint from all
products, simultaneously, in the original target.

\smallskip
\noindent\emph{The new layer.}
When a new layer $E_R$ occurs with $R\geq4$, put its outputs in
\[
 K_R=\bigoplus_{a\ \mathrm{odd}}S_aX_1\otimes S_{R-a}X_2,
 \qquad \dim K_R=(1/(2R!)+o(1))h^R.
\]
This separates its image from all product outputs.  On each
monomial of degree $t_R$ in $Y$ place $b$ general output vectors,
where $b=\lceil\eta\gamma_Rt_R!h^R\rceil$; for sufficiently large
$h$ this provides more than the required count while satisfying
\[
 B_Rb/\dim K_R+B_R\rho<1.
\]
A target monomial has at most $B_Rb$ labels, proving polynomial
injectivity of $E_R\otimes S_dY$.  Form the graded quotient module
$\mathcal M_R=(K_R\otimes S(Y))/(E_R\cdot S(Y))$, graded by $Y$-degree.
Uniformly for all subspaces $M\subset(\mathcal M_R)_{t_R}$, its
multiplication satisfies the shadow estimate
\begin{equation}\label{construct:sparse-shadow}
 \dim(S_dYM)\geq
 \left[\frac{\dim K_R-B_Rb}{\dim K_R}
       \frac{N_{d+t_R}(m)}{N_{t_R}(m)}-O_h(m^{d-1})\right]\dim M.
\end{equation}
Indeed, degenerate to monomial fibers and project a source fiber to
each target fiber.  Apart from exceptional projections, each retains
at least the displayed fraction of its dimension.  The disjoint-set
Grassmannian argument in Theorem~\ref{construct:outer-strata} bounds
exceptional additional-label sets by a constant.  An extra degree-$t_R$
monomial has least common multiple of degree at least $t_R+1$ with
the source, so each exceptional label affects $O_h(m^{d-1})$ targets.
Summing the normalized divisibility coupling proves
\eqref{construct:sparse-shadow}.
The strict scalar inequality and coefficient-rank incidence now give
injectivity of $\mathcal S$ on this quotient.  Before taking
the quotient this says exactly that its kernel is the constant
$\mathcal S$--$E_R$ Koszul source.  Deleting surplus labelled columns
preserves this kernel assertion.  For $R=2$ there are no products;
use output space $D$ and the first inequality of
\eqref{construct:scalar-capacity}.  Unused output complements are
free modules and satisfy a stronger estimate.

\smallskip
\noindent\emph{The fixed odd family.}
It remains to include $P$. Reserve distinct
variables $z_i$ outside the variables used above and put
$P_i=w_i z_i^{d-1}$, with general nonzero $w_i\in X$.
The scalar/new-layer map has no kernel one degree below the degree
just considered.  To see this when $E_R$ is present, multiply a
hypothetical lower relation by two independent core variables.
Both resulting relations are constant Koszul relations.  Comparing
their scalar-side coefficients gives a linear-coefficient relation
among the $E_R$ columns; it vanishes because
$E_R\otimes S_dY$ is injective, hence so is $E_R\otimes Y$.
The two constant Koszul matrices therefore vanish.  Lower degrees
follow by multiplication.  When $E_R$ is absent this assertion is
immediate.  This proves exactness after adjoining the private variables
in every component not involving $P$.

Impose also, for each $i$, the injection
\[
 E_R\otimes Y_{\rm core}\longrightarrow
 [S_RX/(w_iS_{R-1}X)]\otimes S_{t_R+1}Y_{\rm core}.
\]
The same sparse construction proves it: a target has at most
$(t_R+1)b$ labels, while the output quotient loses only
$N_{R-1}(h)=O(h^{R-1})$ dimensions; its strict capacity is weaker
than the inequality already imposed.  Finitely many such opens
intersect.  The scalar coefficient degree is $d-R<d-1$, so scalar
images cannot contain a private power.  The only possible overlap
of $P$ with $E_R$ has private degree $d-1$ or $d$, and is eliminated
by this projected injection or its constant-coefficient restriction.
For $R\geq4$ a target cannot contain two private powers, since
$2(d-1)>2d-R$.  For $R=2$ two distinct powers meet only in the target
$z_i^{d-1}z_j^{d-1}$; the intersection
$w_iX\cap w_jX=kw_iw_j$ gives exactly the alternating $P$--$P$
relation.  Multiplication by a single $w_i$ is injective.
This proves precisely the asserted additional kernel.

\smallskip
\noindent\emph{Simultaneous choice.}
Every assertion proved is a rank condition on a polynomial matrix
with a known, constant-dimensional mandatory kernel.  Its witness
therefore gives a nonempty open in the same irreducible parameter
space.  Intersecting the finitely many row opens proves simultaneity.
A bounded number of added columns does not affect any strict
asymptotic inequality, proving the final assertion.
\end{proof}

\subsection{Prepared backgrounds and their exact homology}
\label{construct:background-section}

The row maps now allow us to eliminate all background relations
except those already present among the forms in $Q$. The proposition
also records the projected and enlarged versions needed for the
replacement argument.

\begin{proposition}[Prepared background]
\label{construct:background}
Let $Q\subset S_dY$ be general of dimension $q$, without any assumption
that its endpoint homology or cokernel vanishes.  There are simultaneous
nonempty opens of the preceding parameter spaces on which the following
statements hold.
For odd $d$, take $U\subset S_dX$ of dimension
$u=\lceil2h^d/(d+1)!\rceil$ and an equally labelled family
$P\subset X\otimes S_{d-1}Y$, and set
\[
 W_{\rm bg}=\langle Q,\ E_j+a_j\ (j\in\mathcal J),\ U+P\rangle.
\]
For even $d$, let $U$ be a basis of $S_dX$, take labelled columns
$P_2\in D\otimes S_{d-2}Y$ and $b\in S_dY$, and set
\[
 W_{\rm bg}=\langle Q,\ E_j+a_j\ (j\in\mathcal J),\ U+P_2+b\rangle.
\]
In both cases
\begin{equation}\label{construct:bg-homology}
 H_1(W_{\rm bg};S)_{2d}=H_1(Q;S(Y))_{2d}
\end{equation}
by natural inclusion.  Equality continues to hold after projecting
the degree-$2d$ target by any complement to $Q S_dY$ in
$S_{2d}Y$, and after adding one further generator of the form
$E_2+a_2$.  Odd homology is zero both before and after adjoining $F$.
Consequently, in the background quotient $R=S/(W_{\rm bg})$,
\begin{equation}\label{construct:relative-odd}
 F\otimes R_{d,\mathrm{even}}\longrightarrow R_{2d,\mathrm{odd}}
 \quad\hbox{is injective}.
\end{equation}
The pure family may simultaneously be chosen with
$U X=S_{d+1}X$ in odd degree, and with $U=S_dX$ in even degree.
\end{proposition}
\begin{proof}
We first identify the even homology by eliminating coefficients in
increasing $X$-degree. We then treat projection of the scalar target,
prove the odd-parity assertion by a separate witness, and choose the
pure family to fill the highest degrees.

\smallskip
\noindent\emph{Even homology when $d$ is odd.}
Suppose $d=2s+1$. Reindex the even layers by half their
$X$-degrees, so $I=\{j/2:j\in\mathcal J\}$ and
$k=\max I$.  In an even cycle write $q_t,e_{i,t}$ for its $Q,E_{2i}$
coefficients of $X$-degree $2t$, and $u_t$ for its $U+P$ coefficient
of $X$-degree $2t+1$.  The row of degree $2r$ is exactly
\begin{equation}\label{construct:triangular-equation}
 Qq_r+\sum_i a_{2i}e_{i,r}+\sum_iE_{2i}e_{i,r-i}
       +Pu_{r-1}+Uu_{r-s-1}=0,
\end{equation}
with out-of-range terms zero.

Process $r=1,\ldots,\max(2k,s+1)$ in increasing order. The
normalization maintained at each processed column $t>0$ is as follows.
Put the $Q$ coefficient equal to zero.  If $t\notin I$,
all even-family coefficients in that column are zero.  If $t\in I$,
put $e_{i,t}=0$ for $i>t$, retain $e_{i,t}$ for $i<t$ as a constant
combination of $E_{2t}$, and choose an upper-triangular representative of the diagonal
formal-product class, modulo the constant Koszul boundaries.
At row $r$, previously retained terms in
$\sum_iE_{2i}e_{i,r-i}$ are precisely the formal product space
$\Pi_{2r}$.  The term $Uu_{r-s-1}$ has already vanished at an earlier
row.  Thus \eqref{construct:triangular-equation} is exactly a relation
in Lemma~\ref{construct:row-maps}.  That lemma kills the formal product
coefficients and the current $P$ coefficient, with its sole exception
at $r=1$: the alternating $P$--$P$ coefficient is removed by the $(U+P)$--$(U+P)$ Koszul boundary.  Its other contribution is to the
future coefficient $u_s$.

The remaining coefficients are constant combinations of $E_{2r}$.
Subtract $Q$--$(E_{2r}+a_{2r})$ boundaries to kill $q_r$;
for $i>r$ subtract $(E_{2i}+a_{2i})$--$(E_{2r}+a_{2r})$
boundaries to kill $e_{i,r}$; and subtract boundaries within $E_{2r}+a_{2r}$ to put the
diagonal coefficient in the chosen upper-triangular form.
Only scalar coefficients and future positive columns change.
The coefficients with $i<r$ must be retained: they are killed by the
formal product row $i+r$, not by reversing the preceding boundary
operation. This completes the row-by-row normalization without
disturbing earlier rows.  By its last row every positive coefficient, every
retained product coefficient, and every $u_t$ has vanished.
The residual scalar coefficient of each $E_{2i}$ vanishes by the
injection $E_{2i}\otimes S_dY$ in its row.  Only a cycle $Qq_0=0$ over $S(Y)$
remains.  The homology of $Q$ injects by the formal symmetric-product
description in Lemma~\ref{uf:monotonicity}, giving equality in even
parity.

\smallskip
\noindent\emph{Even homology when $d$ is even.}
For $d=2s$, first omit the pure family.  The identical argument,
with no $P,U$ terms, runs through $r=\max(s,2k)$ and proves even
homology equal to that from $S(Y)$.  At $U=0$, absorb the fixed $u$ columns
$P_2$ into the quadratic family, with their scalar forms $b$.
Lemma~\ref{construct:row-maps} applies at count $e_2+u$, hence proves
the same equality for $Q,E_j+a_j,P_2+b$.  Now vary the pure columns
$U$ freely.  The equality just proved means that the polynomial
matrix has the largest rank allowed by homology from $S(Y)$ and the
constant Koszul kernel.  This rank persists on a nonempty open in
the full coefficient space.  The condition that $U$ is a basis of
$S_dX$ is another nonempty open, so the two intersect.  This proves
even-parity equality for $U+P_2+b$.

\smallskip
\noindent\emph{Projection and the additional column.}
Projecting a complement to $QS_dY$ changes only the degree-zero
row in either argument.  At the end this row reads $Qq_0$ in
$S_{2d}Y/Z_0\simeq QS_dY$, hence again $Qq_0=0$. The additional
$E_2$ column is already allowed in Lemma~\ref{construct:row-maps}.

\smallskip
\noindent\emph{Odd homology.}
For odd parity use a separate polynomial witness.  Set every positive
even component and every pure component to zero while retaining their
scalar forms, and in odd degree retain $P$.  The tuple is now the
independent scalar list $\mathcal S$ and the odd list $O=F+P$
(or $O=F$ in even degree).  At $X$-degree one,
Theorem~\ref{construct:outer-strata}, its fixed-column extension, and
the positive reserve give exactly the constant $\mathcal S$--$O$
Koszul kernel.  At odd degree $b\geq3$, the two sources are
\[
 O\otimes S_{b-1}X\otimes S_{d-b+1}Y,
 \qquad
 \mathcal S\otimes S_bX\otimes S_{d-b}Y.
\]
Lemma~\ref{construct:incidence} gives injectivity whenever their
leading normalized dimension ratio is less than one.  That dimension ratio is
\[
 \rho\left[
 \frac{bh}{h+b-1}\binom{2d-b}{d-1}+\binom{2d-b}{d}\right]
 <H\rho<1.
\]
Indeed, with $B_b=b\binom{2d-b}{d-1}+\binom{2d-b}{d}$, one has
$B_3=H$ and
$B_b-B_{b+1}=b\binom{2d-b-1}{d-2}\geq0$.
The coefficient-space overhead is lower order in $m$.
For even $d$ the last odd degree $b=d+1$ has only the first source,
whose dimension ratio is $(d+1)h\rho/(h+d)<1$.  There are no higher odd sources.
The number of mandatory odd Koszul boundaries, the product of the
even and odd generator counts, is constant on the independent-tuple
locus.  This witness therefore proves an open rank condition after
all high components are restored.  Homology under inclusion shows
that the background alone also has zero odd homology.  Dividing
out the ordinary $F$--background boundaries gives
\eqref{construct:relative-odd}; all boundaries between two odd
families have even parity.

\smallskip
\noindent\emph{The pure family.}
Finally, for odd $d$ a general space $U$ of the prescribed dimension
has $UX=S_{d+1}X$.  Here is a direct incidence proof.  For a target
covector let $k$ be the dimension of its contraction kernel in $X$.
Choosing that kernel costs $k(h-k)$ parameters; its annihilated
shadow has dimension at least $N_{d+1}(h)k/h$ by
Lemma~\ref{construct:incidence}.  Requiring $u$ general forms to
annihilate the remaining contractions costs $u(h-k)$ conditions.
The resulting incidence dimension is at most
\[
 (h-k)\bigl[N_{d+1}(h)/h+k-u\bigr]-1<0,
\]
for large $h$, since $u>N_{d+1}(h)/h+h$.
The full kernel is impossible.  This proves the pure cutoff, and it
can be intersected with all the preceding nonempty opens.
\end{proof}

\subsection{Surjectivity onto the positive target degrees}
\label{construct:targets-section}

It remains to fill the positive target rows. The convolution lemma
below converts multiplication in the $X$-variables into vector-valued
multiplication in the $Y$-variables, with an exact number of
generators. We then apply it to the prescribed families.

\begin{lemma}[Symmetric-power convolution]
\label{construct:convolution}
Let $a,e,m\geq1$.  On bases $v_0,\ldots,v_{a-1}$ of $V$,
$y_0,\ldots,y_{m-1}$ of $Y$, and $l_0,\ldots,l_{m+a-2}$ of $L$,
define $\phi(l_j)=\sum_{i+k=j}v_i\otimes y_k$.  Multiplication gives
an isomorphism
\[
 S_eL\otimes S_{a-1}Y\longrightarrow S_eV\otimes S_{a+e-1}Y.
\]
Thus $\binom{m+a+e-2}{e}$ vector forms of degree $e$, in
$\binom{a+e-1}{e}$ output directions, fill the entire indicated target.
\end{lemma}
\begin{proof}
If $N=a+e-1$ vectors in $V$ are in linear general position, their
products over all $e$-element subsets form a basis of $S_eV$.
For a subset $I$, a functional vanishing on its $a-1$ complementary
vectors and nonvanishing on its own vectors, raised to its $e$th
power, separates precisely that product.
Write $v(t)=\sum v_it^i$, $y(t)=\sum y_kt^k$, and
$l(t)=\sum l_jt^j$; then $\phi(l(t))=v(t)y(t)$.
A functional annihilating the claimed image annihilates
\[
 v(t_1)\cdots v(t_e)\otimes y(t_1)\cdots y(t_N)
\]
and, by permuting the $t_i$, the analogous expression for every
$e$-element subset.  Distinct $t_i$ give the preceding general-position
basis by the Vandermonde determinant.  Polynomial continuation then
shows that the functional annihilates all $S_eV\otimes S_NY$.
The dimensions agree by the factorial identity
\[
 \binom{m+a+e-2}{e}\binom{m+a-2}{a-1}
 =\binom{a+e-1}{e}\binom{m+a+e-2}{a+e-1}.\qedhere
\]
\end{proof}

\begin{proposition}[The target maps]
\label{construct:targets}
Use the quadratic endpoint and the theorem of Boij, Dannetun and
Lundqvist, stated in the introduction.
For the exact counts of Proposition~\ref{construct:inventory}, the
homogeneous positive components of $F,E_j,U$ fill every target of
$X$-degree $b\geq2$ in total degree $2d$.  Their deformed
families in Proposition~\ref{construct:background} consequently fill
all positive even target degrees, modulo lower even degrees.
After projecting a complement to the image in $S_{2d}Y$, all even
targets are filled.  These assertions hold simultaneously with every
background and product assertion above.
\end{proposition}
\begin{proof}
We treat the middle rows first, then rows three and four, and
finally row two, where two convolution constructions are needed.
The pure family fills the remaining highest rows.

\smallskip
\noindent\emph{The middle rows.}
Suppose $j<b<2j$ and a general
space of degree-$j$ forms in $X$, of dimension
$\lceil\tau h^j\rceil$, fills $S_bX$, where
$\tau>(b-j)!/b!$.  This follows from that theorem:
there is no degree-$b$ Koszul contribution, and
$N_b(h)-\tau h^jN_{b-j}(h)<0$ for large $h$.
Put $e=d-j$ and $a=d-b+j+1$.  The convolution lemma supplies blocks
with $\binom{2d-b}{d-j}$ output directions.  Round the number of
chosen output forms up to a multiple of this integer and apply
convolution independently to each block.  Multiplication by
$S_{b-j}X$ then fills
$S_bX\otimes S_{2d-b}Y$ using
\[
 \left[\frac{\tau h^j}
 {(d-j)!\binom{2d-b}{d-j}}+O_d(1)+O_h(m^{-1})\right]m^{d-j}
\]
generators.  The $O_d(1)$ term accounts for rounding the output count
and is absorbed by first choosing $h$ sufficiently large.  Strictly
greater counts preserve surjectivity by extension and rank openness.

Use $j=4$ for $b=5,6,7$.  Use each even $j\geq6$ for
$2j-4\leq b\leq\min(2j-1,d)$ in odd degree, or through $d-1$
in even degree.  These intervals cover every required row from five
onwards.  The largest threshold in an interval is its first one:
the ratio of consecutive thresholds is
\[
 \frac{b-j+1}{b+1}\frac{2d-b}{d+j-b}<1
 \quad(b\leq2j-2).
\]
At the first row it is precisely $\gamma_j$.
The prescribed factor $101/100$ therefore gives the desired strict
margin. Only target degrees below $2j$ occur in this application.

\smallskip
\noindent\emph{Rows three and four.}
For $j=2$, the quadratic theorem supplies output spaces filling
$S_3X$ at density $1/6$ and $S_4X$ at density $\rho_2/2$.
Convolution gives thresholds $\tau_3$ and $\tau_4$ for rows three
and four, respectively. For $3\leq d\leq8$, both are at most
$\gamma_2$ by definition. For $d\geq9$, we have $\gamma_2=\tau_4$
and $\tau_4/\tau_3=3\rho_2(2d-3)/(d-1)>1$.
The ratio increases with $d$, and at $d=7$ the inequality is
exactly $\rho_2>2/11$, which follows from $2/3<(9/11)^2$.
Both successful quadratic output spaces have dimension less than
$\dim D$.  Extend a successful one to a subspace of dimension
$\dim D$.  The flags with a successful smaller space form a
nonempty open incidence locus, dominating a nonempty open in the
Grassmannian of such $D$.  Thus a general $D$ admits the required
output space, and the convolution construction stays inside $D$.
This proves rows three and four with the imposed output restriction.

\smallskip
\noindent\emph{Row two.}
Two convolution constructions fill complementary parts of this row.
Write
$X=A\oplus B$ with $p=\dim A=h/4$, and put
\[
 q_1=\binom{2d-2}{d-1},\qquad
 b_1=\left\lceil\frac{p}{q_1}\right\rceil.
\]
Apply Lemma~\ref{construct:convolution} with $a=d$ and $e=d-1$
to $b_1$ blocks, and project their $b_1q_1$ output directions
surjectively onto $A$. This gives
\begin{equation}\label{construct:row-two-linear-count}
 b_1\binom{m+2d-3}{d-1}
\end{equation}
forms in $A\otimes S_{d-1}Y$ whose multiples by $S_{d-1}Y$
fill $A\otimes S_{2d-2}Y$. Their further multiples by $X$ fill
$(AX)\otimes S_{2d-2}Y$.

These forms fit inside the prescribed $F$ family. Indeed,
\begin{equation}\label{construct:row-two-margin}
 \frac{1}{4\binom{2d-2}{d-1}}<\rho_d.
\end{equation}
To see this, use
$H=\binom{2d-1}{d-1}=\frac{2d-1}{d}q_1<2q_1$
and $H\rho_d>1/2$. Since
$b_1=h/(4q_1)+O_d(1)$, first taking $h$ large makes
$b_1<h\rho_d$. Then taking $m$ large makes the count in
\eqref{construct:row-two-linear-count} smaller than
\[
 f=\frac{h\rho_d}{(d-1)!}m^{d-1}+O_h(m^{d-2}),
\]
by Proposition~\ref{construct:inventory}. Extend the constructed
family to the exact prescribed dimension $f$.

The remaining target is the quotient
$S_2X/(AX)\simeq S_2B$. Put
\[
 q_2=\binom{2d-2}{d-2},\qquad
 b_2=\left\lceil\frac{\dim S_2B}{q_2}\right\rceil.
\]
Convolution with $e=d-2$ and $a=d+1$, followed by a surjective
output projection, fills $S_2B\otimes S_{2d-2}Y$ with
$b_2\binom{m+2d-3}{d-2}$ forms. Its leading coefficient in $m$ is
\[
 \frac{b_2}{(d-2)!}
 =\frac{9h^2}{32(d-2)!\binom{2d-2}{d-2}}+O_d(h)
 =\tau_2h^2+O_d(h).
\]
This is strictly below the available coefficient $\alpha h^2$.
For $3\leq d\leq8$, this follows from
$\gamma_2\geq\tau_2$ and $\alpha=(101/100)\gamma_2$.
For $d\geq9$, use $\gamma_2=\tau_4$ and
\[
 \frac{\tau_2}{\tau_4}
 =\frac{9d}{32\rho_2(2d-3)}<1,
\]
which follows already for $d\geq7$ from $\rho_2>2/11$.
Thus the same order of choices, first $h$ and then $m$, absorbs
all rounding and gives at most the prescribed $e_2$ generators.

The subspace $D$ can be required to project surjectively onto
$S_2B$. Its codimension $c$ is smaller than $\dim(AX)$: use
\eqref{construct:detector-size} for $d\geq9$ and
\eqref{unified:D} for $3\leq d\leq8$. A general subspace of
this dimension therefore has a surjective restriction of the quotient
map. Lift the convolution forms through $D\twoheadrightarrow S_2B$
and extend to the prescribed $e_2$-dimensional family. The lifted
forms fill the quotient target, while the chosen $F$ forms fill
its kernel $(AX)\otimes S_{2d-2}Y$. Together they fill row two.

\smallskip
\noindent\emph{Simultaneity and the highest rows.}
These are witnesses for rank-open conditions on the same irreducible
parameter spaces as the background and outer conditions. Their
nonempty opens therefore intersect.

For odd $d$, the pure cutoff $UX=S_{d+1}X$ fills every row
$b\geq d+1$.  For even $d$, $U=S_dX$ fills every row $b\geq d$.
This completes the homogeneous target assertions.  Their nonvanishing
rank minors give nonempty opens in the same parameter spaces used
above.  For the deformed families, their lower components have
strictly smaller $X$-degree.  Descending elimination therefore gives
surjectivity onto positive even rows modulo the lower rows.  The
projection of a complement to $QS_dY$ makes the residual degree-zero
target equal to $QS_dY$, which $Q$ fills. All claims follow
by finite intersection of the established opens.
\end{proof}

\section{Product separation and the normal map}\label{normal:section}

The purpose of this appendix is to prove that a general scalar motion
of the outer generators has maximal normal rank.  There are two
ingredients.  First, we separate the symmetric products of those
generators from the background relations.  This gives an injective
coefficient map on the remaining homology.  Second, we bound the loci
of target covectors for which scalar contraction has a large kernel.
An incidence argument then gives the required rank.

We retain the exact counts and the notation of
Proposition~\ref{construct:inventory}.  In particular, $X$ and $Y$ have
dimensions $h$ and $m$, respectively, $s=d-1$, and
\[
 H=\binom{2d-1}{d-1},\qquad
 \rho=1-\sqrt{1-H^{-1}},\qquad
 f=\frac{h\rho}{(d-1)!}m^{d-1}+O_h(m^{d-2}).
\]
Every assertion below is made for fixed $d$ and $h$, and sufficiently
large $m$. The numerical estimates in this appendix are for $d\geq9$;
Appendix~\ref{unified:section} supplies their replacements for
$3\leq d\leq8$, with the same algebraic constructions and comparison
arguments. Products of subspaces always mean their images under
polynomial multiplication.  A tensor product in the source of a map,
on the other hand, denotes a formal source and is not identified with
its image without an injectivity assertion.

\subsection{Separation of products}

We will place the symmetric products of $F$ in one bidegree in the
$Y$-variables.  The next lemma ensures that the scalar relations
remain independent after that bidegree is removed.  Thus the two
kinds of products can be separated in a quotient.

\begin{lemma}[A deleted bidegree]\label{normal:deleted-profile}
Split $Y=A\oplus B$ into two subspaces whose dimensions differ by at
most one, and let $\mathcal P$ be any one full bidegree summand of
$S_{2d-2}(Y)$.  For all sufficiently large $m$ and every
$L_0\subset S_{d-2}(Y)$,
\begin{equation}\label{normal:deleted-shadow}
 \dim\bigl((S_d(Y)L_0+\mathcal P)/\mathcal P\bigr)
 \geq \frac25\frac{N_{2d-2}(m)}{N_{d-2}(m)}\dim L_0.
\end{equation}
Consequently, a general scalar family $Q^+\subset S_d(Y)$ of
dimension $(\rho/d!+o(1))m^d$ satisfies
\[
 Q^+\otimes S_{d-2}(Y)
       \lhook\joinrel\longrightarrow S_{2d-2}(Y)/\mathcal P.
\]
\end{lemma}

\begin{proof}
We first prove the shadow bound, then use it to exclude scalar
relations.  Put $s=d-1$.  Give a pair of monomials
$y^\alpha\mid y^\beta$, of
degrees $s-1$ and $2s$, the weight
$\prod_i\binom{\beta_i}{\alpha_i}$.  Every source row has total
weight $\binom{m+2s-1}{s+1}$ and every target column total weight
$\binom{2s}{s-1}$; their ratio is $N_{2s}(m)/N_{s-1}(m)$.
If $y^\alpha$ has $A$-degree $i$, the fraction of its row weight
in target $A$-degree $j$ is
\[
 \binom{s+1}{j-i}
 \frac{(\dim A+i)_{j-i}
 (\dim B+s-1-i)_{s+1-j+i}}{(m+s-1)_{s+1}},
\]
where $(a)_r=a(a+1)\cdots(a+r-1)$.  Uniformly in the finitely many
possible $i,j$, this tends to
$2^{-s-1}\binom{s+1}{j-i}\leq 1/2$.  Deleting one target
bidegree therefore retains at least $2/5$ of every source row for
large $m$.  Summing the weights proves
\eqref{normal:deleted-shadow} for a monomial subspace.  For general
$L_0$, pass to leading monomials: the products of a leading monomial
which survive the deleted bidegree are leading monomials of the
projected product image.  This proves the same bound for $L_0$.

To deduce scalar injectivity, compare this shadow with the number
of scalar parameters.  The coefficient of $m^d$ on the right,
per source dimension, is
$\sigma_d=\frac25(d-2)!/(2d-2)!$.  It is strictly greater than
$\rho/d!$, since
\[
 d!\sigma_d=\frac25\frac{2d-1}{(d-1)H},
 \qquad H\rho=\frac1{1+\sqrt{1-H^{-1}}}<\frac35.
\]
If a putative relation has coefficient span of dimension $\ell$,
its projective coefficient tuples have dimension at most
$\ell(\dim Q^++N_{d-2}(m)-\ell)-1$.  The equations on the scalar
family have rank at least
$\frac25 N_{2d-2}(m)\ell/N_{d-2}(m)$.
The strict leading inequality makes this rank larger than the
parameter count.  Projective incidence excludes every such relation
for a general family.
\end{proof}

\begin{samepage}
\begin{proposition}[Separation in the quadratic quotient]
\label{normal:detector}
Choose $L\leq h$ with $L>2^d\rho h$, put $c=L(L+1)/2$, and let
\[
 \Lambda:S_2(X)\longrightarrow k^c,\qquad D=\ker\Lambda
\]
be general.  Let $Q^+$ contain $Q$ and all the scalar families in the
prepared background, including one extra auxiliary generator when
needed.  Then $\operatorname{Sym}^2 F$ injects into
\begin{equation}\label{normal:detector-quotient}
 \frac{S_2(X)\otimes S_{2d-2}(Y)}
 {D\otimes S_{2d-2}(Y)+Q^+S_2(X)S_{d-2}(Y)}.
\end{equation}
If $c\geq2h-1$, the same assertion holds after adding
$\sum_{i=1}^v P_i(XS_{d-1}(Y))$ to the denominator, where
$P_i\in XS_{d-1}(Y)$ are general and $v$ is fixed independently of
$m$.  In particular,
\begin{equation}\label{normal:actual-product}
 \operatorname{Sym}^2F\lhook\joinrel\longrightarrow
             (S(X\oplus Y)/(W_{\rm bg}))_{2d}
\end{equation}
for either prepared background $W_{\rm bg}$ in
Proposition~\ref{construct:background}.
\end{proposition}
\end{samepage}

\begin{proof}
We construct a witness for the quotient injection, then include the
private columns and pass to the prepared background.

Use Lemma~\ref{products:matching} on equal-sized subspaces of the
two halves of $Y$, discarding one variable if necessary.  It gives a
space $C$ of dimension
$((2^{d-1}(d-1)!)^{-1}+o(1))m^{d-1}$ with independent symmetric
products, all in one bidegree summand $\mathcal P$.  Choose subspaces
$A_1,\ldots,A_L\subset C$, of dimensions differing by at most one
and adding to $f$.  The inequality $L>2^d\rho h$ ensures
$\dim A_i<\frac12\dim C$.  General choices have
$A_i\cap A_j=0$ for $i\ne j$.
For independent $x_1,\ldots,x_L\in X$, set
$F=\bigoplus_i x_iA_i$.  Its symmetric multiplication is injective:
diagonal products use the injection of $\operatorname{Sym}^2C$,
and a cross term uses the injection
$A_i\otimes A_j\longrightarrow\operatorname{Sym}^2C$.

Choose $\Lambda$ to be an isomorphism on
$\operatorname{Sym}^2\langle x_1,\ldots,x_L\rangle$.
The images of the products are still independent and lie in
$k^c\otimes\mathcal P$.  Lemma~\ref{normal:deleted-profile}
makes the scalar multiplication map injective modulo $\mathcal P$.
Its image therefore meets $k^c\otimes\mathcal P$ trivially,
which separates the products from the scalar denominator.  The scalar count is
unchanged to leading order by all the extra families, so the lemma
applies to the entire $Q^+$.

For the assertion with $P_i$, reserve variables $z_1,\ldots,z_v$,
construct $F,Q^+$ on the other variables, and specialize
$P_i=w_i z_i^{d-1}$.  A general $\Lambda$ is simultaneously
injective on every $w_iX$ and every $w_iX+w_jX$: the latter has
dimension $2h-1$ when $w_i,w_j$ are independent.  A monomial of
degree $2d-2$ is divisible by at most two of the private powers
$z_i^{d-1}$.  When two occur it is exactly
$z_i^{d-1}z_j^{d-1}$, and the two detected output spaces meet only
in $k\Lambda(w_iw_j)$.  Hence the $P$ multiplication map has
exactly its constant alternating relations.

It remains to separate these private-column products from the other
terms.  Every scalar product has total private-variable degree at most
$d-2$, whereas every $P$ product has a private exponent at least
$d-1$.  These images are disjoint.  Scalar injectivity in each
private-variable degree follows from
Lemma~\ref{normal:deleted-profile}, or its lower-degree restriction.
The $F$ products have private-variable degree zero and are separated
from the scalar image by the same lemma.  Thus a single polynomial
matrix has precisely the obligatory alternating kernel and an
independent $\operatorname{Sym}^2F$ summand.  This is its largest
possible rank, so the conclusion holds on a nonempty open set of
all the parameters.

To obtain the assertion for the actual background quotient, extract
$X$-degree two from an alleged relation in
\eqref{normal:actual-product}.  Every quadratic high component of
the background lies in $D$; components of higher $X$-degree do not
contribute.  The scalar contributions all belong to $Q^+$.
For odd $d$, the only additional term is
$\sum P_i(XS_{d-1}(Y))$, already included above.  For even $d$,
the quadratic tails of the pure generators lie in $D$ as well.
The asserted quotient injection therefore excludes the relation.
\end{proof}

\subsection{The odd coefficient and target spaces}

All parities in what follows refer to $X$-degree.  By
Proposition~\ref{construct:background}, the prepared background has
only even first homology, namely the included homology from $S(Y)$,
and adjoining $F$ creates no odd first homology.  The normal map
will take the remaining even homology to the odd cokernel.

We now describe the source of scalar contraction and the dual of its
target.  In even generating degree these spaces split by $X$-degree.
In odd generating degree the relations $U+P$ couple the lowest and
top components; we keep that coupling explicit.

\smallskip\noindent\emph{Even generating degree.}
Put $I_0=(Q,F)$ and $R_0=S(X\oplus Y)/I_0$.  The odd
part of its degree-$d$ component is
\begin{equation}\label{normal:even-source}
 V=V_1\oplus\bigoplus_{\substack{3\leq t\leq d-1\\t\text{ odd}}}V_t,
 \qquad
 V_1=\frac{XS_{d-1}(Y)}{F},\qquad
 V_t=S_t(X)S_{d-t}(Y).
\end{equation}
Define, for every odd $1\leq t\leq2d-1$,
\begin{equation}\label{normal:even-targets}
 T_t=\frac{S_t(X)S_{2d-t}(Y)}
 {F S_{t-1}(X)S_{d+1-t}(Y)+Q S_t(X)S_{d-t}(Y)},
\end{equation}
omitting any summand having a negative index.  Homogeneity gives
the exact decomposition
\begin{equation}\label{normal:even-dual}
 \Lambda_0=((R_0)_{2d}^{\rm odd})^*
                 =\bigoplus_{\substack{1\leq t\leq2d-1\\t\text{ odd}}}T_t^*.
\end{equation}
In particular, the summands with $t>d-1$ are retained, even though
they do not occur in the coefficient space $V$.
Every remaining generator has the form $B_i+p_i$, with $B_i$ of
positive even $X$-degrees and $p_i\in S_d(Y)$.  The $B_i$ include
the mixed pure generators $U_i+(P_2)_i$.

\smallskip\noindent\emph{Odd generating degree.}
Put instead $I_0=(Q,F,U+P)$.  Choose a vector-space
complement $C_d$ of $U$ in $S_d(X)$, and write $B_d=S_d(X)/U$.
Eliminating the degree-$d$ relations $U_i=-P_i$ gives
\begin{equation}\label{normal:odd-source}
 V=\frac{XS_{d-1}(Y)}{F}
 \oplus\bigoplus_{\substack{3\leq t\leq d-2\\t\text{ odd}}}
              S_t(X)S_{d-t}(Y)\oplus C_d.
\end{equation}
This is a vector-space decomposition of the quotient.
The target equations couple its first and last terms.  To control
those equations, we first establish a shadow estimate after
projection modulo $U$.

\begin{lemma}[The projected top degree]\label{normal:top}
For odd $d\geq9$, put $a=N_{d-1}(h)$, $u=\dim U$, and
$b=N_d(h)-u$.  For general $U$ and sufficiently large $h$,
\begin{equation}\label{normal:projected-shadow}
 \dim(XL_0\bmod U)\geq\frac ba\dim L_0
 \quad\text{for every }L_0\subset S_{d-1}(X),
 \qquad \frac ba\geq\frac h{2d}.
\end{equation}
With $\delta=1/(100(2d)!)$, the map
\begin{equation}\label{normal:top-injection}
 \bigl(F\otimes S_{d-1}(X)Y\bigr)
 \oplus\bigl(Q^+\otimes B_d\bigr)
                 \longrightarrow B_d\otimes S_d(Y)
\end{equation}
is generically injective when $Q^+$ consists of $Q$ and
$\lfloor\delta m^d\rfloor$ additional general scalar forms.
Consequently, if
\begin{align*}
 T_d^{\rm raw}
  &=\frac{S_d(X)S_d(Y)}{FS_{d-1}(X)Y+QS_d(X)},\\
 J_d&=\frac{B_d\otimes S_d(Y)}
             {\overline{FS_{d-1}(X)Y}+Q B_d},
\end{align*}
there is an exact sequence
\begin{equation}\label{normal:top-sequence}
 0\longrightarrow U\otimes(S_d(Y)/Q)
 \longrightarrow T_d^{\rm raw}\longrightarrow J_d
 \longrightarrow0.
\end{equation}
Moreover, every $L_0\subset B_d$ satisfies
\begin{equation}\label{normal:top-scalar-shadow}
 \dim(S_d(Y)L_0\text{ in }J_d)
          \geq\lfloor\delta m^d\rfloor\dim L_0.
\end{equation}
\end{lemma}

\begin{proof}
We first prove the projected shadow estimate.  The ordinary
normalized multiplication estimate gives
$\dim XL_0\geq N_d(h)\dim L_0/a$.  We use the following elementary
projection observation.  Suppose a family of subspaces indexed by
$\operatorname{Gr}(\ell,a)$ has dimension at least
$(u+b)\ell/a$ in an ambient space of dimension $u+b$.
For one such subspace of dimension $w$, the condition that projection
modulo a $u$-plane have rank less than $b\ell/a$ is a Schubert
condition of codimension greater than
\[
 \frac{u\ell}{a}\frac{b(a-\ell)}a
       =\frac{ub}{a^2}\ell(a-\ell).
\]
Indeed, writing the intersection dimension as $r$, its codimension
is $r(b-w+r)$, and rank failure gives
$r>w-b\ell/a\geq u\ell/a$.
If $ub>a^2$, this exceeds the dimension $\ell(a-\ell)$ of the
indexing Grassmannian, so a general $u$-plane has no such failure.
The case $\ell=a$ is immediate.  In the present situation
\[
 \frac{ub}{a^2}
 =\left(\frac{2(d-1)}{d^2(d+1)^2}+o(1)\right)h^2,
 \qquad
 \frac{b}{ah}\longrightarrow\frac{d-1}{d(d+1)}>
                                           \frac1{2d}.
\]
This proves \eqref{normal:projected-shadow}.  Its nonempty open set
meets the open where $UX=S_{d+1}(X)$.

We next use this estimate to prove injectivity of
\eqref{normal:top-injection}.  Apply the two-family coefficient
incidence estimate of Lemma~\ref{construct:incidence}.
By torus degeneration in $Y$ and the divisibility coupling, the
projected $X$ estimate tensorizes with multiplication in $Y$.
The $F$ parameter action therefore has normalized shadow at least
$(b/a)N_d(m)/m$, and the scalar parameter action has shadow
$N_d(m)$.  With $\sigma=b/a$, the limiting sum of the dimension ratios is
\[
 \frac{dh\rho}{\sigma}+\rho+d!\delta
 \leq(2d^2+1)\rho+d!\delta<1.
\]
For example, $H>4d^2+3$ for $d\geq9$ and
$\rho<1/(2H-1)$ give $(2d^2+1)\rho<1/4$, while
$d!\delta<1/100$.  The coefficient-space overhead is of smaller
order in $m$.  Thus the displayed polynomial map is injective.
At $Q^+=Q$ this says exactly that its image has no unintended
intersection with $U\otimes S_d(Y)$, giving
\eqref{normal:top-sequence}.

Finally, fix one successful additional scalar family.  Its tensor product with every $L_0\subset B_d$ injects
into $J_d$, proving \eqref{normal:top-scalar-shadow} simultaneously
for all $L_0$.
\end{proof}

We can now describe the coupling between the lowest and top target
components.  Let $T_1$ be the outer quotient
\[
 T_1=\frac{XS_{2d-1}(Y)}{FS_d(Y)+QXS_{d-1}(Y)}.
\]
For odd $d$, a covector on the quotient by $I_0$ must satisfy
\begin{equation}\label{normal:affine-top}
 \lambda_d(U_i p)=-\lambda_1(P_i p),
                 \qquad p\in S_d(Y)/Q.
\end{equation}
Sequence~\eqref{normal:top-sequence} shows that every
$\lambda_1\in T_1^*$ extends across these equations.  The space of
extensions is an affine translate of $J_d^*$, and its direction has
the scalar shadow \eqref{normal:top-scalar-shadow}.  Thus the top
covector is not chosen independently of $\lambda_1$.

Multiplying the same relations by positive even coefficients gives
the remaining equations.  For every
$v\in S_{2r}(X)S_{d-2r}(Y)$, they are
\begin{equation}\label{normal:higher-top-equations}
 \lambda_{d+2r}(U_i v)
       =-\lambda_{1+2r}(P_i v),
       \qquad1\leq r\leq(d-1)/2.
\end{equation}
Their number is at most
\begin{equation}\label{normal:higher-cost}
 H_0=u\sum_{r=1}^{(d-1)/2}N_{2r}(h)N_{d-2r}(m)
                              =O_h(m^{d-2}).
\end{equation}
For the dimension estimate below, we first omit these higher
equations.  Allow the higher odd target covectors to be free, impose
all the low $Q,F$ quotient conditions and
\eqref{normal:affine-top}, and call the resulting vector space
$\Lambda_{\rm amb}$.  If
$\Lambda_0=((S(X\oplus Y)/I_0)_{2d}^{\rm odd})^*$, then
\begin{equation}\label{normal:ambient-cost}
 \dim\Lambda_{\rm amb}\leq\dim\Lambda_0+H_0.
\end{equation}
Thus omitting the higher equations increases the dimension by at
most $H_0$.  No extension assertion for
\eqref{normal:higher-top-equations} is needed: their possible
inconsistency can only reduce the dimension.

\subsection{Scalar contraction on the full odd cokernel}

In either parity let $V$ be the space just defined and put
$D_V=\dim V=O_h(m^{d-1})$.  For $\lambda\in\Lambda_0$, define the
scalar contraction
\begin{equation}\label{normal:contraction}
 C_\lambda:V\longrightarrow S_d(Y)^*,\qquad
 C_\lambda(v)(p)=\lambda(pv).
\end{equation}
All products here take place in the quotient by $I_0$.
The remaining even generators are denoted $B_i+p_i$, $1\leq i\leq e$.
For odd $d$ these are the $E_j+a_j$; for even $d$ they include the
mixed pure generators.  In both cases $e=O_h(m^{d-2})$.
Let $J$ be the odd degree-$2d$ quotient after their addition, and
write $j_0=\dim J$ at general parameters.

The next proposition bounds the covectors for which this contraction
has a large kernel.  Its proof has two incidence counts: first over
the source components, then over the scalar terms $p_i$.  Keeping
the second count in the common parameter space gives the exact
cancellation needed in the final bound.

\begin{proposition}[All covector strata]\label{normal:strata}
There is $\xi >0$ such that, for every integer $k\geq1$ and all
sufficiently large $m$,
\begin{equation}\label{normal:final-strata}
 \dim\{[\lambda]\in\mathbb P(J^*):
                  \dim\ker C_\lambda\geq k\}
                      \leq j_0-\xi m^d k-1.
\end{equation}
The assertion holds on a nonempty open set of the common parameter
space of the construction.
\end{proposition}

\begin{proof}
\emph{Scalar estimates on the separate components.}
The strong outer estimate
(Theorem~\ref{construct:outer-strata}) supplies $c_1>0$ with
\begin{equation}\label{normal:outer-stratum}
 \dim\{[\lambda_1]\in\mathbb P(T_1^*):
       \dim\ker(C_{\lambda_1}|_{V_1})=k_1\}
                 \leq\dim T_1-c_1m^d k_1-1.
\end{equation}
For every other non-top source layer $V_t$, the quotient $T_t$
defined by \eqref{normal:even-targets} has a uniform scalar shadow
of order $m^d$.  Indeed, append $\lfloor\delta m^d\rfloor$
general scalar forms to $Q$, with $\delta=1/(100(2d)!)$.
The two-family incidence estimate has unaugmented limiting dimension ratio
\[
 \rho\left[
 \frac{th}{h+t-1}\binom{2d-t}{d-1}+\binom{2d-t}{d}
 \right]<H\rho<\frac{501}{1000}.
\]
The additional scalar dimension ratio is
$\delta(2d-t)!/(d-t)!\leq1/100$.  Thus the enlarged polynomial map is injective, and a successful additional family
shows that, for every $L_0\subset V_t$,
\begin{equation}\label{normal:middle-scalar-shadow}
 \dim(S_d(Y)L_0\text{ in }T_t)
                   \geq\lfloor\delta m^d\rfloor\dim L_0.
\end{equation}
There are only finitely many source layers, so all these additional
families can be chosen simultaneously.  They establish estimates;
they are not added to the generator count.

\smallskip\noindent\emph{Combining the source components.}
Work first on the locus $\lambda_1\ne0$.  Append the source
components in increasing $X$-degree, and let $k_t$ be the increase
in kernel dimension when $V_t$ is appended.  The new part of the
kernel projects to a $k_t$-plane $L_0$ in $V_t$.  Relative to this
projection, it is described by a linear map from $L_0$ to the earlier
source modulo its kernel.  Choosing this plane and this map requires
at most $k_tD_V$ parameters.

Once the graph is fixed, the earlier covector components prescribe
the contraction on $L_0$.  Equivalently, they prescribe the new
covector on $S_d(Y)L_0$.  By
\eqref{normal:middle-scalar-shadow}, this imposes at least
$\lfloor\delta m^d\rfloor k_t$ affine conditions.  Inconsistent
prescriptions give an empty fiber.  For odd $d$, the same argument
at the top takes place in the affine fiber
\eqref{normal:affine-top} and uses
\eqref{normal:top-scalar-shadow}.

The count must also include target components that do not occur in
the source.  In even degree we retain the dimensions of every
unused high target summand in \eqref{normal:even-dual}.  In odd
degree we work in the entire ambient space and allow for the loss
\eqref{normal:ambient-cost}.  The parameter costs are of smaller
order than the scalar conditions just obtained.  Combining these
observations with
\eqref{normal:outer-stratum}, and using
$D_V=O_h(m^{d-1})$ and $H_0=O_h(m^{d-2})$, gives $c_2>0$ such that
\begin{equation}\label{normal:initial-strata}
 \dim\{[\lambda]\in\mathbb P(\Lambda_0):\lambda_1\ne0,
                      \dim\ker C_\lambda=k\}
             \leq\dim\Lambda_0-c_2m^d k-1
 \qquad(k\geq1).
\end{equation}
For $k=0$ we use $\dim\Lambda_0-1$.

\smallskip\noindent\emph{Imposing the remaining scalar terms.}
We now pass from $\Lambda_0$ to $J^*$ by varying all the scalar
terms $p_i$ in their common parameter space.  First record the
codimension of $J^*$ at general parameters.  Odd homology vanishes
both before and after adding the $e$ remaining even generators.  Their relative
odd coefficient map is consequently injective:
\[
 k^e\otimes V\lhook\joinrel\longrightarrow
                   (S(X\oplus Y)/I_0)_{2d}^{\rm odd}.
\]
Here all old--new constant Koszul relations have already been
removed by passing to $V$, and products of two new even generators
have even parity.  We therefore have the exact identity
\begin{equation}\label{normal:baseline}
                \dim\Lambda_0=j_0+eD_V.
\end{equation}
For fixed $\lambda$ with contraction kernel dimension $k$, its
annihilation of the $i$th new generator means
\[
 \lambda(B_i v)+C_\lambda(v)(p_i)=0\qquad(v\in V).
\]
If consistent, this imposes exactly $D_V-k$ independent affine
conditions on the scalar form $p_i$.  Thus the entire common
scalar family imposes $e(D_V-k)$ conditions.  Subtracting these
from \eqref{normal:initial-strata} and using
\eqref{normal:baseline} proves, for general scalar parameters,
\[
 \dim\{[\lambda]\in\mathbb P(J^*):\lambda_1\ne0,
                  \dim\ker C_\lambda=k\}
 \leq j_0-(c_2m^d-e)k-1.
\]

\smallskip\noindent\emph{The locus with zero lowest component.}
To complete the count, we show that there is no nonzero covector in
$J^*$ with $\lambda_1=0$.  Use the target surjections of
Proposition~\ref{construct:targets} in increasing odd $X$-degree.
If $a_i$ is the largest $X$-degree of $B_i$, its equation in target
degree $t$ has the form
\[
 \lambda_t(B_i^{[a_i]}v)
 +\sum_{0<b<a_i}\lambda_{t-a_i+b}(B_i^{[b]}v)
 +\lambda_{t-a_i}(p_i v)=0.
\]
All indices except $t$ are smaller.  Vanishing of the earlier
covectors thus forces annihilation of the split target image, and
the surjection forces $\lambda_t=0$.  In odd degree this deals
with $3\leq t\leq d$; for $t\geq d+2$, equations
\eqref{normal:higher-top-equations} and $UX=S_{d+1}(X)$ give
the same conclusion.  In even degree, the pure family spanning
$S_d(X)$ deals with every $t\geq d+1$, its quadratic tail using
only smaller indices.  Hence every component vanishes.

We have therefore covered every nonzero target covector.  Since
$e=O_h(m^{d-2})$, we may replace $c_2m^d-e$ by $\xi m^d$
with fixed $\xi >0$.  Taking the finite union of the exact strata
of dimensions at least $k$ gives \eqref{normal:final-strata}.
All polynomial rank conditions used above hold on nonempty opens.
The scalar-incidence bounds also hold on a nonempty open by
projective fiber-dimension semicontinuity.  Their finite
intersection supplies the final assertion.
\end{proof}

\subsection{From coefficient maps to maximal normal rank}

We now turn the covector estimate into a rank statement for a
first-order deformation.  We begin with the elementary fact that
rank gained by the normal map lowers the dimension of homology.
Given independent degree-$d$ generators $g_i$ and a motion
$g_i(\epsilon)=g_i+\epsilon p_i$, the first derivative induces
\begin{equation}\label{normal:derivative}
 \partial_p:H_1(g;S)_{2d}\longrightarrow(S/(g))_{2d},
 \qquad
 \left[\sum_i e_i\otimes a_i\right]\longmapsto
                      \left[\sum_i p_i a_i\right].
\end{equation}
It is well-defined: a constant Koszul boundary maps to an element
of the ideal $(g)$.

\begin{lemma}[First derivative and rank]\label{normal:rank-lifting}
If \eqref{normal:derivative} has rank $r_0$, the degree-$2d$ first
homology of a general member of the motion has dimension at most
$\dim H_1(g;S)_{2d}-r_0$.
\end{lemma}

\begin{proof}
The constant Koszul image is a subbundle while the generators stay
independent.  Divide the coefficient bundle by it and choose local
complements to the kernel and image of the resulting matrix at
$\epsilon=0$.  An invertible block may be eliminated.  The
remaining block vanishes at zero and its coefficient of $\epsilon$
is the map from the old kernel to the old cokernel in
\eqref{normal:derivative}.  A nonzero $r_0$-minor of this
coefficient gives an $r_0$-minor of the remaining block with
nonzero leading term.  The generic rank increases by at least
$r_0$, as asserted.
\end{proof}

\begin{proposition}[Maximal rank of the first normal map]\label{normal:rank}
Let $K$ be the naturally retained homology from $S(Y)$ in a prepared
background, let $\mathcal H$ be the even homology after adjoining
$F$, modulo $K$, and put $a_0=\dim\mathcal H$.  Scalar motions
$F_i\mapsto F_i+\epsilon z_i$, $z_i\in S_d(Y)$, induce a map
\[
                 \partial_z:\mathcal H\longrightarrow J
\]
of rank $\min(a_0,j_0)$ for general $z$.  The same conclusion
holds after the even perturbation in Section~\ref{normal:repair-section}.
\end{proposition}

\begin{proof}
We first identify the remaining homology with a subspace of the
coefficients of $F$, and then apply the covector estimate to scalar
motions of those generators.  The coefficient map is
\begin{equation}\label{normal:coefficient-inclusion}
                \mathcal H\lhook\joinrel\longrightarrow k^f\otimes V.
\end{equation}
To define it, take the coefficients of the $F$ generators in a
cycle and reduce them modulo the degree-$d$ relations of the
other generators and $F$.  Background cycles and constant Koszul boundaries give zero,
so the map is well-defined.

To prove injectivity, suppose that the resulting coefficients
vanish.  Then subtract old--new boundaries to make all $F$ coefficients
constant combinations of the $F_i$.  Modulo alternating
combinations the remaining relation is a symmetric $F$ product.
Proposition~\ref{normal:detector} makes that product zero only
when the symmetric coefficient is zero.  Subtracting the
remaining alternating boundary leaves a background cycle, hence
an element of $K$.  This proves injectivity of
\eqref{normal:coefficient-inclusion}.

It remains to prove maximal rank.  For
$[\lambda]\in\mathbb P(J^*)$ with
$\dim\ker C_\lambda=k$, the kernel of
$\operatorname{id}_{k^f}\otimes C_\lambda$ has dimension $fk$.
Its restriction to \eqref{normal:coefficient-inclusion} therefore
has rank at least $a_0-fk$.  Equivalently, the equations
$\lambda\partial_z=0$ impose at least $a_0-fk$ linear conditions
on the scalar motion $z=(z_1,\ldots,z_f)$.
Consider the incidence of scalar motions and nonzero target
covectors that annihilate their image.  Together with
\eqref{normal:final-strata}, the preceding count bounds its
dimension by
\[
 \dim(S_d(Y)^f)+j_0-a_0-1-(\xi m^d-f)k.
\]
The same formula without the last term holds for $k=0$.
Since $f=O_h(m^{d-1})$, its last coefficient is positive for
large $m$.  Thus a general motion has no nonzero annihilator when
$a_0\geq j_0$; when $a_0<j_0$, its projective annihilator has
dimension at most $j_0-a_0-1$.  These statements say precisely
that $\partial_z$ has rank $\min(a_0,j_0)$.  Cycles from $S(Y)$ have
zero $F$ coefficients and remain unchanged.
The compatibility with the perturbation of the distinguished generator is proved in
Lemma~\ref{normal:mark-compatibility}.
\end{proof}

\section{Quadratic generators}\label{low:section}

For quadratic generators, the induction adds three variables at a time.
We begin with a fixed block in those variables, then construct a
multiplication module whose images admit uniform dimension bounds.
These bounds give the incidence estimates needed to choose the
mixed generators and their deformations simultaneously.

When the characteristic is different from two, the resulting recurrence
combines with Theorem~\ref{uc:eventual-zero}. In characteristic two,
we retain a surviving square in the same construction and start from
three explicit initial dimensions. The two arguments share the block
and multiplication estimates developed first.

\subsection{A three-variable quadratic block}\label{low2:tb:section}

The induction uses four fixed quadrics in the new variables.
Their quotient is concentrated in degrees zero, one, and two,
with a two-dimensional last component. This makes the mixed
multiplication maps small enough to describe explicitly. We also
record the cubic relations and the coefficient maps on quartic
homology, since both enter the deformation after this block is
combined with the forms in $Y$.

Let $X=\langle x,y,z\rangle$ and set
\begin{equation}\label{low2:tb:quadrics}
 h_1=xy,\qquad h_2=xz,\qquad h_3=yz,\qquad
 h_4=x^2+y^2+z^2,\qquad Q_X=\langle h_1,h_2,h_3,h_4\rangle.
\end{equation}
Write $B=\operatorname{Sym}(X)/(Q_X)$ and $P=B_2$.
We use the following coordinates throughout this section:
\begin{equation}\label{low2:tb:quotient}
 P=\langle u,v\rangle,\qquad
 u=[x^2],\quad v=[y^2],\quad [z^2]=-u-v.
\end{equation}

\begin{lemma}\label{low2:tb:pure}
The Hilbert function of $B$ is $(1,3,2)$. The cubic multiplication
map $Q_X\otimes X\to\operatorname{Sym}^3X$ has kernel basis
\[
 (z,-y,0,0),\qquad (z,0,-x,0).
\]
The degree-four first Koszul homology $H_X$ of $Q_X$ has dimension
three, with basis represented by
\begin{equation}\label{low2:tb:quarticcycles}
 \xi_1=(z^2,-yz,0,0),\qquad
 \xi_2=(-yz,y^2,0,0),\qquad
 \xi_3=(-xz,0,x^2,0).
\end{equation}
Reduction of the multiplier on $h_a$ modulo $Q_X$ induces a coefficient
map $R_a:H_X\to P$. In the indicated bases, these maps are
\begin{equation}\label{low2:tb:coefficientmaps}
 \begin{aligned}
 R_1&=\begin{pmatrix}-1&0&0\\-1&0&0\end{pmatrix},&
 R_2&=\begin{pmatrix}0&0&0\\0&1&0\end{pmatrix},\\
 R_3&=\begin{pmatrix}0&0&1\\0&0&0\end{pmatrix},& R_4&=0.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Every mixed cubic is divisible by $xy$, $xz$, or $yz$.
Multiplying $h_4$ by each variable then shows that the pure cubes
also belong to $(Q_X)$. This proves the Hilbert function and cubic
surjectivity. The cubic kernel has dimension $4\cdot3-10=2$;
the two displayed independent relations form a basis.

Quartic multiplication is also onto. Its kernel has dimension
$4\cdot6-15=9$, and its incoming Koszul space has dimension
$\binom42=6$. Thus $\dim H_X=3$. The vectors
\eqref{low2:tb:quarticcycles} are cycles. Their coefficient reductions
are \eqref{low2:tb:coefficientmaps}, which are independent as vectors
in $P^{\oplus4}$. Incoming Koszul cycles reduce to zero. The three
classes are therefore independent in homology and form a basis.
\end{proof}

We will separate coefficient contributions by applying a scalar
functional on the two-dimensional space $P$. Choose
$\omega\in k\setminus\{0,-1\}$, and define $\ell\in P^*$
and $s\in P$ by
\begin{equation}\label{low2:tb:scalar}
 \ell(u)=1,\qquad\ell(v)=\omega,\qquad s=\omega u-v.
\end{equation}
Then $\ell(u)=1$, $\ker\ell=ks$, and
\begin{equation}\label{low2:tb:scalarcoefficient}
 \begin{pmatrix}\ell R_1\\\ell R_2\\\ell R_3\\\ell R_4\end{pmatrix}
 =\begin{pmatrix}-(1+\omega)&0&0\\0&\omega&0\\0&0&1\\0&0&0\end{pmatrix}.
\end{equation}
Thus the scalar coefficient map is injective: its first three rows
have nonzero determinant $-\omega(1+\omega)$. In particular, scalar
contraction by $\ell$ still detects every class in $H_X$.
At the same time, it kills every contribution in the direction $s$.
These two properties will separate the pure and distinguished
contributions in Proposition~\ref{low2:tb:augmented}.

\subsubsection{Middle multiplication}

We grade products by their degrees in $X$ and $Y$, in that order.
Let $Y$ have dimension $m$, let $Q\subset\operatorname{Sym}^2Y$
have dimension $q$, and put $A_2=\operatorname{Sym}^2Y/Q$.
The mixed generators form a $c$-plane $E\subset X\otimes Y$.
Their multiplication into bidegree $(2,2)$, after quotienting by
the pure generators, is
\begin{equation}\label{low2:tb:middlemap}
 F_{22}:E\otimes X\otimes Y\longrightarrow P\otimes A_2,
 \qquad g\otimes a\otimes b\longmapsto gab.
\end{equation}

\begin{proposition}\label{low2:tb:middle}
Suppose $0\le c\le3m$ and $0\le q\le\binom{m+1}{2}$.
The map \eqref{low2:tb:middlemap} is surjective for general $E,Q$ if
either
\begin{enumerate}
 \item $c\ge\lceil m/2\rceil$; or
 \item $2c\le m$ and, with $w=m-2c$,
 \begin{equation}\label{low2:tb:middlecount}
  q\ge cw+\binom{w+1}{2}.
 \end{equation}
\end{enumerate}
In the first case there is a choice of $E$ that works for every $Q$.
\end{proposition}

\begin{proof}
We construct $E$ using two-dimensional blocks of $Y$. First we check
the diagonal and pair components of their products, then handle
any remaining variables.
For $a x+b y+d z\in X$, multiplication from $X$ to $P$ is represented
by
\[
 M(a,b,d)=\begin{pmatrix}a&0&-d\\0&b&-d\end{pmatrix}.
\]
On a two-dimensional block $Y_i=\langle t_i,w_i\rangle$, choose
\begin{equation}\label{low2:tb:mixedgenerator}
 g_i=(x+z)t_i+(y+z)w_i.
\end{equation}
Write
\[
 M_0=\begin{pmatrix}1&0&-1\\0&0&-1\end{pmatrix},\qquad
 M_1=\begin{pmatrix}0&0&-1\\0&1&-1\end{pmatrix}.
\]
The diagonal component
$g_i\otimes X\otimes Y_i\to P\otimes\operatorname{Sym}^2Y_i$
has matrix
\begin{equation}\label{low2:tb:diagonal}
 D=\begin{pmatrix}M_0&0\\M_1&M_0\\0&M_1\end{pmatrix}.
\end{equation}
This square matrix is invertible. A kernel pair $(a,b)\in X\oplus X$
satisfies $M_0a=M_1b=0$, whence $a=\alpha y$ and $b=\beta x$.
The middle equation is then $(\beta,\alpha)=0$.

For two distinct blocks, consider
\[
 (g_i\otimes X\otimes Y_j)\oplus(g_j\otimes X\otimes Y_i)
 \longrightarrow P\otimes Y_i\otimes Y_j.
\]
A covector in its cokernel has coordinates
$\lambda_{ab}=(u_{ab},v_{ab})$, $a,b\in\{0,1\}$.
Annihilation of the first summand gives
\[
 u_{0b}=0,\qquad v_{1b}=0,\qquad v_{0b}+u_{1b}=0,
\]
and annihilation of the second gives
\[
 u_{a0}=0,\qquad v_{a1}=0,\qquad v_{a0}+u_{a1}=0.
\]
The first two equations in each family force all coordinates to
vanish except possibly $v_{00}$ and $u_{11}$. The remaining equations
force these to vanish as well. Thus every pair component is onto.

If $m$ is even, these diagonal and pair components prove surjectivity
with $c=m/2$ and $Q=0$. If $m$ is odd, use two-dimensional blocks
and one last variable $t_*$. The additional generator
$g_*=(x+y)t_*$ fills its diagonal and every pair involving $t_*$,
since multiplication by $x+y$ maps $X$ onto $P$. Enlarging $E$ and
passing to a quadratic quotient on $Y$ preserve surjectivity. This
proves the first assertion.

For the second assertion, decompose
\[
 Y=Y_1\oplus\cdots\oplus Y_c\oplus Z,\qquad \dim Z=w,
\]
and use \eqref{low2:tb:mixedgenerator} on the $c$ two-dimensional blocks.
Their diagonal and pair components are onto. For a basis variable
$z_b\in Z$, the component into $P\otimes Y_i z_b$, in coordinates
$(u t_i,v t_i,u w_i,v w_i)z_b$, is
\begin{equation}\label{low2:tb:cross}
 (a,b,d)\longmapsto(a-d,-d,-d,b-d).
\end{equation}
It has rank three and cokernel functional $(0,1,-1,0)$.
Including the quadric $t_i z_b$ in $Q$ removes this remaining
cokernel direction: $v\otimes t_i z_b$ has cokernel coordinate one.

Take $Q$ to contain all $cw$ monomials $t_i z_b$ and all
$\binom{w+1}{2}$ quadratic monomials in $Z$. The latter remove the
entire component $P\otimes\operatorname{Sym}^2Z$. These quadrics in
$S_2Y$ are independent, so \eqref{low2:tb:middlecount} allows their
extension to a $q$-plane. Every component is now onto. Surjectivity
is open on the irreducible product of Grassmannians parametrizing
$E,Q$, which proves the generic assertion.
\end{proof}

\subsubsection{The coefficient map in bidegree \texorpdfstring{$(3,1)$}{(3,1)}}

The next coefficient map records how a relation in bidegree $(3,1)$
responds when the pure quadrics $h_a$ move. Let $K_{31}$ be the
bidegree-$(3,1)$ first Koszul homology of $Q_X\oplus E$.
Cubic surjectivity in Lemma~\ref{low2:tb:pure} gives
\begin{equation}\label{low2:tb:k31dimension}
 \dim K_{31}=12m+6c-10m-4c=2m+2c.
\end{equation}
Put $P_1=(X\otimes Y)/E$. A cycle is an equality
\[
 \sum_jg_j a_j=\sum_{a=1}^4h_a b_a,
 \qquad a_j\in\operatorname{Sym}^2X,\quad b_a\in X\otimes Y.
\]
Reducing the $b_a$ modulo $E$ defines a coefficient map
\begin{equation}\label{low2:tb:k31trace}
 K_{31}\longrightarrow P_1^{\oplus4}.
\end{equation}

\begin{lemma}\label{low2:tb:k31injective}
For $c\le m$ and general $E$, the map \eqref{low2:tb:k31trace} is injective.
Consequently, if $D\subset P_1$ has dimension $\delta$, its composition
with $(P_1/D)^{\oplus4}$ has rank at least $2m+2c-4\delta$.
\end{lemma}

\begin{proof}
It suffices that polynomial multiplication
\[
 E\otimes\operatorname{Sym}^2X\longrightarrow
 \operatorname{Sym}^3X\otimes Y
\]
be injective. This is a nonempty open condition when $c\le m$:
take $E=x\otimes L$ for a $c$-plane $L\subset Y$, and use
independence of a basis of $L$ followed by cancellation of $x$.

If a cycle lies in the kernel of \eqref{low2:tb:k31trace}, write
$b_a=\sum_j\beta_{aj}g_j$. Its equation becomes
\[
 \sum_jg_j\left(a_j-\sum_a\beta_{aj}h_a\right)=0.
\]
Polynomial injectivity gives $a_j=\sum_a\beta_{aj}h_a$.
The original cycle is therefore a linear combination of incoming
Koszul boundaries between the pure and mixed generators. This proves
injectivity. The last assertion follows because $D^{\oplus4}$ has
dimension $4\delta$.
\end{proof}

\subsubsection{The coefficient of a distinguished quadric}

Later we will move one distinguished generator in $S(Y)$ in the
$X$-quadratic direction $s$. Its possible coefficients form a
subspace $U\subset A_2$. We need those contributions to be independent
of both the mixed products and the contributions from $H_X$.
The next statement achieves this for every $U$ at once. Write
$\alpha=\dim A_2=\binom{m+1}{2}-q$.

\begin{proposition}\label{low2:tb:augmented}
Suppose $c\le m$ and
\begin{equation}\label{low2:tb:augmentedcount}
 \alpha\ge\binom{c+1}{2}+3.
\end{equation}
For general $Q,E$, there are $r_1,r_2,r_3,r_4\in A_2$ such that,
for every subspace $U\subset A_2$, the following map is injective:
\begin{equation}\label{low2:tb:augmentedsum}
 \begin{split}
 \operatorname{Sym}^2E\oplus U\oplus H_X&\longrightarrow P\otimes A_2,\\
 (b,a,\xi)&\longmapsto b+s\otimes a+
                  \sum_{j=1}^4R_j(\xi)\otimes r_j.
 \end{split}
\end{equation}
Here $b$ denotes its product image, and $s=\omega u-v$ is fixed as in
\eqref{low2:tb:scalar}. These injectivity conditions are compatible with
the nonempty opens in Proposition~\ref{low2:tb:middle} and
Lemma~\ref{low2:tb:k31injective} whenever their numerical hypotheses hold.
\end{proposition}

\begin{proof}
Fix a $c$-plane $L\subset Y$. For general $Q$, the subspace
$\operatorname{Sym}^2L$ maps injectively to $A_2$ by
\eqref{low2:tb:augmentedcount}. Denote its image by $C$.
Choose $r_1,r_2,r_3$ independent modulo $C$, and set $r_4=0$.
Specialize $E=x\otimes L$. Its symmetric products map injectively
to $u\otimes C$.

Apply $\ell\otimes(A_2\to A_2/C)$ to a relation in
\eqref{low2:tb:augmentedsum}. The mixed-product terms vanish after
quotienting by $C$, and the distinguished terms vanish because
$\ell(s)=0$.
Write $\xi=a_1\xi_1+a_2\xi_2+a_3\xi_3$. By
\eqref{low2:tb:scalarcoefficient}, the remaining equation is
\[
 -(1+\omega)a_1\bar r_1+\omega a_2\bar r_2+a_3\bar r_3=0.
\]
It implies $\xi=0$. The remaining relation lies between
$u\otimes C$ and $s\otimes U$, which are disjoint because $u,s$
form a basis of $P$.

This argument works with $U=A_2$, and hence with every subspace $U$
simultaneously. Injectivity is the nonvanishing of a suitable minor,
hence an open condition on the coefficient space.
It is nonempty by the displayed specialization, so it intersects the
other nonempty opens on their common irreducible parameter space.
\end{proof}

\subsection{The three-row convolution module}\label{low2:cv:section}

The incidence argument requires a lower bound for the multiplication
image of every subspace of a quotient of $k^3\otimes Y$.
To obtain it, we construct a specialization whose graded pieces and
multiplication maps can be described explicitly. Its three rows
correspond to the three new variables in the induction. The
presentation has $t+2$ columns supported on $t$ variables; its entries
are shifted copies of the same variable sequence, which accounts
for the term ``convolution.'' We then adjoin the remaining variables
freely.

The calculation proceeds through the dual graded pieces, encoded
below by polynomials in separate pairs of variables. In degree two,
these dual pieces are spaces of symmetric bilinear forms. Bounds
on their evaluation ranks give bounds on multiplication by linear
forms. We also treat multiplication from degree zero before
adjoining the free variables used in the induction.

We may work over an algebraic closure of the ground field;
rank conclusions descend by extension of scalars. For a graded module
$M$ over $\operatorname{Sym}(U)$ and a subspace $L\subset M_j$, write
$UL$ and $\operatorname{Sym}^2(U)L$ for its linear and quadratic
multiplication images.

\subsubsection{The presentation and its inverse system}

Let $t\ge2$, let $U=\langle y_0,\ldots,y_{t-1}\rangle$, and let
$D=\langle e_0,e_1,e_2\rangle$. Set $R=\operatorname{Sym}(U)$ and
$y_i=0$ outside $0\le i<t$. Define
\begin{equation}\label{low2:cv:presentation}
 M=\operatorname{coker}\left(R(-1)^{t+2}\longrightarrow D\otimes R\right),
 \qquad f_k\longmapsto\sum_{d=0}^2e_d y_{k-d},
 \quad 0\le k\le t+1.
\end{equation}
Put
\begin{equation}\label{low2:cv:dimensions}
 p=t-1,\qquad A=2p,\qquad B=\binom{p+1}{2}.
\end{equation}
For binary forms we use $V_d=\operatorname{Sym}^d(k^2)$.
Thus a binary slot below means a pair of variables in which a
polynomial is homogeneous of the indicated degree.

For a vector space $Z$, write
\[
 \operatorname{Inv}^j(Z)=(Z^{\otimes j})^{\mathfrak S_j},
 \qquad \operatorname{Inv}^0(Z)=k.
\]
In particular, $\operatorname{Inv}^2(Z)$ is the space of symmetric
bilinear forms on $Z^*$ and has dimension $\binom{\dim Z+1}{2}$.
Using invariant tensors makes this description valid in every
characteristic.

\begin{lemma}\label{low2:cv:hilbert}
For $0\leq j\leq2$ there are identifications
\begin{equation}\label{low2:cv:inverse}
 M_j^*\simeq\operatorname{Inv}^j(V_{t-2})\otimes V_{2-j}.
\end{equation}
Moreover, $M_j=0$ for $j\geq3$. Thus the Hilbert function is
$(3,A,B,0,\ldots)$, and the presentation
\eqref{low2:cv:presentation} has no coefficient syzygies in degrees
zero, one, or two. Here a coefficient syzygy of degree $i$ is a
relation among the displayed columns whose coefficients belong to
$\operatorname{Sym}^iU$.
\end{lemma}

\begin{proof}
We may extend scalars to an algebraic closure. For a functional
$\varphi$ on $D\otimes\operatorname{Sym}^jU$, use separate binary
slots $s,z_1,\ldots,z_j$ to form the polynomial
\[
 F_\varphi=
 \sum_{d=0}^2\ \sum_{0\leq i_1,\ldots,i_j<t}
 \varphi(e_dy_{i_1}\cdots y_{i_j})s_0^{2-d}s_1^d
 \prod_{\nu=1}^jz_{\nu,0}^{t-1-i_\nu}z_{\nu,1}^{i_\nu}.
\]
Every coefficient is exactly a value of $\varphi$, including when
indices repeat. This gives a linear bijection to the polynomials
of the indicated separate degrees invariant under permutation of
the $z$ slots: invariance says precisely that the coefficients
depend only on the multiset of indices.

Annihilation of the presentation image means
\[
 \sum_{d=0}^2\varphi(e_dy_{k-d}y_{i_1}\cdots y_{i_{j-1}})=0
 \quad\text{for all }k,i_1,\ldots,i_{j-1}.
\]
These are exactly the coefficient equations obtained by substituting
$s=z_\nu$ into $F_\varphi$. Bihomogeneity makes the resulting
vanishing equivalent to vanishing whenever $s,z_\nu$ are
proportional. The proportionality locus is defined by the prime
polynomial
$\det(s,z_\nu)$. These polynomials are relatively prime for distinct
slots, so there is a unique factorization
\begin{equation}\label{low2:cv:inverse-polynomial}
 F_\varphi=\prod_{\nu=1}^j\det(s,z_\nu)
              H(s;z_1,\ldots,z_j).
\end{equation}
Here $H$ has degree $2-j$ in $s$, degree $t-2$ in each $z$ slot,
and is invariant under permutation of those slots. Conversely,
every such $H$ supplies a functional annihilating the presentation.
This proves \eqref{low2:cv:inverse}. For $j\geq3$ the determinant
product exceeds the available degree in $s$, so $F_\varphi=0$.

The first three dimensions are therefore $3$, $2(t-1)$, and
$\binom t2$. For coefficient degrees $i=0,1,2$, subtracting
$\dim M_{i+1}$ from $3\dim\operatorname{Sym}^{i+1}U$ gives
\[
 t+2,\qquad(t+2)t,\qquad(t+2)\binom{t+1}{2},
\]
the full source dimensions. Thus each presentation map is injective.
\end{proof}

\subsubsection{Symmetric evaluation}

To bound the image $UL$, we will bound its annihilator in $M_2^*$.
The inverse system identifies that annihilator with a space of
symmetric bilinear forms. The following lemma bounds the dimension
of such a space from its evaluation ranks; we will apply it to the
rational normal curve of binary evaluations.

\begin{lemma}\label{low2:cv:symmetric-evaluation}
Let $Z$ be a finite-dimensional vector space and let
$\mathcal X\subset\mathbb P(Z)$ be an irreducible nondegenerate
projective variety. Let $T$ be a linear space of symmetric bilinear
forms on $Z$, regarded as symmetric linear maps $Z\to Z^*$. If $\dim T(v)=b$ for a general $[v]\in\mathcal X$,
then
\begin{equation}\label{low2:cv:evaluation-bound}
 \dim T\le\binom{b+1}{2}.
\end{equation}
\end{lemma}

\begin{proof}
Induct on $b$. If $b=0$, every member of $T$ vanishes on the cone
over a dense subset of $\mathcal X$, hence on its linear span $Z$.
Thus $T=0$.

Suppose $b>0$. Choose $[v]\in\mathcal X$ with $\dim T(v)=b$ and put
$T_0=\{H\in T:H(v)=0\}$. Then $\operatorname{codim}_T T_0=b$,
and every member of $T_0$ descends to a symmetric form on $Z/kv$.
By symmetry, $T_0(w)\subset v^\perp$ for every $w$.
For general $[w]\in\mathcal X$, the space $T(w)$ is not contained
in $v^\perp$. Indeed, choose $H\in T$ with $H(v)\ne0$.
Nondegeneracy of $\mathcal X$ gives $H(v)(w)=H(w)(v)\ne0$ for
general $w$. It follows that
\[
 \dim T_0(w)\le\dim\bigl(T(w)\cap v^\perp\bigr)\le b-1.
\]
If $\dim Z=1$, then $T_0=0$. Otherwise the closure of the projection
of $\mathcal X$ in $\mathbb P(Z/kv)$ is irreducible and
nondegenerate. Apply induction to the descended space $T_0$ on
this projection. It gives $\dim T_0\le\binom b2$, and hence
$\dim T\le b+\binom b2$.
\end{proof}

\begin{proposition}\label{low2:cv:linear-image}
For every $i$-dimensional subspace $L\subset M_1$,
\begin{equation}\label{low2:cv:sharp-linear}
 \dim(UL)\ge b(i):=
 B-\binom{p-\lceil i/2\rceil+1}{2}
 \ge\frac BA\,i.
\end{equation}
For each $0\le i\le A$, the first bound is attained by some $L$.
\end{proposition}

\begin{proof}
Put $Z=V_{t-2}$, so $\dim Z=p$.
Lemma~\ref{low2:cv:hilbert} identifies
$M_1^*=Z\otimes V_1$ and $M_2^*=\operatorname{Inv}^2(Z)$.
Let $K=L^\perp\subset Z\otimes V_1$, with $k_0=\dim K=2p-i$,
and let $T\subset\operatorname{Inv}^2(Z)$ annihilate $UL$.

Write a member of $M_2^*$ as a symmetric polynomial $H(z,a)$ of
degree $t-2$ in both binary slots. Its inverse expression is
$\det(s,z)\det(s,a)H(z,a)$. In the dual of multiplication
$U\otimes M_1\to M_2$, removing the degree-one inverse factor
$\det(s,z)$ leaves
\[
 \det(s,a)H(z,a).
\]
Thus all coefficient contractions in the $a$ slot belong to $K$
when $H\in T$. In particular, for each binary point $a$,
\begin{equation}\label{low2:cv:evaluated-contraction}
 H(z,a)\otimes\det(s,a)\in K.
\end{equation}

Let $\lambda_a=k\det(s,a)\subset V_1$ and define
\[
 Z_a=\{f\in Z:f\otimes\det(s,a)\in K\}.
\]
Write $b_0$ for the dimension of $Z_a$ at a general binary point.
For two distinct general points $a,a'$, the quotient maps
\[
 K\longrightarrow Z\otimes(V_1/\lambda_a),\qquad
 K\longrightarrow Z\otimes(V_1/\lambda_{a'})
\]
have rank $k_0-b_0$ and are jointly injective. Their kernels lie in
the disjoint subspaces $Z\otimes\lambda_a$ and
$Z\otimes\lambda_{a'}$. Consequently
$k_0\le2(k_0-b_0)$, or $b_0\le\lfloor k_0/2\rfloor$.

The evaluations at binary points form a nondegenerate rational
normal curve in $\mathbb P(Z^*)$; for $t=2$ this is the single point
of $\mathbb P^0$. Regard $T\subset\operatorname{Inv}^2(Z)$ as
symmetric maps $Z^*\to Z$. Equation~\eqref{low2:cv:evaluated-contraction}
shows that its general evaluation image lies in $Z_a$.
Lemma~\ref{low2:cv:symmetric-evaluation} therefore gives
\[
 \dim T\le\binom{b_0+1}{2}
 \le\binom{\lfloor(2p-i)/2\rfloor+1}{2}
 =\binom{p-\lceil i/2\rceil+1}{2}.
\]
Since $\dim(UL)=B-\dim T$, this proves the first inequality.
For $a_0=\lceil i/2\rceil\le p$,
\[
 b(i)=\frac{a_0(2p+1-a_0)}2
 \ge\frac{a_0(p+1)}2\ge\frac{p+1}{4}i=\frac BA i.
\]

For sharpness, choose $Z_0\subset Z$ of dimension
$p-\lceil i/2\rceil$. Take $K$ to contain $Z_0\otimes V_1$ and
to have dimension $2p-i$, adding one dimension if $i$ is odd.
Every $H\in\operatorname{Inv}^2(Z_0)$ has all the displayed
contractions in $Z_0\otimes V_1$, so it annihilates $UL$ for
$L=K^\perp$. Its dimension equals the preceding upper bound for $T$,
which proves equality.
\end{proof}

\subsubsection{Images of the output space}

The preceding estimate starts with a subspace of $M_1$. When free
variables are adjoined, we will also need the images of subspaces
of $M_0=D$. The next proposition supplies both their linear and
quadratic multiplication bounds.

\begin{proposition}\label{low2:cv:output}
For every subspace $D'\subset D$ of dimension $r$,
\begin{equation}\label{low2:cv:output-linear}
 \dim(UD')\ge A\min(r/2,1).
\end{equation}
If $D'\ne0$, then
\begin{equation}\label{low2:cv:output-quadratic}
 \operatorname{Sym}^2(U)D'=M_2.
\end{equation}
\end{proposition}

\begin{proof}
Let $F=(D')^\perp\subset D^*=V_2$. Project the $(t+2)$-dimensional
column space of \eqref{low2:cv:presentation} to $(D/D')\otimes U$.
The transpose of this projection is binary multiplication
$F\otimes V_{t-1}\to V_{t+1}$.
For $r=1,2$, its image has dimension at least $t+2-r$.
To see this, choose a basis of $F$ with distinct leading binary
exponents and multiply by all $t$ monomial exponents of $V_{t-1}$.
The resulting sumset contains at least $t+\dim F-1=t+2-r$
exponents, which give that many independent products.
The intersection of the column space with $D'\otimes U$
therefore has dimension at most $r$. Hence
$\dim(UD')\ge rt-r=r(t-1)$. This is \eqref{low2:cv:output-linear}
for $r=1,2$; the cases $r=0,3$ are immediate.

It remains to prove \eqref{low2:cv:output-quadratic} for a nonzero vector
$e\in D'$. The inverse expression of $H\in M_2^*$ is
$\det(s,z)\det(s,a)H(z,a)$. Contraction in the $s$ slot by $e$
produces
\[
 B_e(z,a)H(z,a),
\]
where $B_e$ is a nonzero symmetric bilinear polynomial. Explicitly,
if $e$ takes values $\alpha,\beta,\gamma$ on
$s_0^2,s_0s_1,s_1^2$, then
\[
 B_e(z,a)=\alpha z_1a_1-\beta(z_1a_0+z_0a_1)+\gamma z_0a_0.
\]
Thus $B_e\ne0$ whenever $e\ne0$. Multiplication by $B_e$ is injective
in the polynomial ring, so the dual of
$\operatorname{Sym}^2(U)e\to M_2$ is injective. The original map is
therefore onto.
\end{proof}

\subsubsection{Adjoining free variables}

We now pass from the $t$ variables in the presentation to the full
space of $m$ variables. Let $W$ have dimension $w$, set
$Y=U\oplus W$ and $m=t+w$, and put
$N=M\otimes\operatorname{Sym}(W)$. The column count is $c=t+2$,
so $t=c-2$. The relevant pieces are
\begin{align}
 N_1&=M_1\oplus(D\otimes W),\label{low2:cv:free-pieces}\\
 N_3&=(M_2\otimes W)\oplus(M_1\otimes\operatorname{Sym}^2W)
                 \oplus(D\otimes\operatorname{Sym}^3W).\notag
\end{align}
In particular,
\begin{equation}\label{low2:cv:free-dimensions}
 \begin{split}
 a:=\dim N_1&=A+3w=3m-c,\\
 T:=\dim N_3&=Bw+A\binom{w+1}{2}+3\binom{w+2}{3}.
 \end{split}
\end{equation}
Extension by the polynomial ring in $W$ preserves the absence of
coefficient syzygies through degree two. Equivalently, decompose each
coefficient polynomial by its $W$-monomial and apply
Lemma~\ref{low2:cv:hilbert} to its $U$-coefficient. Hence
\begin{equation}\label{low2:cv:free-euler}
 T=3\binom{m+2}{3}-c\binom{m+1}{2}.
\end{equation}

\subsection{Quadratic coefficients and conditioned covectors}\label{low2:inc:section}

We now convert multiplication-image bounds into generic rank
statements. There are two related incidences. The first excludes
relations among products with the quadrics in $S_2Y$. The second bounds
the covectors that annihilate those products and have a prescribed
coefficient-kernel dimension. This second bound will control the
cokernel of the deformation in Section~\ref{low2:transfer-section}.
In both arguments, the quadrics in $S_2Y$ vary as one common
$q$-dimensional space.

Let $X$ and $Y$ have dimensions $3$ and $m$, respectively, and let
$E\subset X\otimes Y$ be a $c$-plane, with $4\le c\le m$. Its polynomial presentation
has cokernel
\[
 N=\operatorname{coker}\left(E\otimes\operatorname{Sym}(Y)(-1)
          \longrightarrow X\otimes\operatorname{Sym}(Y)\right).
\]
Work on the nonempty open where the presentation has no coefficient
syzygies in degrees zero, one, or two. The convolution presentation
provides such a point. Set
\begin{equation}\label{low2:inc:dimensions}
 a=\dim N_1=3m-c,\qquad
 T=\dim N_3=3\binom{m+2}{3}-c\binom{m+1}{2}.
\end{equation}
Suppose that, for every $v$-plane $L\subset N_1$, a specified
function $\mathcal B_m(v)$ satisfies
\begin{equation}\label{low2:inc:expansion}
 \dim\bigl(\operatorname{Sym}^2Y\,L\bigr)\ge \mathcal B_m(v).
\end{equation}

\begin{proposition}\label{low2:inc:outer}
If
\begin{equation}\label{low2:inc:outerinequality}
 \mathcal B_m(v)\ge v(q+a-v)\qquad(1\le v\le\min(q,a)),
\end{equation}
then a general $q$-plane $Q\subset\operatorname{Sym}^2Y$ makes
$Q\otimes N_1\to N_3$ injective.
If also $Q\otimes Y\to\operatorname{Sym}^3Y$ is injective, then,
writing $A=\operatorname{Sym}(Y)/(Q)$, the induced map
\begin{equation}\label{low2:inc:outermap}
 F_{13}:E\otimes A_2\longrightarrow X\otimes A_3
\end{equation}
is injective and has cokernel $J=N_3/(QN_1)$ of dimension
\begin{equation}\label{low2:inc:j}
 j=T-qa=3\left[\binom{m+2}{3}-mq\right]
          -c\left[\binom{m+1}{2}-q\right].
\end{equation}
\end{proposition}

\begin{proof}
Parametrize $Q$ first by ordered quadratic coefficients
$f_1,\ldots,f_q$. A nonzero tuple
$(v_1,\ldots,v_q)\in N_1^{\oplus q}$ whose entries span a
$v$-plane has projective parameter dimension $v(q+a-v)-1$.
At a fixed tuple, the equation $\sum_i f_i v_i=0$ imposes
exactly $\dim(\operatorname{Sym}^2Y\,\langle v_i\rangle)$
linear conditions on the ordered quadrics. Indeed, after a constant
change among the entries, the nonzero $v_i$ include a basis of
their span. By \eqref{low2:inc:outerinequality}, every such relation
incidence has dimension smaller than the quadratic coefficient
space. The union over the finitely many possible $v$ is proper.
Restricting to linearly independent ordered quadrics proves
injectivity for general $Q$.

Both $Q\otimes N_1\to N_3$ and \eqref{low2:inc:outermap} have
cokernel
\[
 \frac{X\otimes\operatorname{Sym}^3Y}
 {E\operatorname{Sym}^2Y+X\otimes QY}.
\]
Cubic independence gives their common Euler difference
\eqref{low2:inc:j}. The first map is injective, so its cokernel has
dimension $j$. The second therefore has zero kernel as well.
\end{proof}

We next refine the incidence count by recording the kernel of a
covector's coefficient map. These are the ``conditioned covectors''
of the subsection title.

\begin{proposition}\label{low2:inc:conditioned}
Assume \eqref{low2:inc:expansion} and \eqref{low2:inc:outerinequality}.
For a general pair $(E,Q)$, put $J=N_3/(QN_1)$ and, for
$0\ne\lambda\in J^*$, define
\[
 R_\lambda:N_1\longrightarrow
       (\operatorname{Sym}^2Y/Q)^*,\qquad
 R_\lambda(v)(f)=\lambda(fv).
\]
Let $\Sigma_v\subset\mathbb P(J^*)$ be the locus where
$\dim\ker R_\lambda=v$. Then
\begin{equation}\label{low2:inc:conditionedbound}
 \dim\Sigma_v\le U_m(v):=
       j-\mathcal B_m(v)+qv+v(a-v)-1\qquad(0\le v<a).
\end{equation}
A negative right side means that the stratum is empty. The stratum
$\Sigma_a$ is empty.
\end{proposition}

\begin{proof}
We first count covectors before imposing the condition that they
annihilate $QN_1$. Before choosing $Q$, fix a $v$-plane
$L\subset N_1$. The projective space of covectors in $N_3^*$ annihilating
$\operatorname{Sym}^2Y\,L$ has dimension at most
$T-\mathcal B_m(v)-1$. Varying $L$ adds $v(a-v)$ parameters. On the
stratum where the coefficient map has kernel exactly $L$, its
transpose
\[
 \operatorname{Sym}^2Y\longrightarrow N_1^*
\]
has rank $a-v$. Requiring $\lambda$ to descend to $J^*$ is
equivalent to requiring that $Q$ lie in its kernel. If such
$q$-planes exist, they form a Grassmannian of codimension
$q(a-v)$ in $\operatorname{Gr}(q,\operatorname{Sym}^2Y)$.
The generic-fiber dimension theorem subtracts this codimension
from the preceding covector bound. Since $j=T-qa$, the result is
\eqref{low2:inc:conditionedbound}.

The construction is relative over the open of mixed coefficients
satisfying \eqref{low2:inc:expansion}. There are finitely many possible
$v$, so their generic-fiber bounds hold simultaneously on a
nonempty open of the pair space. For $v=a$, the covector would
annihilate $\operatorname{Sym}^2Y\,N_1=N_3$, which is impossible
projectively.
\end{proof}

\subsection{A uniform asymptotic surplus}\label{low2:surplus-section}

We now establish the multiplication-image bound used in both
incidence arguments. Besides the proportional term $Tv/a$, the
bound has a uniform positive surplus away from the zero and full
subspaces. This surplus will absorb the parameters needed to
choose subspaces and deformations.

The generating degree is two. Put
\[
 \rho=\frac{3-\sqrt6}{6},\qquad \tau=6\rho=3-\sqrt6,
 \qquad q=\lceil\kappa_2(m)\rceil,
 \qquad c=r-q-4,
\]
where $r$ is either critical count in dimension $m+3$.
Here $\rho=\rho_2/2$, with $\rho_2$ as defined earlier: the factor
$1/2$ accounts for the leading term of $N_2(m)$.
Then $c=\tau m+O(1)$ and $q=\rho m^2+m/2+O(1)$.
Use the convolution module above with $t=c-2$ and $w=m-t$.
Thus $t/m\to\tau$, $w/m\to1-\tau$, and
\[
 A=2(t-1),\qquad B=\binom t2,\qquad
 a=A+3w,
 \qquad T=Bw+A\binom{w+1}{2}+3\binom{w+2}{3}.
\]

\begin{lemma}\label{low2:surplus}
For every sufficiently large $m$, every subspace $L\subset N_1$
of dimension $v$ satisfies
\begin{equation}\label{low2:strong-shadow}
 \dim(S_2Y\,L)\geq\frac Ta v+\frac{m^2}{1000}\min\{v,a-v\}.
\end{equation}
The same simultaneous bounds hold for general $c$-column
presentations in $X\otimes Y$.
\end{lemma}

\begin{proof}
We first reduce to subspaces that split according to the free
variables. Their dimensions lead to a finite set of limiting
cases, where we verify a strict surplus. Finally we pass back to
finite $m$ and then to general presentations.

Scale the free variables independently and take a torus limit.
The limiting subspace has the form
\[
 L_0=L_A\oplus\bigoplus_{\nu=1}^w D_\nu w_\nu,
 \qquad i=\dim L_A,
 \qquad n_b=\#\{\nu:\dim D_\nu\geq b\}\quad(1\leq b\leq3).
\]
Here $0\leq n_3\leq n_2\leq n_1\leq w$ and
$v=i+n_1+n_2+n_3$.  A specialization cannot increase image rank,
so it suffices to estimate $L_0$.  Set $x=i/A$ and
\[
 H_j(s)=\binom{w+j-1}{j}-\binom{w-s+j-1}{j}
 \qquad(j=2,3).
\]
For integer $s$, $H_j(s)$ counts degree-$j$ monomials in the free
variables that involve at least one of a specified set of $s$
variables. We use its polynomial extension when taking derivatives
below. The multiplication bounds for the convolution module show
that the image dimension is at least
\begin{align*}
 K(x,n_1,n_2,n_3)={}&Bwx
   +B\bigl(\max(x,\tfrac13)-x\bigr)n_1\\
 &+B\bigl(\max(x,\tfrac23)-\max(x,\tfrac13)\bigr)n_2
   +B\bigl(1-\max(x,\tfrac23)\bigr)n_3\\
 &+A\binom{w+1}{2}x
   +A\bigl(\max(x,\tfrac12)-x\bigr)H_2(n_1)\\
 &+A\bigl(1-\max(x,\tfrac12)\bigr)H_2(n_2)
   +H_3(n_1)+H_3(n_2)+H_3(n_3).
\end{align*}
Here the number of free variables means the total degree in $W$,
with repetitions allowed. A component with one free variable
contains both
$UL_A$, of dimension at least $Bx$, and the quadratic image of
$D_\nu$, of dimension at least $B\dim D_\nu/3$.  Taking their
maximum and summing the contributions counted by $n_1,n_2,n_3$
gives the first two lines.
For two free variables the corresponding lower bounds are
$Ax$, $A/2$, and $A$, and the contributions counted by
$H_2(n_1),H_2(n_2)$ give the next two lines.
For three free variables, the image contains the sum of the
incident $D_\nu$; its dimension is at least their largest
dimension, giving the last three terms.  Repeated free variables
are included in the binomial counts $H_j$.

All coefficients of $H_2$ and $H_3$ are nonnegative, while
$H_2''(s)=-1$ and $H_3''(s)=s-w-1<0$ on $[0,w]$.
Thus $K$ is concave in the ordered triple $(n_1,n_2,n_3)$.
On each of the four intervals with endpoints
\[
 0,\quad\frac13,\quad\frac12,\quad\frac23,\quad1,
\]
it is affine in $x$. The region $0\le n_3\le n_2\le n_1\le w$
has the four vertices
\[
 (0,0,0),\quad(w,0,0),\quad(w,w,0),\quad(w,w,w).
\]
We call these the prefix vertices. As made explicit below using an affine upper bound for
the desired surplus, it suffices to check these four vertices at
the five displayed values of $x$.

We verify a strict margin at the limiting vertices; this margin
will allow us to return to finite $m$. At $z=t/m\to\tau$, put
\[
 A_0=2z,\quad B_0=z^2/2,\quad w_0=1-z,\quad
 a_0=A_0+3w_0,\quad
 T_0=B_0w_0+A_0w_0^2/2+w_0^3/2.
\]
For the prefix vertex with $b$ copies of $w$, define
\[
 \ell=A_0x+bw_0,\qquad
 I=B_0w_0\max(x,b/3)
   +\frac{A_0w_0^2}{2}\max(x,\min(b/2,1))
   +\frac{bw_0^3}{6}.
\]
Writing $s=\sqrt6$, the values of $a_0I-T_0\ell$ at $z=3-s$
are as follows:
\[
\begin{array}{c|cccc}
 x\backslash b&0&1&2&3\\\hline
0&0&-26+32s/3&-52+64s/3&-12+5s\\
1/3&-13+16s/3&-22+9s&-48+59s/3&-8+10s/3\\
1/2&-39/2+8s&-13/2+8s/3&-46+113s/6&-6+5s/2\\
2/3&-26+32s/3&-13+16s/3&-44+18s&-4+5s/3\\
1&-39+16s&-26+32s/3&-13+16s/3&0
\end{array}
\]
Every nonzero entry is greater than $1/40$; substitution of
$s>2449/1000$ already proves these inequalities.
On the first interval use the auxiliary quantity $D=\ell$, on
the last use $D=a_0-\ell$, and on the two middle intervals use
$D=a_0/2$.  In each case $D\geq\min(\ell,a_0-\ell)$.
On each interval $D$ is affine in $x$ and in the profile coordinates.
Subtracting $a_0D/1000$ therefore preserves the concavity and affine
dependence used in the vertex reduction above.
Also $a_0D<9$ at all vertices.  The strict table therefore implies
\[
 a_0I-T_0\ell>\frac{a_0D}{1000}
\]
at every nontrivial vertex.  The empty and full vertices have both
sides identically zero, including before passage to the limit.

The normalized finite-dimensional quantities depend continuously
on $t/m$ and $1/m$.  Thus the same weak inequalities hold for all
sufficiently large $m$.  Concavity in the ordered triple, followed
by affine interpolation in $x$ on each interval, proves them for
every $L_0$.  Restoring the powers of $m$ gives
\eqref{low2:strong-shadow}.

Finally work on the coefficient open where $N_1$ and $N_3$ have
dimensions $a,T$.  Failure of any specified image-rank lower bound
is closed on the relative Grassmannian of $v$-planes.  Its
projection to the coefficient space is closed by properness.
The convolution point avoids it.  Intersecting the finitely many
resulting opens, for $0\leq v\leq a$, gives the last assertion.
\end{proof}

\subsection{The quadratic deformation and the two defects}
\label{low2:transfer-section}

In this subsection assume $\operatorname{char}k\ne2$.
We now combine the block calculations and incidence bounds to
prove the recurrence for the two defects. We first check the
numerical hypotheses and record the homology of the split system.
We then construct its leading deformation map to $J$ and use the
conditioned covector bound to prove that this map has maximal rank.
The resulting rank increase gives the recurrence.

\subsubsection{Numerical hypotheses and the mixed maps}

Retain the counts $q,c$ from the preceding subsection.
Put $\alpha=N_2(m)-q$, $\beta=N_3(m)-mq$, and
\[
 j=3\beta-c\alpha=T-qa,\qquad
 H=3mc-2\alpha-\binom c2,\qquad k_{31}=2m+2c.
\]
For all sufficiently large $m$ the preceding dimensions satisfy
\begin{equation}\label{low2:counts}
 \frac m2<c<m,\quad H>0,\quad j>0,\quad
 j=O(m^2),\quad \alpha>\binom{c+1}{2}+3.
\end{equation}
We check these inequalities directly from the critical-root
formula, which gives
\[
 \tau m-4<c<\tau m-\frac12,\qquad
 \rho m^2+\frac m2<q<\rho m^2+\frac m2+2
\]
eventually.  Substitution in $j$, which decreases in both $c$ and
$q$, gives
\[
 \frac{m^2}{2\sqrt6}+O(m)\leq j
 \leq\frac{4m^2}{\sqrt6}+O(m).
\]
The leading coefficients of $\alpha-\binom{c+1}{2}$ and of $H$
are respectively $1/\sqrt6-\tau^2/2>1/4$ and
$3\tau-2/\sqrt6-\tau^2/2>2/3$.  These prove
\eqref{low2:counts}.

The cubic multiplication map $Q\otimes Y\to S_3Y$ is injective
for general $Q$. We verify this by counting possible linear
relations among the quadrics.
A nonzero $q$-tuple of linear coefficients spanning a $b$-plane
has projective dimension $b(m+q-b)-1$, and its relation imposes
\[
 N_3(m)-N_3(m-b)
\]
linear conditions on the ordered quadrics.  If $mq\leq N_3(m)$,
the difference between this condition count and the tuple dimension
is positive: divided by $b$, it is
\[
 F(b)=\frac{m^2}{2}-\frac{mb}{2}+\frac{b^2}{6}
       +\frac b2+\frac13-q+\frac1b,
\]
which decreases on $1\leq b\leq m$ and satisfies
$F(m)=N_3(m)/m-q+1/m>0$.  The required inequality
$mq<N_3(m)$ follows here from $\rho<1/6$.

Let $D_m=m^2/1000$.  By Lemma~\ref{low2:surplus}, the bound
$\mathcal B_m(v)$ in the incidence results can be taken to be
\[
 \mathcal B_m(v)=\frac Ta v+D_m\min(v,a-v).
\]
Because $T/a=q+j/a$, $j>0$, and $D_m>a$ eventually,
\[
 \mathcal B_m(v)-v(q+a-v)
 =\frac ja v-v(a-v)+D_m\min(v,a-v)\geq0.
\]
Thus the outer map $F_{13}$ is injective by
Proposition~\ref{low2:inc:outer}; the middle map $F_{22}$ is onto
by Proposition~\ref{low2:tb:middle}.

\subsubsection{The distinguished coefficient and the split complex}

To isolate the pure $Y$ homology affected by the distinguished
generator, choose a general flag
$Q_-=\langle q_1,\ldots,q_{q-1}\rangle
\subset Q=Q_-\oplus kf_*$, and write
\[
 c_0=C_m(q),\qquad k_0=H_m(q-1),\qquad
 \eta=-\chi_m(q).
\]
We may require $f_*^2\notin Q_-S_2Y$: the latter product space
is proper because $q-1<\kappa_2(m)$, and squares of quadrics
span $S_4Y$: for quadratic forms $a,b$, the identity
$2ab=(a+b)^2-a^2-b^2$ expresses every product as a linear
combination of squares.  Reading the coefficient of $f_*$ modulo $Q$ gives
\[
 \theta:H_1(Q)_{4}\longrightarrow A_2=S_2Y/Q,
 \qquad \ker\theta=H_1(Q_-)_{4}.
\]
Indeed, if that coefficient vanishes modulo $Q$, constant Koszul
boundaries reduce it to a scalar multiple of $f_*$.  The cycle
equation and the excluded-square condition force that scalar to
be zero.  The formal symmetric-square description in
\eqref{uf:formal-homology} makes the remaining inclusion of homology from $S(Y)$
injective. Consequently the image $W$ of $\theta$ has dimension
\[
 w_*=\eta+c_0-k_0.
\]

The next projection removes the pure $Y$ cokernel while we study
the deformation; we will restore the full target at the end.
Take a complement $Z_0$ of $QS_2Y$ in $S_4Y$ and first project
the degree-four target modulo $Z_0$.  For the split generator space
$Q_X\oplus E\oplus Q$, the projected Koszul complex has the following
homology and cokernel:
\[
\begin{array}{c|cc}
\text{bidegree}&\text{homology}&\text{cokernel}\\\hline
(4,0)&3&0\\
(3,1)&k_{31}&0\\
(2,2)&H&0\\
(1,3)&0&j\\
(0,4)&\eta+c_0&0.
\end{array}
\]
For $(3,1)$ the source, target, and incoming boundary dimensions
are $12m+6c$, $10m$, and $4c$, respectively.  For $(2,2)$,
eliminating the pure images leaves $F_{22}$ and the independent
alternating source $\bigwedge^2E$.  The outer injection handles
$(1,3)$; the remaining rows are the complexes in the pure $X$ and
pure $Y$ degrees. Thus all entries follow from the preceding rank
statements.

\subsubsection{The leading deformation map}

Let $r_1,\ldots,r_4\in A_2$ be the directions in which the pure
quadrics $h_1,\ldots,h_4$ move, and use the direction
$s_X=\omega u-v\in P$ for the distinguished generator.
Proposition~\ref{low2:tb:augmented}
applies to this particular $W$, without a genericity assumption on
$W$.  If $W_{\mathbf r}$ denotes the three-dimensional image of
$\xi\mapsto\sum_bR_b(\xi)\otimes r_b$, it gives an injection
\[
 \operatorname{Sym}^2E\oplus W_{\mathbf r}\oplus(s_X\otimes W)
 \longrightarrow P\otimes A_2.
\]
Consequently
\[
 T_{\mathbf r,s_X}
 =F_{22}^{-1}\bigl(W_{\mathbf r}\oplus(s_X\otimes W)\bigr)
       /\bigwedge^2E
\]
has dimension $t_0=H+3+w_*$ and injects into $E\otimes P_1$,
where $P_1=(X\otimes Y)/E$.  To check injectivity, a vector in
its kernel is represented in $E\otimes E$.  Its product lies
both in the symmetric-product image and in the trace image;
the displayed directness makes the product zero, leaving exactly
the alternating space already divided out.

Choose lifts of the $r_b$ to $S_2Y$, and lift $s_X$ to
$\omega x^2-y^2\in S_2X$; we use the same notation for these lifts.
Deform the quadratic generators by
\[
 g_i\mapsto g_i+\varepsilon p_i,\qquad
 h_b\mapsto h_b+\varepsilon r_b,\qquad
 f_*\mapsto f_*+\varepsilon s_X,
 \qquad p_i\in S_2Y,
\]
and keep $Q_-$ fixed.  After eliminating the split image, the
first-order terms on the middle and $(3,1)$ homology, together with
the second-order terms on the pure $X$ homology and the distinguished
homology from $S(Y)$, give the map
\begin{equation}\label{low2:leading}
 \begin{split}
 T_{\mathbf r,s_X}\oplus K_{31}&\longrightarrow J,\\
 (z,[(a,b)])&\longmapsto
 \left[\sum_i p_i z_i+\sum_{b=1}^4r_b b_b\right].
 \end{split}
\end{equation}
Here $K_{31}$ is represented by full relations
$\sum_i g_i a_i+\sum_b h_b b_b=0$, and its map to $P_1^4$
is injective by Lemma~\ref{low2:tb:k31injective}.

To justify that this leading map detects a rank increase, write
multiplication as $M_0+\varepsilon M_1$.
A cycle $a$ in the pure $X$ or pure $Y$ degree first maps to the surjective $(2,2)$
row.  Choose a complete source correction $a_1$ with
$M_0a_1=-M_1a$.  The coefficient of $\varepsilon^2$ is then
$M_1a_1$, whose only component in $J$ is its mixed coefficient
contribution $\sum_i p_i z_i$. The other derivatives have pure
$X$ or pure $Y$ bidegree. They are zero or lie in the image of
$M_0$ after the projection; eliminating them contributes only at a later order.
The same calculation for the middle and $(3,1)$ cycles gives their
first-order terms in \eqref{low2:leading}.
Quotient by the moving constant Koszul image on a fixed nonzero
minor chart, eliminate the rows and columns on which $M_0$ is an
isomorphism, and divide the first-order and second-order columns by
$\varepsilon$ and $\varepsilon^2$, respectively.
Their constant matrix is \eqref{low2:leading}, up to signs and
additions of first-order columns.  Hence each
nonzero minor of this map yields a rank increase of the
polynomial multiplication matrix.  This argument also shows why
projecting $Z_0$ does not change the selected leading terms: a
correction entering a pure row can return to the $(1,3)$ row only
after another deformation.

\subsubsection{Maximal rank and the two defect bounds}

It remains to prove that \eqref{low2:leading} has maximal rank.
We bound its annihilating covectors by stratifying them according
to the dimension of their coefficient kernels. In the numerical
bounds below, $x_+=\max\{x,0\}$ denotes the positive part of a real
number, distinct from the truncation notation for power series.
For a covector in the stratum $\Sigma_v$ of
Proposition~\ref{low2:inc:conditioned}, the $K_{31}$ equations
impose at least $(k_{31}-4v)_+$ conditions on the four $r_b$.
After fixing these motions and $s_X$ subject to the injectivity
condition above, the remaining equations impose at least $(t_0-cv)_+$ independent
conditions on the $p_i$, because
$T_{\mathbf r,s_X}\hookrightarrow E\otimes P_1$.
These are successive fiber bounds for the same motions, so their
sum is valid even though $T_{\mathbf r,s_X}$ depends on
$\mathbf r$.  Put $h_0=k_{31}+t_0$; the sum is at least
$h_0-(c+4)v$.

For $0\leq v<a/2$, the conditioned covector bound therefore gives
\[
 \dim\Sigma_v-(k_{31}-4v)_+-(t_0-cv)_+
 \leq j-h_0-1+
 v\left(c+4+a-v-\frac ja-D_m\right)
 \leq\max(j-h_0,0)-1
\]
for all sufficiently large $m$.  For $a/2\leq v<a$,
\[
 \dim\Sigma_v\leq(a-v)\left(\frac ja+v-D_m\right)-1<0,
\]
so these strata are empty; $\Sigma_a$ is always empty.
The incidence of motions and annihilating projective covectors
thus has general fiber dimension at most $\max(j-h_0,0)-1$.
This proves that \eqref{low2:leading} has rank $\min(h_0,j)$.

We now translate this rank increase into bounds for the two
defects. The projected split homology dimension is $h_0+k_0$.
Its Euler identity is
\[
 \chi_{m+3}(r)=c_0+j-h_0-k_0.
\]
The rank increase just proved leaves projected homology of
dimension at most $k_0+\max(h_0-j,0)$.  Removing the target
projection cannot enlarge a kernel.  Using the unprojected
Euler identity gives
\[
 H_{m+3}(r)\leq\max\{k_0,c_0-\chi_{m+3}(r)\},\qquad
 C_{m+3}(r)\leq\max\{c_0,k_0+\chi_{m+3}(r)\}.
\]
All conditions used are nonempty opens in the same irreducible
space of flags of generator spaces in $S(Y)$, mixed coefficients, and motions.  They
can therefore be satisfied simultaneously.  Applying the two
inequalities at the lower and upper counts for $m+3$ variables yields
$E_2(m+3)\leq E_2(m)$ for every sufficiently large $m$.

\subsection{The quadratic endpoint in characteristic two}
\label{low2:char-two}

In characteristic two the preceding argument needs one additional
property: a square must survive at the lower endpoint. We retain that
square during the deformation and prove the resulting statement by
induction in steps of three variables. The initial dimensions are
$28,29,30$; explicit binary forms for these three cases are given below.
Throughout this subsection $\operatorname{char}k=2$.

At a lower critical count $r_n^-$ with $\chi_n(r_n^-)>0$, we use
the strengthened assertion
\begin{equation}\label{low2:square-property}
 H_n(r_n^-)=0,
 \qquad \zeta^2\notin Q_-S_2
 \quad\text{for some quadratic form }\zeta.
\end{equation}
At an integral critical root only ordinary endpoint exactness is
required. We shall prove the two endpoints and
\eqref{low2:square-property} in every dimension $n\geq28$.

The strengthened assertion is open. Indeed, if
$R=r_n^-N_2(n)-\binom{r_n^-}{2}$, it is expressed by a rank-$R+1$
minor of the multiplication matrix with the column $\zeta^2$
adjoined. The rank of the ordinary matrix is at most $R$, so such
a minor proves both assertions at once. Nonvanishing of a coefficient
of this minor, as a polynomial in $\zeta$, gives an open condition
on $Q_-$. Consequently, on the common flag space, a general extension
$Q=Q_-+kf$ satisfies $f^2\notin Q_-S_2$ whenever
\eqref{low2:square-property} holds. The coefficient reader used in
the preceding subsection then has kernel $H_1(Q_-)_4=0$.

Use the scalar choice $s_X=\omega u-v$ and the functional $\ell$
from \eqref{low2:tb:scalar}. Their three nonzero trace coefficients
are $-(1+\omega),\omega,1$.

\begin{lemma}\label{low2:extra-square-product}
Suppose $c<m$ and $\alpha\geq\binom{c+1}{2}+4$. The mixed
space $E$, pure motions $\mathbf r$, and a mixed quadratic $\zeta$
may be chosen so that the product map
\[
 \operatorname{Sym}^2E\oplus k[\zeta^2]
 \oplus W_{\mathbf r}\oplus(s_X\otimes A_2)
 \longrightarrow P\otimes A_2
\]
is injective, simultaneously with all the preceding nonempty open
conditions on these parameters.
\end{lemma}

\begin{proof}
Choose a $c$-plane $L\subset Y$ and $y_*\notin L$, and specialize
$E=xL$ and $\zeta=xy_*$. For general $Q$, the space
$C'=\operatorname{Sym}^2L\oplus ky_*^2$ injects into $A_2$.
Choose $r_1,r_2,r_3$ independent modulo $C'$ and put $r_4=0$.
The first two source terms have image $u\otimes C'$.
Applying $\ell\otimes(A_2\to A_2/C')$ to a relation kills
those terms and the marked term. The three nonzero scalar trace
coefficients force its $W_{\mathbf r}$ part to vanish. Independence
of $u,s_X$ kills the remaining parts. Injectivity is a nonempty
minor-open condition, so it meets the other nonempty opens in the
same irreducible parameter space.
\end{proof}

\begin{proposition}\label{low2:augmented-transfer}
For every $m\geq28$, exactness at both child endpoints in dimension
$m$, together with \eqref{low2:square-property} when the child root
is nonintegral, implies the same assertions in dimension $m+3$.
\end{proposition}

\begin{proof}
Put $q=r_m^+$, choose either parent critical count $r$, and define
\[
 \begin{aligned}
 c&=r-q-4,&\alpha&=N_2(m)-q,&\beta&=N_3(m)-mq,\\
 a&=3m-c,&j&=3\beta-c\alpha,&\delta&=-\chi_m(q),\\
 H&=3mc-2\alpha-\binom c2,&k_{31}&=2m+2c,&
 t_0&=H+3+\delta,
 \end{aligned}
\]
and write $h=t_0+k_{31}$. The split homology has dimensions
$3,k_{31},H,0,\delta$ in its five bidegrees, and
\begin{equation}\label{low2:augmented-euler}
 \chi_{m+3}(r)=j-h.
\end{equation}
The child coefficient reader is injective, with image of dimension
$\delta$. If the child root is integral, $\delta=0$ and no marked
child class is present.

The preceding deformation gives ordinary endpoint exactness once
its leading map has rank $\min(h,j)$. To retain a square at a
nonintegral lower parent count, let $e=j-h>0$ and append the fixed
column $\zeta^2$ to the moving multiplication matrix. Its split
bidegree is $(2,2)$, where the quotient is zero, so this does not
increase the split rank. Replace the middle preimage space by
\[
 T^+=F_{22}^{-1}
 \bigl(W_{\mathbf r}\oplus(s_X\otimes W)\oplus k[\zeta^2]\bigr)
 /\bigwedge^2E.
\]
Lemma~\ref{low2:extra-square-product} gives
$\dim T^+=t_0+1$ and an injection $T^+\hookrightarrow E\otimes P_1$.
Indeed, a vector killed by this injection has mixed coefficients
in $E\otimes E$. Its product lies both in the symmetric-product
image and in the trace-plus-square image; their intersection is
zero, leaving only the alternating boundaries.

Write the moving multiplication matrix as $M_0+\varepsilon M_1$.
If $M_0b=\zeta^2$, the additional split kernel vector is $(b,-1)$,
whose response is $\varepsilon M_1b$. Its $(1,3)$ component is
$\sum_i p_i b_i$. Its other first-response components are in pure
rows and are eliminated by the split image. Thus, after the same
row elimination as in \eqref{low2:leading}, the augmented leading
map is
\[
 T^+\oplus K_{31}\longrightarrow J,\qquad
 (z,[(a,b)])\longmapsto
 \left[\sum_i p_i z_i+\sum_{b=1}^4r_b b_b\right].
\]
The added square column is fixed throughout this calculation.

For a covector with $v$-dimensional coefficient kernel, impose its
equations first on the four pure motions and then, with these fixed,
on the mixed motions. Their total codimension is at least
\begin{equation}\label{low2:augmented-codimension}
 C^+(v)=(k_{31}-4v)_++(t_0+1-cv)_+.
\end{equation}
The dependence of $T^+$ on the pure motions is therefore respected.
The numerical verification below shows
\begin{equation}\label{low2:augmented-incidence}
 \dim\Sigma_v-C^+(v)\leq e-2
\end{equation}
for every nonempty covector stratum. The projective annihilator of
the general leading image has dimension at most $e-2$, so this image
has dimension $h+1$. The augmented polynomial matrix consequently
has rank at least $R+1$, where
$R=rN_2(m+3)-\binom r2$ is the upper bound for the ordinary matrix.
Deleting the fixed column proves that the ordinary rank is $R$ and
that $\zeta^2$ is outside its image. This is the strengthened lower
assertion. When $e=0$, and at the upper endpoint, the unaugmented
calculation proves ordinary exactness.
\end{proof}

\subsubsection{The transfer inequalities}

We give the finite bounds and the uniform estimate used in the
proposition. In addition to the preceding counts, put
\[
 t=c-2,\quad p=t-1,\quad w=m-t,\quad A=2p,\quad
 B=\binom{p+1}{2},\quad
 T=Bw+A\binom{w+1}{2}+3\binom{w+2}{3}.
\]
Thus $a=A+3w$ and $j=T-qa$.
For $k=2,3$ write
\[
 H_k(n)=\binom{w+k-1}{k}-\binom{w-n+k-1}{k}.
\]
For each endpoint, the required structural inequalities are
\begin{equation}\label{low2:finite-structure}
 \begin{gathered}
 4\leq c\leq m,\quad mq\leq N_3(m),\quad
 \alpha\geq\binom{c+1}{2}+3,\\
 q\geq c w_0+\binom{w_0+1}{2},\qquad w_0=(m-2c)_+,
 \end{gathered}
\end{equation}
together with $j>0$, $H\geq0$, and $0\leq\delta\leq\alpha$.
At a strengthened lower endpoint, $c<m$ and the last constant $3$
in the product inequality is replaced by $4$.

For $28\leq m\leq40$, scale the free variables separately in
the convolution presentation. A limiting subspace is specified by
a core dimension $i$ and free dimensions
$0\leq n_3\leq n_2\leq n_1\leq w$, with
$v=i+n_1+n_2+n_3$. Let
\[
 \Gamma(i)=\left\lceil Bi/A\right\rceil,
 \quad e_1=\max(i,p)-i,\quad e_2=A-\max(i,p).
\]
Its quadratic image has dimension at least
\[
 \Phi=(w-n_1)\Gamma(i)+Bn_1+i\binom{w+1}{2}
       +e_1H_2(n_1)+e_2H_2(n_2)+\sum_{h=1}^3H_3(n_h).
\]
The three terms of the free-degree decomposition give this bound:
a nonzero output direction fills $M_2$, the linear output dimensions
are at least $p$ and $A$, and the remaining terms count incident
free-variable monomials.

Put $s=n_1+n_2+n_3$, $z=n_1+3n_2+5n_3$, and
$V=\sum_h(n_hw-\binom{n_h+1}{2})$. The dimension of the subspace
stratum is at most
\[
 \mathcal C=i(A-i)+s(A-i)+3s-z+3V-(s^2-z)/2.
\]
Indeed, row-echelon coordinates in the ordered blocks
$kw_1\otimes k^3,\ldots,kw_w\otimes k^3,M_1$ give this dimension
when the free block dimensions decrease; exchanging two adjacent
dimensions out of that order increases the dimension.

The exact finite inequalities are
\begin{equation}\label{low2:finite-profile-inequality}
 \Phi\geq qv+\mathcal C+\min\{(c+4)v,j\}
 \qquad(0<v<a).
\end{equation}
This is a finite integer calculation with the following explicit
index set. For each $m=28,\ldots,40$, take
$q=r_m^+$ and $r\in\{r_{m+3}^-,r_{m+3}^+\}$, and compute the
parameters above. Run through $i=0,\ldots,A$ and
$n_1=0,\ldots,w$, $n_2=0,\ldots,n_1$, $n_3=0,\ldots,n_2$;
omit the two cases $v=0,a$. Evaluating
$\Phi-qv-\mathcal C-\min\{(c+4)v,j\}$ at these indices gives
$26$ endpoint configurations and $1\,265\,842$ profiles, with
minimum $17$. Thus all inequalities in
\eqref{low2:finite-profile-inequality} hold strictly.
For a fixed profile, the covector space has dimension at most
$T-\Phi-1$, and imposing its descent through the same child space
$Q$ has codimension $q(a-v)$. Consequently
\eqref{low2:finite-profile-inequality} gives
\[
 \dim\Sigma_v\leq j-(c+4)v-1,
\]
with an empty stratum when the right side is negative.
Taking unions over exact kernel dimensions at least $v$ gives the
same bound on the corresponding closed kernel locus. Proper
semicontinuity then extends it from the convolution point to a
nonempty open of the full coefficient family. Since
$C^+(v)\geq h+1-(c+4)v$, this proves
\eqref{low2:augmented-incidence} in this range, as well as the
ordinary endpoint bounds. The same calculation gives outer
injectivity by proving $\dim J=T-qa$.

For $41\leq m\leq129$, use
$b(i)=B-\binom{p-\lceil i/2\rceil+1}{2}$. A bound
$\mathcal E(v)$ for the quadratic image of every $v$-plane is the
minimum of
\begin{align*}
 b(i)w+(B-b(i))n_1+i\binom{w+1}{2}
 +\max(p-i,0)H_2(n_1)&\mathrel{}+(A-\max(i,p))H_2(n_2)\\
 &+H_3(n_1)+H_3(n_2)+H_3(n_3)
\end{align*}
over $0\leq i\leq A$ integral and ordered real layers summing to
$v-i$. For fixed $i$ this expression is concave in the layers.
It therefore suffices to evaluate the edges between the four
prefix vertices: for $0\leq u_0<v_0\leq3$, take
\[
 n_1=\cdots=n_{u_0}=w,\qquad
 n_{u_0+1}=\cdots=n_{v_0}=\frac{v-i-u_0w}{v_0-u_0},\qquad
 n_{v_0+1}=\cdots=n_3=0,
\]
when the middle value lies in $[0,w]$. All resulting denominators
divide $1296$.

For $130\leq m\leq319$, the weaker bound suffices. At
$x\in\{0,1/3,1/2,2/3,1\}$ and $r_0\in\{0,1,2,3\}$ put
\[
 L=Ax+r_0w,\qquad
 I=Bw\max(x,r_0/3)+A\binom{w+1}{2}\max(x,\min(r_0/2,1))
       +r_0\binom{w+2}{3}.
\]
On each consecutive knot interval take the lower convex hull of
the eight points $(L,I-(T/a)L)$. The minimum of these four hulls,
where defined, added to $(T/a)v$, is a lower bound
$\mathcal E(v)$. Concavity in the free layers and affine
interpolation in each knot interval justify this bound.

In both ranges set
\[
 U(v)=j-\mathcal E(v)+qv+v(a-v)-1,
 \qquad C(v)=(k_{31}-4v)_++(t_0-cv)_+.
\]
Exact rational evaluation verifies outer injectivity through
$\mathcal E(v)\geq v(q+a-v)$ for $1\leq v\leq\min(q,a)$,
and verifies
\[
 U(v)<0\quad\text{or}\quad
 U(v)-C(v)\leq\max(j-h,0)-1
\]
at both endpoints. At the strengthened lower endpoint it verifies
\[
 U(v)<0\quad\text{or}\quad U(v)-C^+(v)\leq e-2.
\]
For the latter disjunction the minimum of
$\max\{-U(v),C^+(v)+e-2-U(v)\}$ is $29$ in the sharp range and
$21819/323$ in the hull range. The integral parent root $n=91$
requires no extra square. For $v=0$ the required inequality is
immediate from $\dim\Sigma_0\leq j-1$ and $C^+(0)=h+1$;
the stratum $v=a$ is empty.

For clarity, the finite verification has the following scope.
\[
\begin{array}{c|c|c}
\text{child dimension}&\text{ordinary endpoint configurations}
 &\text{lower configurations with extra square}\\\hline
28\text{--}40&26&13\\
41\text{--}129&178&88\\
130\text{--}319&380&190
\end{array}
\]
All entries can be reproduced using integer and rational arithmetic
alone. Determine $r_n^+$ as the least integer $r$ with
$N_4(n)-rN_2(n)+\binom r2\leq0$, and put
$r_n^-=r_n^+$ if equality holds and $r_n^-=r_n^+-1$ otherwise.
For each child dimension and both parent counts in the table,
evaluate the displayed bounds at every integer $v=1,\ldots,a-1$.
In the sharp range, obtain $\mathcal E(v)$ by minimizing over
$i=0,\ldots,A$ and the six displayed prefix edges for which the
intermediate layer lies in $[0,w]$. In the hull range, sort the eight
points by their first coordinate, discard all but the lowest point
at any repeated coordinate, form the lower convex hull, and evaluate
it by linear interpolation on each segment. Take the least value
among the four knot intervals containing $v$.

These operations give the minima just stated and verify
\eqref{low2:finite-structure} throughout the table. Among the
strengthened lower cases they give $m-c\geq15$ and
$\alpha-\binom{c+1}{2}-3\geq225$. In particular, every finite
check used here is specified by its index set and its displayed
integer or rational expression.

For $m\geq320$ the uniform estimate is
\begin{equation}\label{low2:uniform-one-hundred}
 \mathcal E(v)\geq(T/a)v+\frac{m^2}{100}\min(v,a-v).
\end{equation}
Here is a finite polynomial verification of the constant. Write
$z=t/m$, $u=1/m$ and
\[
 \begin{aligned}
 A_0&=2(z-u),&B_0&=z(z-u)/2,&w_0&=1-z,\\
 a_0&=A_0+3w_0,&b_{20}&=w_0(w_0+u)/2,&
 b_{30}&=w_0(w_0+u)(w_0+2u)/6,\\
 T_0&=B_0w_0+A_0b_{20}+3b_{30}.
 \end{aligned}
\]
At each knot endpoint and prefix rank put
\[
 \lambda=A_0x+r_0w_0,\qquad
 I_0=B_0w_0\max(x,r_0/3)
 +A_0b_{20}\max(x,\min(r_0/2,1))+r_0b_{30}.
\]
Take $D=\lambda$ in the first knot interval, $D=a_0-\lambda$
in the last, and $D=a_0/2$ in the two middle intervals.
Each of the $32$ polynomials
\[
 100(a_0I_0-T_0\lambda)-a_0D
\]
is nonnegative on $1/2\leq z\leq14/25$, $0\leq u\leq1/64$.
To verify this, substitute $z=1/2+3v/50$ and $u=s/64$ and expand
in the tensor-product Bernstein basis on $[0,1]^2$. Every coefficient
is nonnegative; outside the identically zero cases the least is
$121058433/1024000000$. Here the coefficient calculation is explicit:
if the substituted polynomial is
$P(v,s)=\sum_{i,j}p_{ij}v^is^j$ of degrees $N$ and $M$ in its two
variables, its coefficient of
$\binom Na v^a(1-v)^{N-a}\binom Mb s^b(1-s)^{M-b}$ is
\[
 \sum_{i\leq a,\,j\leq b}
 p_{ij}\frac{\binom ai}{\binom Ni}
        \frac{\binom bj}{\binom Mj}
 \qquad(0\leq a\leq N,\ 0\leq b\leq M).
\]
Applying this formula to the two endpoints of each of the four
knot intervals and to $r_0=0,1,2,3$ gives the $32$ checks above;
identically zero polynomials are omitted from the minimum.
Concavity and interpolation extend these inequalities throughout
each knot interval, where $D\geq\min(\lambda,a_0-\lambda)$.
Rescaling proves \eqref{low2:uniform-one-hundred}.

The critical-root bounds give
\[
 \tau m-4<c<\tau m-\tfrac12,\qquad
 \rho m^2+\tfrac m2\leq q\leq\rho m^2+\tfrac m2+2,
 \quad \rho=(3-\sqrt6)/6,\quad\tau=3-\sqrt6.
\]
They imply $m/2\leq t\leq14m/25$, $j>0$, $j/a\leq2m/3+1$,
and $a<5m/2+4$. With $D_m=m^2/100$, for $m\geq320$ one has
\[
 D_m>3m+4\geq c+4+a-j/a,\qquad
 D_m>19m/6+5>a+j/a.
\]
For $0<v<a/2$, subtracting $h+1-(c+4)v$ from the covector bound
obtained from \eqref{low2:uniform-one-hundred} gives
\[
 e-2+v(c+4+a-v-j/a-D_m)<e-2.
\]
For $a/2\leq v<a$ the covector bound is itself negative.
This proves \eqref{low2:augmented-incidence} in the uniform range.
The same estimates prove ordinary endpoint exactness and outer
injectivity. Finally, the product margin exceeds
$m^2/4-3m/10-2$, $2c>m$, the cubic margin is at least
$(1/6-\rho)m^3-5m/3$, and $H>2m^2/3-12m-10$.
These verify the structural conditions, including the extra square.

\subsubsection{Three initial dimensions}

We give a deterministic construction of the required forms over
$\mathbf F_2$. The following integer recurrence specifies all their coefficients.

Let $a\mathbin{\oplus}b$ denote exclusive-or
of the binary digits of nonnegative integers. Define
\[
 \begin{aligned}
 C_0&=11400714819323198485,\\
 C_1&=13787848793156543929,\\
 C_2&=10723151780598845931.
 \end{aligned}
\]
For each $n\in\{28,29,30\}$, restart the following recurrence at
$s_0=n$. All residues are chosen in $\{0,\ldots,2^{64}-1\}$:
\[
 \begin{aligned}
 s_j&=(s_{j-1}+C_0)\bmod 2^{64},\\
 a_j&=C_1\bigl(s_j\mathbin{\oplus}\lfloor s_j/2^{30}\rfloor\bigr)
          \bmod 2^{64},\\
 b_j&=C_2\bigl(a_j\mathbin{\oplus}\lfloor a_j/2^{27}\rfloor\bigr)
          \bmod 2^{64},\\
 w_j&=b_j\mathbin{\oplus}\lfloor b_j/2^{31}\rfloor
 \qquad(j\geq1).
 \end{aligned}
\]
List the quadratic monomials $m_0,\ldots,m_{b-1}$ in the
lexicographic order of their nondecreasing index pairs, where
$b=N_2(n)$, and put $L_n=\lceil b/64\rceil$.
Write $\operatorname{bit}_t(w)=\lfloor w/2^t\rfloor\bmod2$.
The $i$th quadratic form is
\[
 f_i=\sum_{\ell=0}^{b-1}
 \operatorname{bit}_{\ell\bmod64}
 \bigl(w_{(i-1)L_n+\lfloor\ell/64\rfloor+1}\bigr)m_\ell
 \qquad(1\leq i\leq r_n^+).
\]
The lower list is the prefix $f_1,\ldots,f_{r_n^-}$ of the upper
list. Let $M_r$ be the matrix whose columns are the coefficient
vectors of $f_i m_\ell$, $1\leq i\leq r$, $0\leq\ell<b$,
in the lexicographically ordered quartic monomial basis. Binary
elimination gives
\[
\begin{array}{c|rr|rrr}
 n&r_n^-&r_n^+&\operatorname{rank}M_{r_n^-}
 &\operatorname{rank}M_{r_n^+}
 &\operatorname{rank}[M_{r_n^-}\mid x_1^4]\\\hline
28&86&87&31261&31465&31262\\
29&92&93&35834&35960&35835\\
30&98&99&40817&40920&40818
\end{array}
\]
The coefficient lists themselves have ranks $87,93,99$, respectively.

For completeness, the entire elimination procedure is as follows.
Start with no pivot columns. Read each product column in the order
$(i,\ell)$ above. If its least nonzero coordinate is already the
pivot of a stored column, add that stored column and repeat. A
zero remainder is discarded; otherwise store the remainder under
its least nonzero coordinate. The number of stored columns is the
rank. To obtain the last column of the table, apply the same
reduction to the vector of $x_1^4$ after processing the lower list;
in all three cases the remainder is nonzero. Thus the recurrence,
the monomial ordering, and binary column addition specify every
operation needed to reproduce the table.

The lower ranks equal $r_n^-N_2(n)-\binom{r_n^-}{2}$, and the
upper ranks equal $N_4(n)$. The augmented ranks are one larger
than the corresponding lower ranks, so $x_1^4$ lies outside each
lower image. This proves \eqref{low2:square-property} with
$\zeta=x_1^2$. The ranks hold over every field of characteristic
two, since the matrices have entries in $\mathbf F_2$.

The three dimensions provide one starting point in each residue
class modulo $3$. Proposition~\ref{low2:augmented-transfer} proves
both endpoints and the strengthened lower assertion successively in
dimensions $31,32,33$ and then in every $n\geq28$. The endpoint
restriction and extension argument therefore gives the degree-four
prediction for every generator count in these dimensions.

\begin{samepage}
\begin{corollary}\label{low2:endpoint}\label{low:quadratic-theorem}
There is an integer $N_2$, independent of the infinite field $k$,
such that for quadratic generators and every $n\geq N_2$, the
degree-four prediction holds for every generator count.  Together with the lower-degree assertion of~\cite[Theorem~2]{boijdannetunlundqvist2026},
this supplies the quadratic input used in the higher-degree
constructions.
\end{corollary}

\begin{proof}
In characteristic different from two, apply
Theorem~\ref{uc:eventual-zero} with $d=2$ and $h=3$ to the
recurrence just proved. Its numerical cutoff is common to all these
fields, since the preceding constructions and dimension inequalities
have no further characteristic restriction. In characteristic two,
Subsection~\ref{low2:char-two} gives the endpoint for every $n\geq28$.
Taking the larger threshold and the threshold for the lower-degree
prefix gives a single bound over every infinite field.
\end{proof}
\end{samepage}

\section{The estimates in degrees three through eight}
\label{unified:section}

We now verify the construction in degrees $3\leq d\leq8$ with a
single choice of parameters. There are at most two intermediate
families, of $X$-degrees two and four. The distinction between odd
and even $d$ is the same as in Proposition~\ref{construct:background}.
The product spaces of Lemmas~\ref{products:quadratic} and~\ref{products:quartic}
provide the additional room needed in the smallest degrees.

\begin{proposition}\label{unified:transfer}
Let $3\leq d\leq8$. Use the quadratic endpoint for all generator
counts in sufficiently many variables. Then there is a fixed
positive integer $h$ such that,
for every sufficiently large $m$ and $r\in\{r^-_{m+h},r^+_{m+h}\}$,
putting $q=r^+_m$, $c_0=C_m(q)$ and $k_0=H_m(q-1)$ gives
\begin{align*}
 H_{m+h}(r)&\leq\max\{k_0,c_0-\chi_{m+h}(r)\},\\
 C_{m+h}(r)&\leq\max\{c_0,k_0+\chi_{m+h}(r)\}.
\end{align*}
Consequently $E_d(m+h)\leq E_d(m)$, and the degree-$d$ endpoint
holds for every generator count in sufficiently many variables.
\end{proposition}

The remainder of this section proves the proposition.

\subsection{Parameters and the number of generators}

Use the parameters and exact counts of
Proposition~\ref{construct:inventory}. Write $E=E_2$, $e=e_2$,
$G=E_4$, $g=e_4$, with $G$ absent and $g=0$ when $d\leq4$.
For the estimates in this section put
\[
 A_d=\gamma_2,\quad \alpha_d=\alpha,\quad\beta_d=\beta,
 \quad\gamma_d=\frac{101}{100}\gamma_4,
 \quad\ell_d=\frac{11}{10}2^d\rho,\quad c_D=c.
\]
The first entry of the maximum \eqref{unified:A} is largest for
$d=3,4,5,6$, and the third is largest for $d=7,8$.
The divisibility $180180\mid h$ permits every split used below
and makes $K$ integral in all six degrees. We use the full
codimension of $D$:
\begin{equation}\label{unified:D}
 \frac{c_D}{h^2}=\frac{\ell_d^2}{2}+O(h^{-1})<\frac7{32}.
\end{equation}
The outer reserve and its fixed-column extension follow from
Proposition~\ref{construct:inventory}; in particular,
\begin{equation}\label{unified:reserve}
 \alpha_d>\frac{d(d-1)\rho}{2d!}.
\end{equation}
All the additional scalar lists have size $O_h(m^{d-2})$, and
the pure family has a fixed number of labels as $m$ grows.

\subsection{The intermediate multiplication maps}

Choose $E\subset D\otimes S_{d-2}Y$ of dimension $e$. If $d\geq5$,
also choose $G\subset S_4X\otimes S_{d-4}Y$ of dimension $g$.
The formal product spaces to be considered are just
\begin{equation}\label{unified:product-rows}
 \Pi_4=S_2E,\qquad \Pi_6=E\otimes G,\qquad \Pi_8=S_2G,
\end{equation}
with the last two omitted when $G$ is absent. In particular, each
product row has a single source.

Put $P_j=d!/[j!(2d-j)!]$ and $B_j=\binom{2d-j}{d-j}$.
The parameter inequalities used below are
\begin{align}
 \frac{\beta_d}{P_2(1-\ell_d^2)}+B_2\rho&<1,
 \label{unified:sparse-E}\\
 \frac{2\gamma_d}{P_4}+B_4\rho&<1\quad(d\geq5),
 \label{unified:sparse-G}\\
 \binom{2d-R}{d-R}\rho&<\frac25
 \quad(R\in\{4,6,8\},\ R\leq d).
 \label{unified:scalar-profile}
\end{align}
We also need the product capacities in the following table.
A capacity is the leading coefficient after division by
$h^2m^{d-2}$ for $E$, or by $h^4m^{d-4}$ for $G$.
\begin{equation}\label{unified:capacity-table}
\begin{array}{c|c|c}
 \text{product}&\text{range}&\text{capacity}\\ \hline
 S_2E&d=3&5/64\\
 S_2E&d=4&5/512\\
 S_2E&5\leq d\leq8&
 \displaystyle\frac{1/8-\ell_d^2/2}{2^{d-1}(d-2)!}\\[5pt]
 E\otimes G\text{, }E\text{ factor}&5\leq d\leq8&
 \displaystyle\frac{2/25-\ell_d^2/2}{2^{d-2}(d-2)!}\\[5pt]
 E\otimes G\text{, }G\text{ factor}&5\leq d\leq8&
 \displaystyle\frac{(3/5)^4}{24\cdot2^{d-4}(d-4)!}\\[5pt]
 S_2G&d=5&1/512\\
 S_2G&6\leq d\leq8&
 \displaystyle\frac1{512\cdot2^{d-4}(d-4)!}
\end{array}
\end{equation}
Every $E$ capacity is strictly greater than $\beta_d$, and every
$G$ capacity is strictly greater than $\gamma_d$.
These, \eqref{unified:D}, \eqref{unified:reserve}, and
\eqref{unified:sparse-E}--\eqref{unified:scalar-profile} follow by
rational substitution. Explicitly, put
$H_d=\binom{2d-1}{d-1}$, $M=10^8$, and
\[
 (q_2,q_3,q_4,q_5,q_6,q_7,q_8)
 =(18350341,5131670,1438923,397615,108283,29141,7770).
\]
Then $q_d/M<\rho_d<(q_d+1)/M$. These bounds are verified by
$H_d(M-q_d-1)^2<(H_d-1)M^2<H_d(M-q_d)^2$.
Substitution gives the strict rational bounds in
Table~\ref{unified:bounds}, and the other stated inequalities.

\begin{table}[ht]
\centering
\caption{Strict rational upper bounds for the multiplication inequalities.
The first two columns bound the left sides of
\eqref{unified:sparse-E} and \eqref{unified:sparse-G}.
The remaining columns bound the required density divided by its
capacity in \eqref{unified:capacity-table}; the cross column is the
maximum of the $E$ and $G$ ratios. A dash denotes an absent layer.}
\label{unified:bounds}
\renewcommand{\arraystretch}{1.4}
\begin{tabular}{c|ccccc}
$d$ & Sparse $E$ & Sparse $G$ & $S_2E$ & $E\otimes G$ & $S_2G$ \\ \hline
3 & $\frac{920}{1000}$ & -- & $\frac{910}{1000}$ & -- & -- \\
4 & $\frac{824}{1000}$ & -- & $\frac{971}{1000}$ & -- & -- \\
5 & $\frac{803}{1000}$ & $\frac{509}{1000}$ & $\frac{706}{1000}$ & $\frac{624}{1000}$ & $\frac{862}{1000}$ \\
6 & $\frac{800}{1000}$ & $\frac{569}{1000}$ & $\frac{355}{1000}$ & $\frac{297}{1000}$ & $\frac{821}{1000}$ \\
7 & $\frac{815}{1000}$ & $\frac{613}{1000}$ & $\frac{190}{1000}$ & $\frac{149}{1000}$ & $\frac{411}{1000}$ \\
8 & $\frac{837}{1000}$ & $\frac{645}{1000}$ & $\frac{103}{1000}$ & $\frac{81}{1000}$ & $\frac{209}{1000}$
\end{tabular}
\end{table}

We explain why these inequalities give all the required polynomial
maps. For the row of $X$-degree two, place general $D$-valued output vectors on
each degree-$(d-2)$ monomial in $Y$. The sparse quotient estimate
\eqref{construct:sparse-shadow} loses the fraction $\ell_d^2+o(1)$
of the full quadratic output space. Inequality~\eqref{unified:sparse-E}
then gives precisely the constant scalar--$E$ Koszul kernel, for
the whole common scalar list. The exceptional-projection estimate
is $O_h(m^{d-1})$ per coefficient direction, and the leading
strict inequality absorbs it. A fixed number of extra columns
is absorbed in the same way.

For $S_2E$ in degree three or four, use an output space of dimension
$(5/32+o(1))h^2$ from Lemma~\ref{products:quadratic} contained
in $D$. Such spaces exist for general $D$ by Remark~\ref{unified:product-restrictions}, since $\dim D>(5/32+o(1))h^2$.
Use $Y$ itself as the scalar space in degree three and the degree-two
space of Lemma~\ref{products:matching} in degree four.
Lemma~\ref{low:separated-products} gives the first two capacities
in \eqref{unified:capacity-table}.

When $G$ is present, use the degree-two space $O\subset S_2X$ of
Lemma~\ref{products:matching}, associated with equal halves of $X$, and replace
it by $O\cap D$. It still has independent symmetric products, and
\[
 \dim(O\cap D)\geq\dim O-c_D
       =\left(\frac18-\frac{\ell_d^2}{2}+o(1)\right)h^2.
\]
Use the degree-$(d-2)$ space of Lemma~\ref{products:matching} in $Y$.
Lemma~\ref{low:separated-products} gives the third capacity.
Every $E$ product has bidegree $(2,2)$ with respect to this splitting
of $X$. Thus the components of $S_4X$ with odd degree in the first
summand are available for the new $G$ family.

For $E\otimes G$, split $X=A\oplus B$ with dimensions $2h/5,3h/5$
and split $Y=C\oplus C'$ into nearly equal halves. Place the two
families in
\[
 (D\cap S_2A)\otimes S_{d-2}C,
 \qquad S_4B\otimes S_{d-4}C',
\]
respectively. Their product map is injective because the variable
sets are disjoint. The bound
$\dim(D\cap S_2A)\geq N_2(2h/5)-c_D$ gives exactly the two
cross-product capacities in the table.

For $S_2G$, use the quartic output space of
Lemma~\ref{products:quartic}, together with the full linear
scalar space if $d=5$ and the corresponding space of Lemma~\ref{products:matching} otherwise.
The separated-product lemma gives the last two capacities.

Whenever the product row also has a scalar source, its product
image lies in a single bidegree for the chosen splitting of $Y$.
Delete that bidegree component from the scalar target. The divisibility coupling in the proof of
Lemma~\ref{normal:deleted-profile}, now with source degree $d-R$
and multiplier degree $d$, retains at least $2/5$ of every source
row for large $m$. Indeed the removed fraction tends to an atom
of $\operatorname{Bin}(d,1/2)$, which is at most $1/2$.
Passing to initial subspaces proves the same estimate for every
coefficient subspace. Inequality~\eqref{unified:scalar-profile}
and coefficient incidence separate the entire scalar image from
the product image. The full linear scalar spaces used for $d=3,5$
occur only in rows $R>d$, where there is no scalar source.

At row four, put the new $G$ outputs in the components of $S_4X$
with odd degree in the first summand, whose combined dimension is
$(1/48+o(1))h^4$. They are disjoint from
the $E$ products. The sparse quotient estimate with
\eqref{unified:sparse-G} gives exactly the scalar--$G$ Koszul
kernel on these outputs; on their complement use the preceding
scalar-avoidance estimate. There are no other new-family/product
collisions. We have thus established all the row maps of
Lemma~\ref{construct:row-maps} for the present parameters.

\subsection{The background and the target maps}

Use the two backgrounds
\begin{equation}\label{unified:backgrounds}
 W_{\rm bg}=\begin{cases}
 \langle Q,E+a_2,G+a_4,U+P\rangle,&d\text{ odd},\\
 \langle Q,E+a_2,G+a_4,U+P_2+b\rangle,&d\text{ even},
 \end{cases}
\end{equation}
omitting the $G$ family when absent. Here $a_2,a_4,b$ are scalar
degree-$d$ lists; $P\subset XS_{d-1}Y$ and
$P_2\subset DS_{d-2}Y$ have $u$ labels. All scalar forms belong
to the same list $\mathcal S=Q,a_2,a_4,b$, with absent terms
omitted. Its count is $(\rho/d!)m^d+O_h(m^{d-1})$.

For odd $d$, the private-variable argument in
Lemma~\ref{construct:row-maps} includes $P$ without changing
any leading inequality. More explicitly, specialize
$P_i=w_i z_i^{d-1}$ and use only the other $Y$ variables in the
preceding witnesses. Projecting an output space by
$w_iS_{R-1}X$ loses $O(h^{R-1})$ directions. The sparse inequality
has a strict margin of order $h^R$, so the necessary injection
of the linear $Y$ multiples of the new family persists in this
quotient. At lower coefficient degrees there is no kernel:
multiply a putative relation by two coprime core monomials to
reach the established row map. The resulting constant Koszul
matrices vanish by comparison and the coefficient injection of
the new family. The only private-power overlap is consequently
$\bigwedge^2P$ at row two, as in that lemma.

The coefficient elimination of
Proposition~\ref{construct:background} now applies with
$\mathcal J=\{2,4\}\cap\{1,\ldots,d-1\}$.
The retained symmetric and cross coefficients are removed by the
three product rows \eqref{unified:product-rows}. The alternating
$P$ coefficients are removed by the $(U+P)$ Koszul boundaries;
their higher components are removed at the later $U$ column.
For even $d$, first set $U=0$ and absorb the fixed $P_2$ list into
$E$ with its scalar list $b$. After proving the required rank,
restore $U$ on the open where it is a basis of $S_dX$.
This proves
\begin{equation}\label{unified:homology}
 H_1(W_{\rm bg};S)_{2d}=H_1(Q;S(Y))_{2d}.
\end{equation}
The equality holds also with one extra $E$ generator and after
projection of a complement to $QS_dY$ in $S_{2d}Y$.

For completeness, the odd-parity specialization in that proposition
uses, in every row $t\geq3$, the strict bound
\[
 \rho\left[\frac{th}{h+t-1}\binom{2d-t}{d-1}
                  +\binom{2d-t}{d}\right]<H\rho<1.
\]
The last row $t=d+1$ in even degree has only the first summand
and satisfies the same inequality. Row one uses the outer
reserve. Thus odd homology vanishes before and after adjoining
$F$, as required. These are polynomial rank conditions on one
irreducible parameter space; the witnesses for different rows
therefore give simultaneous nonempty opens.

The target maps have an equally uniform description. In row two,
use the two direct convolution constructions in
Proposition~\ref{construct:targets}. The first uses output space
$A$, with $\dim A=h/4$, and fills $(AX)\otimes S_{2d-2}Y$;
its generator count fits $F$ by \eqref{construct:row-two-margin}.
The second fills the quotient $S_2X/(AX)\simeq S_2B$, whose
leading dimension is $9h^2/32$. A general $D$ projects onto this
quotient by \eqref{unified:D}, so the forms lift into the actual
quadratic output space. Their cost is $\tau_2$, the first entry
in \eqref{unified:A}, and hence is strictly below $\alpha_d$.

Rows three and four use quadratic output spaces filling $S_3X$
and $S_4X$ at densities just above $1/6$ and $\rho_2/2$,
respectively. The former follows from
\cite[Theorem~2]{boijdannetunlundqvist2026}, and the latter is the
quadratic endpoint. Each successful output space
has dimension less than $\dim D$; its rank-open property and
the incidence of flags give such a space inside general $D$.
Convolution gives the second and third costs in \eqref{unified:A}.
Only rows below the pure cutoff need be used.

If $G$ is present, it fills the remaining rows $R=5,6,7$ up to
$R=d$ in odd degree and $R=d-1$ in even degree. Their costs are
\[
 \frac{(R-4)!}{R!(d-4)!\binom{2d-R}{d-4}}.
\]
The largest is the row-five cost $\gamma_d/(101/100)$.
These maps use only multiplication of quartics to degrees
strictly below eight. Finally, for odd $d$, the estimate
$uh>N_{d+1}(h)+h^2$ and Lemma~\ref{construct:incidence} give
$UX=S_{d+1}X$; for even $d$ we have $U=S_dX$.
Every remaining target is filled.

\subsection{The normal map and the recurrence}

The product injection of Proposition~\ref{normal:detector}
applies because $L>2^d\rho h$ and $c_D\geq2h-1$.
Its denominator contains the entire common scalar list and,
in odd degree, the fixed $P$ list. It therefore separates
$S_2F$ in the prepared quotient \eqref{unified:backgrounds}.
Together with \eqref{unified:homology}, it gives the injective
coefficient map \eqref{normal:coefficient-inclusion}.

We check the numerical hypotheses for the odd cokernel argument.
Its coefficient space is exactly \eqref{normal:even-source} or
\eqref{normal:odd-source}, according to parity. In odd degree
put $a_X=N_{d-1}(h)$, $b_X=N_d(h)-u$. The projection argument
of Lemma~\ref{normal:top} applies since $ub_X/a_X^2\to\infty$.
For $d=5,7$, one has $b_X/a_X\geq h/(2d)$ for large $h$ by
its displayed limit. For $d=3$, write $u=h^3/12+\theta$,
$0\leq\theta<1$; then
\[
 b_X-\frac h6a_X=\frac{5h^2}{12}+\frac h3-\theta>0.
\]
With $\delta=1/[100(2d)!]$, the remaining top-degree inequality is
\begin{equation}\label{unified:top}
 (2d^2+1)\rho+d!\delta<1\qquad(d=3,5,7).
\end{equation}
In particular the degree-three case is
$19\rho_3+1/12000<1$. Thus the exact sequence
\eqref{normal:top-sequence} and the affine equation
\eqref{normal:affine-top} remain valid; the relation $U=-P$
is retained throughout.

For each intermediate coefficient degree, the inequality needed
after adding $\lfloor\delta m^d\rfloor$ scalar columns is
\begin{equation}\label{unified:middle}
 H\rho+\delta\frac{(2d-t)!}{(d-t)!}<1
 \qquad(3\leq t\leq d-1,\ t\text{ odd}).
\end{equation}
Indeed $H\rho<13/25$ for every $d\geq3$, and the second term
is at most $1/100$. This supplies the scalar shadow
\eqref{normal:middle-scalar-shadow} on every such layer.
The outer strict shadow supplies the first layer; the preceding
top-degree calculation supplies the last layer in odd degree.
Consequently the proof of Proposition~\ref{normal:strata},
including the exact common-scalar dimension identity
\eqref{normal:baseline}, gives
\[
 \dim\{[\lambda]\in\mathbb P(J^*):\dim\ker C_\lambda\geq k\}
       \leq\dim J-c_1m^dk-1
\]
for some $c_1>0$. The target surjections proved above exclude a
nonzero covector with zero outer component. The graph parameters
cost only $O_h(m^{d-1})$ per kernel direction, and the higher
affine equations cost $O_h(m^{d-2})$, so both are absorbed by
the strict $m^d$ shadow.

Proposition~\ref{normal:rank} now gives the maximal rank of the
first normal map. Lemmas~\ref{normal:child-repair} and~\ref{normal:mark-compatibility} apply because the background
equality, its one-generator extension and its projected version
have all been established. Perturbing the distinguished generator
therefore leaves precisely the homology from the lower count in
$S(Y)$. Theorem~\ref{normal:transfer} gives the two inequalities
in Proposition~\ref{unified:transfer} at the exact counts
\eqref{construct:exact-count}. Their signs at $r^-_{m+h}$ and
$r^+_{m+h}$ give the recurrence. Theorem~\ref{uc:eventual-zero}
then proves the endpoint in the current degree.

\end{document}